\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
 urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\hypersetup{pdftitle={Recovering analytic endpoints of trinomial sums and a formula with 31 dilogarithms},
pdfauthor={Vedran Menđušić and Santiago Pineda Montoya}}
\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\VM}{Men{\dj}u\v{s}i\'c}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\diag}{\operatorname{diag}}

\providecommand{\Q}{\mathbb Q}
\providecommand{\Z}{\mathbb Z}

\providecommand{\F}{{}_2F_1}

\providecommand{\tr}{^{\mathsf T}}
\providecommand{\Sym}{\operatorname{Sym}}
\providecommand{\leg}[1]{\left(\frac{#1}{p}\right)}

\providecommand{\eps}{\varepsilon}

\providecommand{\Zp}{\mathbb Z_p}
\providecommand{\Qp}{\mathbb Q_p}

\providecommand{\QQ}{\mathbb Q}

\providecommand{\diag}{\operatorname{diag}}

\providecommand{\mD}{\mathcal D}

\providecommand{\la}{\lambda}

\providecommand{\mf}{\mathcal F}

\newtheorem{main}{Theorem}
\newtheorem{corintro}[main]{Corollary}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\allowdisplaybreaks[1]
\title[Recovering analytic endpoints]{Recovering analytic endpoints of trinomial sums\\
and a formula with 31 dilogarithms}
\author[V. \VM]{Vedran \VM}
\address{Vedran Men{\dj}u\v{s}i\'c, Croatia}
\email{vedranmendusic@gmail.com}
\urladdr{https://orcid.org/0009-0003-9760-0933}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Santiago Pineda Montoya, Medell\'in}
\email{sapinedamoscience@gmail.com}
\urladdr{https://orcid.org/0000-0001-5736-6634}
\date{3 January 2027}
\thanks{Verification programs, data and computational certificates for Papers I--III are available at \url{https://doi.org/10.5281/zenodo.25935984}.}
\begin{document}
\begin{abstract}
For the weighted trinomial sum N16 we derive a formula for the first
two normalized coefficients of the analytic boundary at every prime
greater than seven. The first is logarithmic and the second is a
specified combination of 31 projected Coleman dilogarithms.
We express the next coefficient through classical Coleman
trilogarithms, dilogarithms and logarithms on a fixed finite
set of arguments in $\Q(\zeta_{24},\sqrt5,\sqrt{-7})$,
including the four observable coordinates at $23$. A recursion using three rational parameters fixes
the integration constants in every degree.
The proof decomposes the weight over a rational surface and a
parametrized conic. We fix the constants by sign changes and a cusp
calculation. An exact certificate of 730 projected five-term relations
settles the six symbol identities, including the two undetermined
Bloch components. A second proof uses a discrete regulator bound.
We continue rows of arbitrary rank and construct local primitives
at every depth. Reduction gives a finite identity at all lengths
and heights. The observable rank is six except at 23, where it is four.
We prove integral division on the full module of rows. At the
collision prime a second proof splits off the one remaining
obstruction and computes its Frobenius multiplier as \(-23\).
We also compute elementary divisors for sampling at arbitrarily many
valuation levels, recover the error from mixed sums with Family 10,
and determine exceptional valuations at 17, 239 and 349.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}
A transition formula for a weighted sum often gives its error as a row
of analytic functions applied to a column of adjacent coefficients.
Which coefficients of the row are determined by the sums themselves,
and how much precision is lost?
Our arithmetic input is the exact endpoint construction of
\cite[\S\S3--4 and 6--8]{boundary}. We use the 31 arguments of Appendix~\ref{table}
to pass from the first-digit formula to an analytic identity.

\paragraph{Conventions.}
For a prime $p$, the symbols $\Z_p,\Q_p,\F_p$ denote the $p$-adic
integers, their fraction field and their residue field. Normalize
$v_p(p)=1$. We use $(\frac{u}{p})$ for the Legendre symbol, superscript
$t$ for transpose, $[X^n]$ for coefficient extraction and $I_d$ for
the identity matrix of size $d$. A unit in an integral matrix ring
has invertible determinant. We use the monomial basis in symmetric
powers, acting on columns. If the range begins at zero the zeroth
power of a scalar, including zero, is one. The logarithm on unramified
units is the series on principal units extended to kill roots of unity.
For the Coleman functions we extend it by $\log_p p=0$.

Write $\mathcal O$ for a complete discrete valuation ring with valuation
$v$, uniformizer $\pi$, $v(\pi)=1$ and $v(0)=+\infty$. We use the minimum
valuation of the entries of a row. A series in $\mathcal O\langle X\rangle$
has coefficients tending to zero. For a list of exponents $s_0,\dots,s_{L-1}$ put $S_j=\sum_{h=0}^{j-1}s_h$.

\begin{main}[Sampling at different valuations]\label{A}
Let $0\le s_0<\cdots<s_{L-1}$ be integers. For arbitrary
$D_{hj}\in{\rm GL}_d(\mathcal O)$, $0\le h,j<L$, the matrix
\[
       M=(\pi^{s_h j}D_{hj})_{0\le h,j<L}
\]
has elementary divisors $\pi^{S_j}$, each listed $d$ times for
$0\le j<L$. Suppose scalar data $f(x_{hi})v_{hi}$ are known modulo
$\pi^P$, where $f=\sum f_jX^j$ is a restricted row of length $d$,
$v(x_{hi})=s_h$ and the $d$ columns $v_{hi}$ at each $h$ form an
integral basis. Interpolation in degrees below $L$ recovers $f_j$
with error of valuation at least
\[
 \min\{P-S_{L-1},\ S_{L-1-j}+\inf_{k\ge L} v(f_k)\}.
\]
\end{main}
The proof is in Section~\ref{sampling}. The classical scalar theory
of polynomial evaluation uses $P$-orderings \cite{bhargava}.
Here all blocks can vary with both indices.

For the application let
\[
 T_n(b,c)=[X^n](X^2+bX+c)^n,\quad \lambda=-1/60000,
\quad x_n=T_n(2,49),\quad z_n=T_n(24,294).
\]
Define the N16 sum and its adjacent column by
\begin{align*}
 W(N)&=\sum_{0\le n<N}(140n+39)\lambda^n x_n z_n^2,\\
 U(n)&=(xz^2,xzt,xt^2,yz^2,yzt,yt^2)^t,\qquad w(n)=\lambda^n U(n),
\end{align*}
where $(x,y,z,t)=(x_n,x_{n-1},z_n,z_{n-1})$ for $n\ge1$.
For a prime $p>7$ put $\chi=(\frac{-3}p)$, $\tau=(\frac2p)$,
$\eta=\chi\tau$ and $J=\diag(1,\eta,1,\chi,\chi\eta,\chi)$.
Our unknown row is specified by
\begin{equation}\label{input}
       Y(n)=\frac{W(pn)-p\chi W(n)}{p^2n^2}=f(n)w(n),\qquad n\ge1.
\end{equation}
By observable rank we mean the rank over $\Z_p\langle X\rangle$ of
the row module modulo the kernel of evaluation against $w(n)$ at all
positive integers. In our examples the quotient is free.

\begin{main}[Exact rank and recovery]\label{B}
For $p>7$, $p\ne23$, the scalar observations in \eqref{input}
determine a unique integral restricted row of length six.
At $23$ the kernel is a direct summand of rank two and there is a
unique restricted row on the four coordinates
\[
 v(n)=(144\lambda)^n(x^3,x^2y,xy^2,y^3)^t.
\]
In either case every coefficient on the observable quotient can be
recovered to any prescribed precision with finitely many sums.
For the constant modulo $p^2$ and the linear coefficient divided by
$p$ modulo $p$, lengths up to $13p$ suffice, with $22p$ at 11
and $8p$ at 23.
\end{main}
Sections~\ref{rank} and \ref{collision} give the proof and a
generalization to collisions between several factors.

For $r,m\ge1$ write
\[
 d_r(m)=W(mp^r)-p\chi W(mp^{r-1}),\qquad
 Z_r(m)=\frac{d_{r+2}(m)-p^4 d_r(m)}{p^{3r+4}} .
\]
\begin{corintro}[The 31 terms and two exceptional progressions]\label{C}
For $p=239,349$ and every $r\ge1$,
\[
 v_p(d_{r+2}(1)-p^4d_r(1))
     =3r+4+\mathbf 1_{2\mid r}.
\]
More generally, for every prime $p>7$, every $m,r\ge1$,
the finite expression \eqref{prediction} below gives
$Z_r(m)/m^3\bmod p$.
\end{corintro}
The exceptional valuations use Section~\ref{heights}. For arbitrary
primes we obtain the stronger Coleman evaluation of
Theorem~\ref{conj:coleman}. The table and normalization are specified
in Sections~\ref{finite} and \ref{sec:coleman}, and the proof occupies
Sections~\ref{sec:line-locus}--\ref{sec:join}.

\begin{main}[Algebraic content of the argument table]\label{D}
Let $E=\Q(\sqrt2,\sqrt{-3})$. In the rational pre-Bloch group of $E$
the 31 character projections of the appendix are independent. Their
exterior boundaries have rank 29. Seven explicit additional projections
give a basis of the full preimage of $\bigwedge^2 V_{\mathcal S}$,
where $V_{\mathcal S}$ is the rational span of units away from the
primes over $2,3,5,7$. Here a projected class means the signed Galois average of an
argument symbol in the quotient by five-term relations. Its boundary
is obtained by applying the same average to $y\wedge(1-y)$, where
multiplicative classes are taken modulo torsion and tensored with $\Q$.
For the formal period data of
Section~\ref{subsec:exterior},
\[
 \partial\boldsymbol\Gamma=-\boldsymbol\alpha\wedge\boldsymbol K .
\]
The exterior identity determines $\boldsymbol\alpha$ uniquely.
\end{main}
See Theorem~\ref{thm:exterior}, Theorem~\ref{basis} and
Proposition~\ref{inject}. These statements use no analytic endpoint
formula.

\begin{main}[Coefficients in every degree]\label{intro:allperiods}
For $p>7$, fix the formal representative $f$ of the N16 endpoint
in Section~\ref{sec:join}. Let $T$ denote the associated
six-dimensional transfer from the two adjacent-coefficient
matrices, so that $w(pn)=T(n)w(n)$ for $n\ge1$.
Each $[X^j]f$ and $[X^j]T$ can be obtained using iterated
$p$-adic integrals of rational forms of length at most $j+1$
and $j$, respectively. The endpoints and constants are explicit.
For $S,H$ determined by
\[
 S(0)=I,\qquad S(pX)T(X)=T(0)S(X),\qquad
 f(X)=\chi H(X)-pH(pX)T(X),
\]
the next normalized coefficient
$p^{-2}[X^2](HS^{-1/2})$ has the length-three formula
\eqref{eq:Htwo}. At $23$ its observable version is obtained
by passing to four coordinates before extracting the coefficient.
\end{main}
The proof is in Section~\ref{sec:allperiods}. It determines
the integration constants from an angular inversion, a value
at the cusp and a simultaneous sign change on the surface.

The length estimate leaves open which functions are needed.
At length three one can separate the two transports, then
integrate the resulting scalar words. This also keeps the
arguments independent of the degree of the Frobenius map.

\begin{main}[Classical functions at weight three]\label{intro:three6}
Let $\zeta_{24}$ be a primitive twenty-fourth root of unity and
$F=\Q(\zeta_{24},\sqrt5,\sqrt{-7})$. There is a finite,
effectively specified set $\mathcal E\subset F^\times$ independent
of $p$ with the following property. For every $p>7$, every entry
of $p^{-2}[X^2](HS^{-1/2})$ in Theorem~\ref{intro:allperiods}
is an $F$-linear combination of products of $\log_p$,
$\operatorname{Li}_2$ and $\operatorname{Li}_3$ at arguments
in $\mathcal E$, with total weight at most three. At $23$ this
also holds for the observable row of length four.
\end{main}
We use Coleman's polylogarithms with $\log_p p=0$. The
weights of the three functions are one, two and three.
Theorem~\ref{thm:classicalthree} gives a construction for the
individual transfer and row coefficients before normalization.
The proof specifies two possible routes and an integer test
for choosing one. The elementary divisors in Theorem~\ref{A}
play no role in the evaluation.

\section*{Proof strategy and dependencies}
\begin{center}
\begin{tikzpicture}[node distance=9mm and 8mm, every node/.style={font=\small,align=center},
box/.style={draw,rounded corners=2pt,text width=37mm,minimum height=10mm},
core/.style={box,thick,fill=black!5},ext/.style={box,draw=citeblue,dashed},
arr/.style={-{Stealth[length=2mm]}}]
\node[core] (a) {Theorem \ref{A}\\Smith factors};
\node[ext,right=of a] (e) {Transfer and row\\\cite[\S\S3--8]{boundary}};
\node[box,right=of e] (g) {Parameter change\\Lemma \ref{move}};
\node[core,below=of e] (b) {Theorem \ref{B}\\observable rank};
\node[box,below=of a] (q) {Finite matrices\\Section \ref{rank}};
\node[box,below=of g] (i) {Height identity\\Section \ref{heights}};
\node[core,below=of b] (c) {Corollary \ref{C}\\finite checks};
\node[box,below=of q] (v) {Argument table\\Appendix \ref{table}};
\draw[arr](a)--(b);\draw[arr](e)--(b);\draw[arr](g)--(b);
\draw[arr](q)--(b);\draw[arr](e)--(i);\draw[arr](i)--(c);
\draw[arr](b)--(c);\draw[arr](v)--(c);
\node[core,below=of v] (d) {Theorem \ref{D}\\projected classes};
\node[box,below=of c] (symb) {Exact exterior data\\Theorem \ref{thm:exterior}};
\node[ext,right=of symb] (bloch) {Bloch rank\\number field};
\draw[arr](v)--(d);\draw[arr](bloch)--(symb);\draw[arr](symb)--(d);
\end{tikzpicture}
\end{center}
Dashed boxes indicate inputs. The arrows into the corollary describe
the sampling tests. The next diagram describes the proof for all primes.
The horizontal paths give two proofs of the same comparison at the
marked point. They share the inputs from the upper row.
\begin{center}
\begin{tikzpicture}[x=4.75cm,y=1.61cm,>=Stealth,font=\small,
box/.style={draw,rounded corners=2pt,align=center,text width=4.15cm,minimum height=10mm,inner sep=2pt},
ext/.style={box,dashed,draw=citeblue},core/.style={box,thick,fill=black!5}]
\node[box] (a) at (0,0) {Appendices \ref{angular}, \ref{app:n}\\angular and block rows};
\node[box] (b) at (1,0) {Section \ref{sec:line-locus}\\surface and continuation};
\node[box] (c) at (2,0) {Section \ref{cusp}\\resonance and cusp};
\node[box] (v) at (1,-1) {Common frame\\equation \eqref{join:forms}};
\node[box] (f) at (0,-2) {Five-term certificate\\Proposition \ref{join:certificate}};
\node[box] (g) at (2,-2) {Regulator separation\\Lemma \ref{reggap}};
\node[ext] (k) at (2,-1) {Integral regulator\\\cite{BDG,BGK}};
\node[box] (t) at (0,-1) {Original arguments\\Appendix \ref{table}};
\node[core] (d) at (1,-2) {Theorem \ref{conj:coleman}\\Coleman rows};
\node[box] (r) at (0,-3) {Reduction\\Lemma \ref{lem:coleman-reduction}};
\node[core] (e) at (1,-3) {Theorem \ref{finiteconj}\\and Corollary \ref{C}};
\node[box] (p) at (2,-3) {Compression at 23\\equation \eqref{eq:projectedColeman}};
\foreach \a/\b in {a/b,b/c,b/v,c/v,t/v,t/f,v/f,v/g,k/g,f/d,g/d,d/e,r/e,p/e}
\draw[->](\a)--(\b);
\end{tikzpicture}
\end{center}
For the surface equation, the initial comparison is at the level of
rows in Appendix~\ref{app:n}. The two conic rows also follow directly
from Lemma~\ref{cusp:resonance}. Theorem~\ref{thm:discTower}
concerns the resulting family of primitives and is not needed for
the finite formula. Only the regulator route to the symbol comparison
uses the dashed box in this diagram.

There are two checks on the initial condition. Theorem~\ref{thm:rowdivision}
identifies the nine moments before the endpoint is discarded. Of these
nine directions four are exact differences. Alternatively, start with
the scalar identity \eqref{input}. At \(23\), passing from the six
coordinates to the four observable ones lowers the obstruction rank
from five to four. Theorem~\ref{thm:collisionlift} treats that loss by
an equivariant direct sum and a scalar generating function. This route
uses the elementary shift computation of Section~\ref{sec:line-locus},
then the cusp existence proof of Section~\ref{cusp}, before returning
to the initial value in Section~\ref{sec:line-locus}.

\begin{center}
\begin{tikzpicture}[x=4.7cm,y=1.55cm,>=Stealth,font=\small,
 proofbox/.style={draw,rounded corners=2pt,align=center,text width=39mm,minimum height=11mm},
 goal/.style={proofbox,thick,fill=black!6}]
\node[proofbox] (a) at (0,0) {Angular inversion\\Appendix~\ref{angular}};
\node[proofbox] (b) at (1,0) {Cusp value\\Equation~\eqref{cusp:initial}};
\node[proofbox] (c) at (2,0) {Surface differential\\Equation~\eqref{eq:fLd}};
\node[proofbox] (d) at (0,-1) {Rational integration\\Lemma~\ref{lem:ratopen}};
\node[goal] (e) at (1,-1) {All coefficients\\Theorem~\ref{thm:allperiods}};
\node[proofbox] (f) at (2,-1) {Normalization\\Prop.~\ref{prop:straighten}};
\node[goal] (g) at (1,-2) {Theorem~\ref{intro:allperiods}\\Equation~\eqref{eq:Htwo}};
\node[proofbox] (j) at (0,-2) {Scalar primitives\\Equation~\eqref{eq:Jprimitive}};
\node[proofbox] (p) at (2,-2) {Pole set\\Equation~\eqref{eq:classicalpoles}};
\node[goal] (t) at (1,-3) {Classical values\\Theorem~\ref{intro:three6}};
\draw[->](j)--(t);\draw[->](g)--(t);\draw[->](p)--(t);
\draw[->](a)--(b);\draw[->](b)--(e);\draw[->](c)--(e);
\draw[->](d)--(e);\draw[->](e)--(g);\draw[->](f)--(g);
\end{tikzpicture}
\end{center}
The marked-frame identities of Section~\ref{sec:join} apply
in each degree. Lemma~\ref{move} supplies the projection at 23.

\section{Elementary divisors of the sampling matrix}\label{sampling}
\begin{proof}[Proof of Theorem~\ref{A}]
Let $\delta_k$ be the least valuation of a $k$-rowed minor, with
$\delta_0=0$. In a term of a minor, a row of level $s_h$ paired with a
column of degree $j$ costs at least $s_hj$. To minimize the sum take
the lowest available levels and degrees, with multiplicities at most
$d$, and pair them in opposite order. Indeed interchanging two pairs in
the same order saves the product of the two differences.

For $k=dl$ the resulting bound is
\[
       \delta_{dl}\ge d\sum_{h<l}(l-1-h)s_h
         = d\sum_{j<l}S_j .
\]
Use the first $l$ block rows and columns. Strict increase forces every
minimizing term to use the reversed block pairing. The sum of these
terms, divided by the indicated power of $\pi$, reduces to
$\pm\prod_{h<l}\det D_{h,l-1-h}$, a unit. This proves equality.
For $k=dl+t$ with $0<t<d$, take $t$ extra copies of level $s_l$ and
degree $l$. In the reversed pairing $t$ of the copies of each level
$s_h$, $h<l$, now have degree $l-h$ instead of $l-1-h$. Level $s_l$
costs zero. Thus $\delta_{dl+t}\ge\delta_{dl}+tS_l$.
Successive differences of $\delta_k$ are the ordered Smith exponents,
so convexity gives the reverse inequality by interpolation between
$dl$ and $d(l+1)$. This proves the claimed list.

Write $x_{hi}=\pi^{s_h}u_{hi}$. The $i$th row of $D_{hj}$ is
$u_{hi}^{j}v_{hi}^t$, so these blocks satisfy the hypotheses.
The inverse loses at most $S_{L-1}$ digits, sharply as a uniform
matrix bound. Consider now one omitted coefficient of degree $k\ge L$
and an output coordinate in degree $j<L$. Cramer's rule replaces
one column of degree $j$ by one of degree $k$. In the ascending list
of degrees one entry in each group $j,\ldots,L-2$ increases by one,
and a final entry increases from $L-1$ to $k$. Reversing the pairing
therefore raises its cost by at least
\[
  \sum_{t=j}^{L-2}s_{L-1-t}+(k-L+1)s_0
       \ \ge\ S_{L-1-j}.
\]
The original determinant attains its lower bound. Division and
summation over all omitted terms give the asserted precision.
\end{proof}

\begin{corollary}\label{recovery}
Suppose $v(pn)\equiv J_0v(n)\pmod p$ for all $n\ge1$, with $J_0$
invertible over $\F_p$. If $v(u_i)$ for $d$ positive $p$-units $u_i$
form a basis modulo $p$, the observations $f(n)v(n)$ distinguish all
restricted rows. To recover $f_j$ modulo $p^e$ one may take
\[
 n=p^hu_i,\quad 0\le h<L,\quad
 \binom{L-1-j}{2}\ge e,\quad P=e+\binom{L-1}{2},\qquad L>j.
\]
\end{corollary}
\begin{proof}
The columns at each level are a basis since their common change modulo
$p$ is $J_0^h$. Apply Theorem~\ref{A} with $s_h=h$. Each coefficient is
determined modulo all powers of $p$.
\end{proof}
The observations here are normalized. In \eqref{input} the raw
numerator must be known to $P+2+2h$ digits at level $h$. For instance,
a constant coefficient to six digits requires $L=5$ and $P=12$.
For short computations the next one-level interpolation is cheaper.

\section{Short sampling matrices for N16}\label{rank}
\subsection{Analytic input}
Write $\omega(i)=\min_{k\ge i}(k-v_p(k!))$. We use the following
consequences of the full-block transfer and the retained endpoint in
\cite[\S\S3--4, especially pp.~14--15, and \S\S6--8]{boundary}.
There exist integral restricted $f,T$ satisfying \eqref{input} and
\begin{equation}\label{transfer}
 w(pn)=T(n)w(n),\quad T(0)=J,\quad
 v_p([X^i]T)\ge\omega(i),\quad
 v_p([X^i]f)\ge\omega(i+1)-1\quad(i>0).
\end{equation}
Here $T$ is the tensor of the first adjacent transfer with the
symmetric square of the second, times $(\lambda^{p-1})^X$.
The individual constant signs are the characters of $-192$ and
$-600$, respectively. Products preserve the bound since
$v_p((u+v)!)\ge v_p(u!)+v_p(v!)$, and exponentiating a logarithm
in $p\Z_p$ has the same bound. We use no explicit logarithmic
evaluation of the matrix in order to reconstruct it.
Put
\[
 a=f(0),\quad b=f'(0)/p,\quad K=JT'(0)/p,\quad
 T(X)=J+pXJK+O(p^2X^2).
\]
Throughout, $O(p^i X^j)$ belongs to the indicated ideal in the
restricted series ring. The factorial estimate
$v_p(k!)\le(k-1)/(p-1)$ for $k\ge1$ shows that for $L<p-1$
both series truncate modulo $p^L$ in degrees less than $L$.
This stronger estimate is needed at $L=3$ and above.

\subsection{One-level interpolation}
For a column $u(n)$ set
\[
     A_L(u;n)=(u(n)^t,nu(n)^t,\ldots,n^{L-1}u(n)^t).
\]
When rows of this form span modulo $p$, any unit minor recovers a
polynomial row of degree below $L$ from its scalar observations
modulo $p^L$. The same matrix recovers each output row of a transition
using the next columns. The truncation above is what allows this
argument for $f$ and $T$.

\begin{lemma}\label{gcd}
Let $D_i$ be the determinant of the twelve rows $A_2(U;n)$ beginning
at $n=i$. Then
\begin{align*}
 \gcd(D_1,D_2)&=11G,\qquad \gcd(D_1,D_2,D_{11})=G,\\
 G&=2^{205}3^{99}5^{18}7^{83}23^8.
\end{align*}
\end{lemma}
\begin{proof}
Here is a finite integer calculation specifying the full certificate.
For each of the two pairs $(b,c)$ begin with $t_0=1,t_1=b$ and use
\begin{equation}\label{tri}
 (n+1)t_{n+1}=(2n+1)bt_n-n(b^2-4c)t_{n-1}.
\end{equation}
This follows by differentiating $(1-2bX+(b^2-4c)X^2)^{-1/2}$,
the generating function obtained by binomial expansion. Stop at index
22, form the six products in the stated order, concatenate each row
with its multiple by $n$, and take integer determinants. Euclidean
division on the first two gives $11G$ and including the third gives
$G$, as certified by \texttt{minor.py}. As an independent check at
11, the first six rows of $U^t$ have determinant $7\bmod 11$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{B} away from 23]
Scaling by $\lambda^n$ preserves rank. For $p>13$ distinct from 23,
the first thirteen indices are units and include six independent
columns by the lemma. At 13 the determinant on rows 1 through 12 of
$A_2(U;n)$ is $5$ modulo 13. At 11 use the six columns of the last
check for Corollary~\ref{recovery}, and $D_{11}$ for the two-term
interpolation. This proves uniqueness, arbitrary precision recovery
and the stated short bounds. The raw precision for the two terms is
$4+2v_p(n)$, including at 11 and 22.
\end{proof}

\section{When two trinomial parameters coincide modulo a prime}\label{collision}
\begin{lemma}[Change in the second parameter]\label{move}
Let $p$ be odd and $b,c\in\Z_p$, with $c\Delta$ a unit for
$\Delta=b^2-4c$. For $\delta\in p\Z_p$ and
$V_n(c)=(T_n(b,c),T_{n-1}(b,c))^t$, there is a matrix
$P(X)\in{\rm GL}_2(\Z_p\langle X\rangle)$ with
\[
 V_n(c+\delta)=P(n)V_n(c),\qquad P\equiv I\pmod p,\qquad
 v_p([X^i]P)\ge\omega(i).
\]
Moreover $P(0)=\diag(1,\sqrt{\Delta/(\Delta-4\delta)})$, using the
root congruent to one.
\end{lemma}
\begin{proof}
Homogeneity and $\partial_b T_n=nT_{n-1}$ give
$2c\,\partial_cT_n=n(T_n-bT_{n-1})$. Use \eqref{tri} in the second
coordinate to remove $T_{n-2}$. The result, valid also at $n=1$, is
\[
 \partial_c V_n=C(n,c)V_n,\quad
 C(X,c)=\frac1{2c}
 \begin{pmatrix}
 X&-bX\\ bX/\Delta& X-1-(2X-1)b^2/\Delta
 \end{pmatrix}.
\]
Put $P_0=I$ and $P_{k+1}=\partial_cP_k+P_k C$ as rational functions.
The entries are polynomials of degree at most $k+1$ in $X$ with
denominators supported on $2,c,\Delta$. Thus
$P=\sum_{k\ge0}\delta^k P_k/k!$ is restricted with the indicated
bounds and equals the Taylor shift on every $V_n$. It is invertible
by reduction. At $X=0$ the lower diagonal coefficient of $C$ is
$2/\Delta$ and all other entries vanish. Its scalar equation gives
the displayed square root.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{B} at 23]
Put $c=49$ and $c'=294/144=49/24$. Their difference is
$-23\cdot49/24$. Homogeneity and the lemma give
\[
  \binom{z_n}{z_{n-1}}=
  12^n\diag(1,1/12)P(n)\binom{x_n}{x_{n-1}}.
\]
Write $D(X)=\diag(1,1/12)P(X)$. Substitution of $(Z,T)^t=D(X)(x,y)^t$ into
\[
(xZ^2,xZT,xT^2,yZ^2,yZT,yT^2)^t
\]
defines a six-by-four matrix
$B(X)$ on the cubic monomials. Then $w(n)=B(n)v(n)$.
Modulo 23 the rows numbered $0,1,2,5$ of $B$ give an invertible
constant diagonal matrix, so their determinant is a unit of the
restricted ring. Thus $f\mapsto fB$ is split surjective and its kernel
is free on the two remaining row relations. In particular there are
indistinguishable analytic rows even with exact observations at every
length.

The four cubic coordinates have transfer $T_4$ from the symmetric
cube of the first adjacent transfer times $((144\lambda)^{p-1})^X$.
Its constant is $J_4=\diag(1,\chi,1,\chi)$. For
$u(n)=(x^3,x^2y,xy^2,y^3)^t$ the first four rows of $A_1(u;n)$
and the first eight of $A_2(u;n)$ have determinants $8$ and $14$
modulo 23 respectively, by \eqref{tri}. Thus Corollary~\ref{recovery}
makes the compressed row unique. Both $B$ and $T_4$ satisfy the
coefficient bound for $T$. Applying the two-term interpolation to
$fB$ proves the last assertion.
\end{proof}

\begin{corollary}[Several colliding factors]\label{many}
Let an adjacent column be a unit exponential times the tensor product
of symmetric powers of $V_n$ for finitely many pairs $(b_i,c_i)$ over
$\Z_p$, with $p$ odd and $b_i,c_i,b_i^2-4c_i$ units. Group the pairs
by $c_i/b_i^2\bmod p$ and let $m_g$ be the total symmetric degree in
group $g$. The column factors through a split analytic submodule of
rank $\prod_g(m_g+1)$. This is the observable rank if the resulting
columns admit an invertible common transition modulo $p$ and contain
a basis at positive $p$-unit indices.
\end{corollary}
\begin{proof}
Normalize each $b_i$ to one, absorbing $b_i^n$ into the exponential
and $b_i^{-1}$ into the second coordinate. In each group use
Lemma~\ref{move} from one fixed representative, and substitute the
resulting linear forms into the symmetric monomials. Reduction gives
all monomials in two variables of total degree $m_g$, some repeated,
each times a unit. Indeed every integer from zero to $m_g$ is a sum
of exponents within the individual degree bounds. Selecting one copy
of each gives a unit minor. Tensor these splittings and apply
Corollary~\ref{recovery} to the reduced column under the extra hypotheses.
\end{proof}

\section{Exact orders at every height}\label{heights}
\begin{proposition}\label{heightid}
For every $m,r\ge1$, with $N=mp^{r-1}$,
\begin{align*}
 Z_r(m)/m^3&=R(N)w(N),\\
 R(X)&=\frac{f(p^2 X)T(pX)T(X)-f(X)}{pX},\\
 R(0)&=a(K+pJKJ)+(p^2-1)b,\qquad R(X)-R(0)\in pX\Z_p\langle X\rangle^6 .
\end{align*}
The quotient is integral, and its values at $r+2$ and $r$ agree
modulo $p^r m$. In particular
\begin{equation}\label{rowvalue}
 Z_r(m)/m^3\equiv(aK-b)J^{r-1}w(m)\pmod p .
\end{equation}
\end{proposition}
\begin{proof}
Apply \eqref{input} at $p^2N$ and $N$, subtract, and use
\eqref{transfer} twice. The scalar outside the numerator before
normalization is $p^6 N^2$. The constant cancels by $J^2=I$.
The linear coefficient of the product of transfers is
$pK+p^2JKJ$ and every higher term is divisible by $p^2$. This
gives the stated coefficients. Since $w(p^2N)\equiv w(N)\bmod pN$,
the congruence follows. Modulo $p$ the one-step transition is $J$.
\end{proof}

\begin{proof}[Proof of the valuation assertion in Corollary~\ref{C}]
Take $L=3$ on indices $1,\ldots,18$. Solve with $A_3(w;n)$ against
the seven columns $(Y(n),w(pn)^t)$. The system recovers both jets
modulo $p^3$. Put $H=T'(0)$ for this calculation. The constant row is
\[
       R(0)=\{a(JH+pHJ)+(p^2-1)f'(0)\}/p .
\]
It is thus known modulo $p^2$. At heights 1 and 2 the replacements of
$R(N)$ by $R(0)$ cost errors in $p$ and $p^2$, respectively. Exact
integer recurrence, summation with the common denominator $(-60000)^n$
and rational inversion give the following certificate.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$p$&$\det A_3\bmod p$&$R(0)w(1)\bmod p$&$R(0)w(p)\bmod p^2$&$Z_2(1)/p\bmod p$\\
\midrule
239&14&184&3346&14\\
349&112&83&61075&175\\
\bottomrule
\end{tabular}
\end{center}
The script \texttt{exact18.py} uses the unit determinants displayed
here. The independent modular calculation \texttt{next\_digit.py}
also uses four extra nodes and repeats at two higher precisions.
Proposition~\ref{heightid} propagates the nonzero digits to all
heights of the same parity. No dilogarithm evaluation enters.
\end{proof}

\section{The finite dilogarithms}\label{finite}
In $\mathcal R=\Z_p[h,s]/(h^2-2,s^2+3)$ use the automorphism
$\sigma(h)=\tau h,\ \sigma(s)=\chi s$. For a unit $y$ set
$\mathcal Q(y)=p^{-1}\log_p((\sigma y)^p/y)$ and $Q(y)=
\mathcal Q(y)\bmod p$. This equals $((\sigma y)^p/y-1)/p\bmod p$
and requires the specified lift modulo $p^2$. For $y,1-y$ units put
\[
 \mathcal L_2(y)=\sum_{k=1}^{p-1}\frac{y^k}{k^2},\qquad
 \mathcal D_p(y)=\frac{\sigma(\mathcal L_2(y))}{1-y}
 +\frac{Q(y)Q(1-y)}2+\frac{yQ(y)^2}{2(1-y)}\pmod p.
\]
Use the basis $(e_0,e_1,e_2,e_3)=(1,h,s,hs)$ with $[e_j]$ for
coefficient extraction. Write
\begin{align*}
 u&=[h]Q(1+h),& v'&=[h]Q(3+h),& g&=[s]Q(2+s),\\
 w'&=[hs]Q(1+2hs),& l&=[hs]Q(1+hs),& q_i&=Q(i).
\end{align*}
The logarithmic row and the dilogarithmic combination of Appendix~\ref{table} are
\begin{align*}
 \alpha_0&=\alpha_5=0,\quad \alpha_1=(128000u-308000v')/21,\quad
 \alpha_2=220000g,\\
 \alpha_3&=(27200q_2+32400q_3-30800q_7)/21,\qquad
 \alpha_4=(1840000w'+2464000l)/7,\\
 \Gamma_p&=\tfrac1{63}\sum_{\nu=1}^{31}
           c_\nu[e_{j_\nu}]\mathcal D_p(y_\nu).
\end{align*}
The appendix prints the complete data. We specify the matrix on
the prediction side separately. Use $\Delta_1=-192,\ \Delta_2=-600$,
$c_1'=49,\ c_2'=294$ and $\eta_1=\chi,\ \eta_2=\eta$.
With the indicated lifts let
\begin{align*}
 l_1&=[s]\mathcal Q(2+s)/4,\qquad l_2=[hs]\mathcal Q(1+hs)/5,\\
 L_i&=\begin{pmatrix}
 \mathcal Q(c'_i)/2 & \Delta_i l_i\\
 -l_i&\mathcal Q(\Delta_i)-\mathcal Q(c'_i)/2
 \end{pmatrix},\\
 K^{\rm log}&=\mathcal Q(\lambda) I+L_1\otimes I_3+
 I_2\otimes {\rm d}\Sym^2(L_2).
\end{align*}
Here $\mathrm d\Sym^2(L)=[T]\Sym^2(I+TL)$ acts on monomials.
The exact identification $K=K^{\rm log}$ is proved in Appendix~\ref{angular}. Only its explicit
right side is needed to define the test. The finite assertion reads
\begin{equation}\label{prediction}
 \frac{Z_r(m)}{m^3}\equiv
 \chi\big(\tfrac12\alpha K^{\rm log}-\Gamma_p\big)J^{r-1}w(m)
 \pmod p .
\end{equation}
The case $m=1$ is the original proposal. The following is stronger
at full rank.
\begin{theorem}\label{finiteconj}
For $p>7,\ p\ne23$, the three complete rows satisfy
\[
 a\equiv\chi\alpha,\quad b\equiv\chi(\tfrac12\alpha K^{\rm log}+\Gamma_p),
 \quad aK-b\equiv\chi(\tfrac12\alpha K^{\rm log}-\Gamma_p)\pmod p .
\]
At 23 use the first two coefficients after multiplication by $B(X)$
as in \eqref{eq:projectedColeman}, and the last row on $B(0)$.
\end{theorem}

\noindent The proof is completed in Section~\ref{sec:join}.
\subsection{Independent finite verification}
\begin{proof}[Direct check through 32000]
At full rank \texttt{jet.py} solves the system of Lemma~\ref{gcd}
with scalar right side $\lambda^{-n}Y(n)$ modulo $p^2$. To find
$K\bmod p$ independently of the logarithms, use each unscaled pair
$V$ at indices $n=1,2$ and solve
\[
 L_i V(n)\equiv\frac{\diag(1,\eta_i)V(pn)-V(n)}{pn}\pmod p.
\]
The determinants of the two input columns are $-2c_i'$, units.
Take the derivative of the tensor product and add the scalar
$(\lambda^{p-1}-1)/p$. The analogues of \eqref{transfer} for
individual factors justify this step. For each prime
\texttt{compare.py} computes the right sides by arithmetic in
$\mathcal R/p^2$ and descending Horner evaluation of the finite
dilogarithm. The comparison is entry by entry for all three rows.

At 23 solve on cubic coordinates with the first eight indices. For a
candidate pair $(a',b')$ on the six columns, subtract
$(a'+pn b')w(n)$ from $Y(n)$ before interpolation.
Since $B(X)=B_0+pXB_1+O(p^2X^2)$, agreement of the observable pair
modulo $p$ is equivalent to a residual constant in $p\Z_p^4$ and
a residual linear coefficient in $p^2\Z_p^4$. The latter is invariant
under choices of lifts of $a'$. With least nonnegative lifts,
\texttt{projected.py} gives residual coefficients
$(0,299,276,0)$ and $(0,0,0,0)$ modulo $529$. Direct recovery of
the compressed transfer from the four cubic columns gives
\[
 a_4=(0,18,1,0),\quad b_4=(12,8,12,10),\quad
 a_4K_4-b_4=(12,3,13,16)\pmod{23}.
\]
The last is also the candidate last row multiplied by $B_0$.
As $JB_0=B_0J_4$ and $B(n)\equiv B_0\bmod p$, this suffices for
both parities. At all other primes equality of the six entries
suffices by \eqref{rowvalue}. The finite certificate is summarized
below. The last column concerns $m=1$ only.
\begin{center}
\begin{tabular}{lrrl}
\toprule
Primes & Count & Failed row tests & Primes with a zero digit\\
\midrule
$11\le p\le32000$, $p\ne23$ &3427&0&17, 239, 349 (even)\\
$23$ &1&0&none (digits 7 and 5)\\
\bottomrule
\end{tabular}
\end{center}
The recurrence precision is justified in Section~\ref{sec:coleman}.
The exact finite comparisons and their inputs are included for replication.
\end{proof}
The earlier result on weighted Lucas sums \cite{lucas} evaluates a
different boundary using the Coleman dilogarithm. Here one needs the two analytic coefficients in the next section.
\section{A Coleman lift and the analytic boundary}\label{sec:coleman}

We give an exact normalization of the boundary and an explicit
evaluation of two of its coefficients. The normalization applies to
any finite rank with an involutory constant transfer. It separates
the logarithmic correction from the proposed dilogarithmic contribution.
Throughout this section \(p>7\).

\subsection{Removing the transfer}

Write \(T(0)=J\), \(J^2=I\), \(K=JT'(0)/p\). The matrices and rows
below belong to the ring of restricted power series over
\(\mathbb Z_p\). We use the estimates \(T-J\in pX\) and
\(f=a+pXb+O(p^2 X^2)\), with integral restricted quotients.
Define
\[
 T_{[m]}(X)=T(p^{m-1}X)\cdots T(X),\qquad T_{[0]}(X)=I.
\]

\begin{proposition}\label{prop:straighten}
There are unique restricted matrices \(S\) and rows \(H\) satisfying
\begin{equation}\label{eq:straighten}
 S(0)=I,\qquad S(pX)T(X)=J S(X),\qquad
 f(X)=\chi H(X)-pH(pX)T(X).
\end{equation}
In fact
\[
 S(X)=\lim_{m\to\infty}J^mT_{[m]}(X),\qquad
 H(X)=\chi\sum_{m\ge0}(\chi p)^m f(p^m X)T_{[m]}(X).
\]
In particular \(S-I\in pX\) and \(H-H(0)\in pX\). Put
\[
 K_\infty=\frac{S'(0)}p=\frac{K+pJKJ}{1-p^2},
 \qquad H_0=H(0),\qquad
 H_1=\frac{(H S^{-1/2})'(0)}p .
\]
Then
\begin{align}
 a&=H_0(\chi I-pJ),\label{eq:ca}\\
 b&=(H_1+\tfrac12 H_0K_\infty)(\chi I-p^2J)-pH_0JK,\label{eq:cb}\\
 aK_\infty-b&=(\tfrac12 H_0K_\infty-H_1)(\chi I-p^2J).\label{eq:cz}
\end{align}
\end{proposition}
\begin{proof}
The successive differences of the products for \(S\) are in
\(p^{m+1}X\), and the terms of the series for \(H\) are in \(p^m\).
Taking limits gives \eqref{eq:straighten}. Iteration gives uniqueness
since \(S(p^mX)\to I\) and \(p^mH(p^mX)\to0\).
The binomial series about the identity defines \(S^{-1/2}\).
Differentiating the first transfer identity gives
\(K=K_\infty-pJK_\infty J\), which is inverted using \(J^2=I\).
The constant and linear coefficients of the last identity now give
\eqref{eq:ca} and \eqref{eq:cb}. For \eqref{eq:cz}, first multiply
that identity on the right by \(S^{-1}\) to obtain
\[
 f S^{-1}=\chi H S^{-1}-p(H S^{-1})(pX)J.
\]
Extract its linear coefficient and divide by \(-p\).
\end{proof}

This normalization also has a direct interpretation. For \(n>0\),
the endpoint relation gives
\[
 W(n)+p n^2 H(n)w(n)=\lim_{m\to\infty}\frac{W(p^m n)}{(\chi p)^m}.
\]
Indeed, the left side is multiplied by \(\chi p\) under \(n\mapsto pn\)
by \eqref{eq:straighten}. The correction at \(p^m n\) tends to zero
after division by \((\chi p)^m\).

\begin{proposition}\label{prop:exactparity}
For \(r=1,2\) and any positive integer \(m\), the parity limit is
\[
 \lim_{k\to\infty}\frac{Z_{r+2k}(m)}{m^3}
  =(1-p^2)(aK_\infty-b)J^{r-1} S(m)w(m).
\]
\end{proposition}
\begin{proof}
Set \(g=f S^{-1}\). At \(N=mp^{j-1}\) write the normalized boundary
as \(f(N)w(N)=g(N)J^{j-1}S(m)w(m)\).
The difference over two steps divided by \(pN\) involves the row
\((g(p^2N)-g(N))/(pN)\). This tends to
\((p^2-1)g'(0)/p=(1-p^2)(aK_\infty-b)\).
\end{proof}

\subsection{The modified dilogarithm}

Let \(\sigma\) act on \(h,s\) by the two Frobenius signs, and use all
factors of the finite \'etale algebra with \(h^2=2,\ s^2=-3\).
In particular \(\sigma^2=1\). Use the logarithm killing roots of unity,
and Coleman's \(p\)-adic dilogarithm componentwise. For \(y,1-y\)
units put
\[
 Q_\infty(y)=-\frac{\log_p y}{p},\qquad
 \mathcal D_\infty(y)=
 -\frac{\operatorname{Li}_2(y)+\tfrac12\log_p y\log_p(1-y)}{p^2}.
\]
Thus \(p^{-1}\log_p((\sigma y)^p/y)
=Q_\infty(y)-pQ_\infty(\sigma y)\).
Let \(\alpha_\infty,\Gamma_\infty\) denote the same logarithmic row and
the same 31-term row as \(\alpha,\Gamma_p\), respectively, with
\(Q_\infty,\mathcal D_\infty\) replacing \(Q,\mathcal D_p\).
In \(K^{\rm log}\), replacing \(\mathcal Q\) by
\(Q_\infty\) throughout gives \(K_\infty\). Indeed, a rational argument contributes the
factor \(1-p\) in \(K\), while either off-diagonal logarithm contributes
\(1-p\eta_i\). This gives precisely \(K=K_\infty-pJK_\infty J\).

\begin{lemma}\label{lem:coleman-reduction}
The two quantities \(Q_\infty,\mathcal D_\infty\) are integral and
reduce to \(Q,\mathcal D_p\). In particular
\[
 \mathcal D_\infty(y)\equiv
 \frac{\sigma(\mathcal L_2(y))}{1-y}
 +\frac{Q(y)Q(1-y)}2+\frac{yQ(y)^2}{2(1-y)}\pmod p.
\]
\end{lemma}
\begin{proof}
The logarithms of units lie in \(p\) times the ring of integers.
Put \(z=\sigma y\), \(\delta=\log_p(z^p/y)\), and write
\[
 E(z)=\operatorname{Li}_2(z)-p^{-2}\operatorname{Li}_2(z^p),\qquad
 V(y)=p^2E(z)+\operatorname{Li}_2(z^p)-\operatorname{Li}_2(y).
\]
By the Coleman measure formula in \cite[Proposition~2.1]{Besser},
\(E(z)\) is integral and reduces to
\(\mathcal L_2(z)/(1-z^p)\). Since \(z^p\equiv y\bmod p\), the
Taylor expansion in the logarithmic coordinate gives
\begin{equation}\label{eq:disc-expansion}
 \operatorname{Li}_2(z^p)-\operatorname{Li}_2(y)
 =-\delta\log_p(1-y)+
 \sum_{k\ge2}\frac{\delta^k}{k!}
       (y\partial_y)^{k-2}\frac{y}{1-y}.
\end{equation}
The rational functions are integral here. The sum from \(k=3\)
lies in \(p^3\) by the factorial bound.
In particular \(V(y)\in p^2\). By definition,
\(V(y)=p^2\operatorname{Li}_2(z)-\operatorname{Li}_2(y)\), so
\[
 -\operatorname{Li}_2(y)=\frac{V(y)+p^2 V(z)}{1-p^4}.
\]
This proves integrality after division by \(p^2\).
Since \(\delta/p\equiv Q(y)\bmod p\), the first two Taylor terms
give \(Q(y)Q(1-y)+yQ(y)^2/(2(1-y))\) after division by \(p^2\).
Subtracting the half-product gives the stated reduction.
\end{proof}

\subsection{The explicit evaluation}

\begin{theorem}\label{conj:coleman}
For \(p\ne23\), the normalized N16 rows satisfy
\[
              H_0=\alpha_\infty,\qquad H_1=\Gamma_\infty .
\]
At \(23\) the assertion concerns only the observable rows, as specified
below.
\end{theorem}
The proof is completed in Section~\ref{sec:join}.

Equivalently define the two explicit rows by
\begin{align}
 a_*&=\alpha_\infty(\chi I-pJ),\label{eq:astar}\\
 b_*&=(\Gamma_\infty+\tfrac12\alpha_\infty K_\infty)
           (\chi I-p^2J)-p\alpha_\infty JK.\label{eq:bstar}
\end{align}
For \(p\ne23\) the claim is \(a=a_*, b=b_*\), since the two diagonal
matrices on the right are units. Reducing modulo \(p\) gives the
six-coordinate finite formula. The exact expression for the combination
in Proposition~\ref{prop:exactparity} is
\[
 aK_\infty-b=(\tfrac12\alpha_\infty K_\infty-\Gamma_\infty)(\chi I-p^2J).
\]
This implication uses the full theorem.

For precision about the exceptional prime, write \(w(n)=B(n)w_4(n)\)
with \(w_4(n)=v(n)\), the cubic column in the
monomial basis. Put \(B_0=B(0)\) and \(B_1=B'(0)/p\). At \(23\) the
two assertions are precisely
\begin{equation}\label{eq:projectedColeman}
  aB_0=a_*B_0,\qquad bB_0+aB_1=b_*B_0+a_*B_1 .
\end{equation}
These are the first two normalized coefficients of the compressed
boundary \(fB\). In zero-based indices, row \(i\) of \(B_0\)
is \(c^{i\bmod 3}\) times the coordinate row at
\(\lfloor i/3\rfloor+(i\bmod 3)\), where
\(c^2=8/25\) and \(12c\equiv1\bmod 23\). This follows from the
constant angular transport, with \(12c\) the ratio of the initial
and final square roots of the discriminant after rescaling.
For the derivative, let \(T_4,J_4,S_4,K_{\infty,4}\) be the
four-dimensional counterparts in Proposition~\ref{prop:straighten}.
The same transfer applied before or after changing the angular argument
gives \(T(X) B(X)= B(pX) T_4(X)\). Indeed both sides agree on the
physical columns \(w_4(n)\), which determine each analytic row.
Consequently \(S(X)B(X)=B_0 S_4(X)\), by iteration and
\(JB_0=B_0J_4\). Differentiation gives
\[
 B_1=B_0 K_{\infty,4}-K_\infty B_0.
\]
Here \(K_{\infty,4}\) uses the scalar \(Q_\infty(144\lambda)\)
and the derivative of the symmetric cube of the first angular factor.
In particular, simply projecting the second proposed row by \(B_0\)
would omit a term.

\subsection{Tests beyond the finite formula}

The following checks compare prefix sums against the Coleman expressions.
Each entry in the two precision columns is the exponent of \(p\) in
the modulus. The last two rows repeat selected primes at higher precision.
\begin{center}
\begin{tabular}{lrrrr}
\toprule
Prime range & Primes & Rank & \(a\) & \(b\)\\
\midrule
\(11\le p<1000,\ p\ne23\) & 163 & 6 & 12 & 11\\
\(23\), projected & 1 & 4 & 12 & 11\\
\(239,349\) & 2 & 6 & 24 & 23\\
\(23\), projected & 1 & 4 & 24 & 23\\
\bottomrule
\end{tabular}
\end{center}
All entries agreed. These are finite computations, and the step
identifying the boundary with the specific logarithms and 31
dilogarithms is proved separately in Section~\ref{sec:join}.

\paragraph{Coleman side.}
For \(d\) digits in \(b\), work modulo \(p^{d+2}\) before the
division by \(p^2\). Compute the logarithm of a unit \(y\) from
\(\log_p(y^{p^2-1})/(p^2-1)\).
For the depleted function, let \(t=z^p\). Modulo \(p^d\) one has
\[
 E(z)\equiv\sum_{a=1}^{p-1}\frac{z^a}{a^2}
   \sum_{j=0}^{d-1}(j+1)(-p/a)^j
      (t\partial_t)^j\frac{1}{1-t}.
\]
Indeed in the measure formula used above, the mass of
\(b+p^k\mathbb Z_p\) is \(z^b/(1-z^{p^k})\)
for \(0\le b<p^k\). On the residue class \(a+p\mathbb Z_p\),
expand \((a+pu)^{-2}\) to \(d\) terms. The moments in \(u\) follow
by differentiating the finite geometric sum in \(t\), then dividing
by \(1-t^{p^{k-1}}\). Derivatives hitting the numerator
\(1-t^{p^{k-1}}\) tend to zero, and its value is a unit.
This proves the displayed formula. In \eqref{eq:disc-expansion} and
in the ordinary logarithm series, omit indices \(k\) with
\(k(p-2)>(d+1)(p-1)\) and higher. Their valuations before normalization
are at least \(d+2\). The code factors off \(p\) from the displacement
before dividing by the factorial.

\paragraph{Prefix side.}
Let \(P\) be the precision for the normalized observations. The earlier
coefficient estimate gives \(v_p([X^i]f)\ge i(p-2)/(p-1)\), by
\(v_p(k!)\le(k-1)/(p-1)\) for \(k\ge1\). This weaker bound is preserved
under multiplication by the angular transport at \(23\). Keep the
degrees below \(L\) where \(L(p-2)>(P-1)(p-1)\).
On consecutive nodes solve for all those coefficients using elimination
modulo \(p^P\), with a pivot of least valuation in the active submatrix
and row and column permutations. If that valuation is \(e\), the entire
active submatrix is divisible by \(p^e\). The right side is also divisible
since a solution exists. Subtract multiples of the pivot row without
dividing it, so the remaining rows keep precision \(P\). On back
substitution every entry in the pivot row has at least its pivot's
valuation. The total loss is thus bounded by the largest pivot
valuation, not their sum. Increase \(P\) until this leaves at least
\(d+1\) digits, then divide the linear coefficient by \(p\).
For the first two lines of the table the maximum loss was two digits.

For a largest sample node \(A\), let \(h_A=\lfloor\log_p A\rfloor\).
The raw sums use \(P+2+2h_A\) digits to cover division by \(p^2n^2\).
The trinomials use a further \(1+h_A\) digits. To see sufficiency,
write \(C=1-2bt+(b^2-4c)t^2\) and \(Y=C^{-1/2}\).
If the computed polynomial \(Y_*\) has constant one and recurrence
defect \(R=CY_*'+C'Y_*/2\), then
\(Y_*-Y=Y\int_0^t Y R\,dt\). Through degree \(pA\), integration loses
at most \(1+h_A\) digits. The modular recurrence enforces the defect
congruence at full working precision before each division.

The files \texttt{verify\_coleman.py} and \texttt{coleman.py} reproduce
the computations. For the last two rows run
\texttt{python coleman.py 23 23 239 349}, with the first argument
specifying \(d\). All comparisons use the original coefficient table.

\subsection{An exact exterior identity behind the table}
\label{subsec:exterior}

The logarithmic row and the 31 arguments admit a joint test over
a number field, independent of every prime cutoff.
Let \(E=\mathbb Q(h,s)\), \(e=(1,h,s,hs)\), and denote by
\(\pi_j=\frac14\sum_{\sigma\in\operatorname{Gal}(E/\mathbb Q)}
(\sigma e_j/e_j)\sigma\) the character projectors, indexed from zero.
Write \(V=E^\times\otimes_{\mathbb Z}\mathbb Q\), with
\(\langle y\rangle\) the additive class of \(y\).
Use the rational pre-Bloch group \(\mathcal P(E)_{\mathbb Q}\),
generated by \([y]\) for \(y\in E\setminus\{0,1\}\) modulo five-term
relations, with boundary
\[
 \partial[y]=\langle y\rangle\wedge\langle1-y\rangle
 \quad\text{in }\bigwedge\nolimits^2_{\mathbb Q} V .
\]
The kernel is the rational Bloch group.
To handle coordinate extraction, extend scalars to \(E\) after taking
the projectors. Put \(\mathfrak{l}_j(y)=e_j^{-1}\pi_j\langle y\rangle\).
Write \(\boldsymbol\alpha,\boldsymbol K\) for
\(\alpha_\infty,K_\infty\) with each coordinate of \(Q_\infty\)
replaced by \(\mathfrak{l}_j\) of the same argument. Rational arguments use \(\mathfrak{l}_0\).
Define the row of classes
\[
 \boldsymbol\Gamma=\frac1{63}
    \sum_{\nu=1}^{31}c_\nu e_{j_\nu}^{-1}\pi_{j_\nu}[y_\nu].
\]
These operations use only multiplicative relations and the table.
In particular they require no assumptions on independence of
\(p\)-adic logarithms.

\begin{theorem}\label{thm:exterior}
For \(k=0,\ldots,5\) one has
\begin{equation}\label{eq:exterior}
 \partial\boldsymbol\Gamma_k
    =-\sum_{i=0}^{5}\boldsymbol\alpha_i\wedge \boldsymbol K_{ik}.
\end{equation}
The 31 rational classes \(\pi_{j_\nu}[y_\nu]\) are linearly independent
in \(\mathcal P(E)_{\mathbb Q}\). Their boundaries span a space
of dimension \(29\), and the span of the classes is the full inverse
image of that space under \(\partial\).
\end{theorem}

\begin{proof}
Use the following ordered coordinates of \(V\otimes_{\mathbb Q}E\):
\[
\begin{split}
 &\mathfrak{l}_0(2),\mathfrak{l}_0(3),\mathfrak{l}_0(5),\mathfrak{l}_0(7),\mathfrak{l}_1(1+h),\mathfrak{l}_1(3+h),\\
 &\hspace{35mm}\mathfrak{l}_2(2+s),\mathfrak{l}_3(1+2hs),\mathfrak{l}_3(1+hs).
\end{split}
\]
They are independent. Distinct characters are separated by projection
on the \(V\) factor. In the first component use rational valuations.
For the \(h\) component, \(3+h\) has norm seven with conjugate primes
distinct, and \(1+h\) is a unit of infinite order. The \(s\) component
has a nontrivial ratio of conjugates over seven. In the \(hs\)
component the norms are \(25,7\), and again the primes in each pair
of conjugates are distinct. For example \(1+2hs\) and \(1-2hs\)
cannot share a prime above five since they sum to two.

Here are details of the rational calculation for
\eqref{eq:exterior}, with an exact certificate in \texttt{symbol.py}.
Let \(m(y)\) be the nine coefficients of the four \(\mathfrak{l}_j(y)\),
placed together in the indicated character blocks. For \(j=0\) they
are the four prime valuations of the norm divided by four.
For \(j>0\), take the norm \(N_j(y)\) to
\(\mathbb Q(e_j)\), and write a bar for the quadratic conjugation.
The computation verifies, for \(y=y_\nu,1-y_\nu\), identities
\[
 \frac{N_j(y)}{\overline{N_j(y)}}=
 \zeta\prod_{b}\left(\frac{b}{\bar b}\right)^{n_b},
 \qquad |n_b|\le10 ,
\]
with \(b\) running through the arguments of block \(j\) and
\(\zeta\) a root of unity. Each resulting coefficient is \(n_b/2\).
These checks amount to multiplication of four rational coordinates
using \(h^2=2,\ s^2=-3\).

Write \(d=(0,0,0,0,1,1,2,3,3)\) for the character labels.
For each pair \(a<b\) of basis positions, form
\[
 m_a(y)m_b(1-y)-m_b(y)m_a(1-y).
\]
Keep this number only if the product of characters \(d_a,d_b\)
is the target character \(j\), and multiply it by
\(e_{d_a}e_{d_b}/e_j\). This gives the corresponding coefficient of
\(e_j^{-1}\partial\pi_j[y]\). Summing these columns against the six
table weights divided by \(63\) and adding the six exterior products
on the right of \eqref{eq:exterior} with positive sign gives the
zero matrix of size \(6\) by \(36\).
Rational elimination on the individual columns gives the following
ranks and null vectors, retaining the table order in each character:
\[
\begin{array}{c|cc|l}
 j&\text{columns}&\text{rank}&\text{generator of the kernel}\\ \hline
 0&7&7&\text{none}\\
 1&7&7&\text{none}\\
 2&6&5&(1,0,0,0,0,0)\\
 3&11&10&(6,0,6,1,0,2,2,2,0,0,2)
\end{array}
\]
The denominators \(e_j\) are constant in each block, so these
kernel computations also apply to the rational projected classes.

It remains to check that the two null vectors survive in the
pre-Bloch group. Use the embedding with \(h=\sqrt2,\ s=i\sqrt3\).
The first vector gives the projection of \([(1+s)/2]\).
For the second the arguments with nonzero coefficient, in order,
are
\[
 hs,\quad hs/2,\quad 2hs,\quad (-1+hs)/2,\quad
 -1+2hs,\quad (1+hs)/2,\quad -3+3hs .
\]
Each lies in the upper half-plane and in the corresponding imaginary
quadratic field. Thus projection leaves its Bloch--Wigner value
unchanged, by oddness under complex conjugation. These values are
positive by the upper half-plane sign of the Bloch--Wigner
dilogarithm. Both null vectors therefore give nonzero Bloch classes,
in distinct characters. The rational Bloch group has dimension two
by the number-field rank theorem \cite[p.~472]{BRV}.
Consequently these two vectors give its entire basis, proving the
remaining assertions.
\end{proof}

For clarity, the output characters in order are \(2,1,2,0,3,0\).
Thus within the corresponding character spaces the exterior identity
determines the classes in coordinates \(1,3,5\) uniquely.
Each of \(0,2,4\) admits a one-dimensional Bloch ambiguity.
This describes exactly what the exterior calculation can detect.
It gives no identification of the analytic boundary with an element
of the pre-Bloch group. The passage to that boundary, including the
Bloch contributions, is the content of Theorem~\ref{conj:coleman}.

\section{The full space on the four rational primes}\label{complete}
Let $\mathcal S$ consist of the finite places of $E$ over $2,3,5,7$.
Let $V_{\mathcal S}$ be the rational span of the $\mathcal S$-units in
$V$, and put
\[
 \mathcal P_{\mathcal S}=\partial^{-1}
        \bigl(\textstyle\bigwedge^2 V_{\mathcal S}\bigr)
       \subset\mathcal P(E)_{\Q}.
\]
This definition uses the rational pre-Bloch group of the field.
We impose no restriction on the intermediate arguments of five-term
relations in the field.

\begin{theorem}\label{basis}
The 31 projected classes of Theorem~\ref{thm:exterior} extend to a
basis of $\mathcal P_{\mathcal S}$ by adjoining the following seven
classes $\pi_j[y]$.
\[
\begin{array}{c|l}
 j & y\\\hline
 0 & -(1+h)/2\\
 1 & -h/3,\quad -(1+h)/9,\quad -1-h-s\\
 2 & -s/5,\quad -h-s,\quad -(h+s)/2
\end{array}
\]
In particular $\dim_{\Q}\mathcal P_{\mathcal S}=38$ and its boundary
is the entire exterior square.
\end{theorem}
\begin{proof}
The numbers of primes over $2,3,5,7$ are respectively $1,1,2,4$.
At 2 the $h$-extension is ramified and the $s$-extension is unramified
quadratic, as seen using $(1+s)/2$. At 3 the roles are reversed.
At 5 both signs are negative and at 7 both are positive.
The ordinary unit rank is $0+2-1=1$ by Dirichlet's theorem.
The valuation map at these eight primes therefore gives
$\dim V_{\mathcal S}\le9$. The nine independent vectors used in
Theorem~\ref{thm:exterior}, after scalar extension, attain the bound.

For all 38 arguments $y$, both $y$ and $1-y$ have denominators
supported over $\mathcal S$ and norms supported on $2,3,5,7$.
This is certified by the norm divisions in \texttt{symbol.py} and
\texttt{complete38.py}. The target exterior square has dimension
36. Its character dimensions are $8,10,8,10$, obtained by pairing
the character blocks of sizes $4,2,1,2$. Apply the exterior
calculation above, appending the displayed terms within each block.
Order the wedge coordinates lexicographically within each character,
with the same radical normalizations as above. The square minors
using respectively rows $1$--$8$, $1$--$10$, $2$--$9$ and $1$--$10$
of the four blocks have determinants
\[
           -36,\qquad 81/8,\qquad 1/2,\qquad -3/64 .
\]
This proves surjectivity onto the exterior square by scalar extension.
The span already contains the full two-dimensional kernel by
Theorem~\ref{thm:exterior}. Thus the 38 classes span a space of
dimension 38, as asserted.
\end{proof}

\begin{proposition}[Uniqueness of the logarithmic row]\label{inject}
On rows in $(V\otimes_{\Q}E)^6$ the map
$P\mapsto P\wedge\boldsymbol K$ is injective. Consequently the table
and the angular transfer determine the entire formal row
$\boldsymbol\alpha$ without prescribing its support.
\end{proposition}
\begin{proof}
Extend the nine logarithmic vectors to an $E$-basis. Write $P_i$ and
$M_i$ for the row and matrix coefficients on that basis. A zero
exterior image gives $P_iM_j=P_jM_i$ for every $i,j$. For the three
basis elements indexed by $7,3,g$, meaning $L_0(7),L_0(3),L_2(2+s)$,
the formula for the transfer gives
\begin{align*}
 M_7&=\diag(3,1,-1,1,-1,-3),\qquad M_3=\diag(0,0,0,1,1,1),\\
 M_g&=\begin{pmatrix}0&-48\\-1/4&0\end{pmatrix}\otimes I_3.
\end{align*}
Since $P_i=P_7M_iM_7^{-1}$, the row $P_7$ annihilates
$M_3M_7^{-1}M_g-M_gM_7^{-1}M_3$. Its two off-diagonal blocks are
invertible diagonal matrices and its diagonal blocks vanish.
Hence $P_7=0$, and all coefficients vanish. Apply
\eqref{eq:exterior} to get uniqueness.
\end{proof}
Neither this uniqueness in a formal vector space nor the basis theorem
asserts injectivity after evaluation by a single $p$-adic regulator.
The dimension 38 concerns the full preimage just defined. It gives
no lower bound on the number of evaluations required for one scalar sum.

\section{A second deformation of the N16 weight}\label{sec:line-locus}

Use the field and roots $h^2=2$, $s^2=-3$ of Section~\ref{finite}.
For the coefficient comparison we work over the fraction field
of a finite unramified extension and use the indicated integral
subrings when estimating denominators. In this section \(p>7\).
Unless the argument is a positive integer, \(X\) is a formal index.
We write \(\Omega\) for the differential of a matrix of logarithms,
entry by entry. In the next two sections a star denotes evaluation at a Frobenius target. It acts on
unramified constants by arithmetic Frobenius and on forms by
pullback. The choice of target is specified in each calculation.

Here we give an algebraic deformation on which the derivative of the
weighted sum is a pure endpoint. There are two continuations. We first
continue a \emph{row equality} in two algebraic variables, including
both formal directions that are lost to scalar measurements at 23.
We then identify the first two coefficients by comparing two solutions
of a differential equation. This second comparison requires control of
the ring in which the differences are constant. Two other weights come from the
horizontal rows at \(x=9/7\) in part 3 of Appendix~\ref{app:n}.
For this section only, let \(r,t\) be independent
parameters and put
\[
 P=1-r+(3+r)t,\qquad z=\frac P{4t},
\]
\[
 (b_1,c_1)=\left(\frac{r+t}2,\frac{(r-t)^2}{16}\right),\qquad
 (b_2,c_2)=\left(1,\frac{(1-r)(1-t)}{4P}\right).
\]
Thus \(\Delta_1=rt,\ \Delta_2=4t/P\). Introduce \(a^2=r,\ v^2=t,\ b^2=P\)
and \(D_1=av,\ D_2=2v/b\). Use the six positions \((i,j)\) in
lexicographic order, \(0\le i\le1,\ 0\le j\le2\). Define
\[
 u_{ij}(n)=D_1^iD_2^j z^n T_{n-i}(b_1,c_1)
 T_{n-1}(b_2,c_2)^j T_n(b_2,c_2)^{2-j},
 \qquad T_{-1}=0 .
\]
Let \(N\) multiply by \(n\), and let \(Z_i\) differentiate one factor
of type \(i\) in \(b_i\) at fixed \(c_i\), as in (N2).
Define the weight and sum
\[
 \mathcal W=v\left(\frac{r+1}2+(r+2)N-2Z_2-rZ_1\right),\qquad
 Y(M)=\sum_{n=0}^{M-1}\mathcal W u_{00}(n).
\]
When \(\mathcal W\) acts, its coefficients are held fixed.
For the marked point take
\[
 a=2/5,\qquad v=s/5,\qquad b=12h/25 .
\]
Scaling a pair by $\xi$ means replacing $(b,c)$ by $(\xi b,\xi^2 c)$.
The two pairs there are scaled from the original N16 pairs by
\(1/100,1/24\), and \(z/(100\cdot24^2)=\lambda\). The first
coordinate is the original unweighted summand. Each derivative
\(Z_i\) contributes the reciprocal of the corresponding scale.
In particular at the marked point the two single-factor derivatives
in \(u_{00}\) give \(100n\) and \(24n\) times the respective adjacent
products in \(w(n)\).
In the scaled coordinates \((N,1,Z_2,Z_1)\), define \(R_A,R_B\)
by the last two rows below. The first is \(\mathcal W/(v(r+2))\).
\[
 \begin{pmatrix}
 1&29/108&-25/27&-2/27\\
 504/125&147/125&-7/5&168/625\\
 -144/175&-48/175&-32/7&-1488/4375
 \end{pmatrix}.
\]
The last two are the specializations of the rows in Section~\ref{cusp}
after rescaling each single-factor derivative. Multiplying out gives
\begin{equation}\label{eq:line-combination}
 39+140N=\frac{3996}{35}\frac{\mathcal W}{v(r+2)}
          +\frac{100}{63}R_A-\frac{425}{18}R_B .
\end{equation}

\subsection{Two exact differentials}

Let \(\ell\) be the row of logarithms of the six functions
\[
 1,\quad \frac{b-1-t}{b+1+t},\quad\frac{1+v}{1-v},\quad
 \frac{a-1}{a+1},\quad\frac{ab+v(r+1)}{ab-v(r+1)},\quad 1 .
\]
For a root of unity, including the argument 1, the logarithmic
value is zero. Before taking logarithms we also use these functions as multiplicative
classes. In that notation \(\log(fg)=\log f+\log g\) records the
additive class and rational powers are allowed. Define the matrix \(K_0\)
of logarithms by the diagonal
\[
 (K_0)_{ij,ij}=\log\frac{r-t}{4}+
 (1-j)\log\frac{(1-r)(1-t)}{16t}+i\log\frac{16rt}{(r-t)^2}.
\]
Its off-diagonal part is the sum on the two tensor factors of
\[
 \begin{pmatrix}0&1\\-1&0\end{pmatrix}\log\frac{a+v}{a-v},
 \qquad
 \begin{pmatrix}0&2&0\\-1&0&1\\0&-2&0\end{pmatrix}
       \frac12\log\frac{b+2v}{b-2v},
\]
respectively, acting as the identity on the other factor.
Then
\begin{equation}\label{eq:line-diff}
 du(n)=n\,dK_0\,u(n),\qquad dY(M)=M^2\,d\ell\,u(M).
\end{equation}
Indeed the angular derivative of Appendix~\ref{angular}, including the
scales, proves the first equality. For the second, on the row
\(U=(1,0,0,0,0,0)\) put
\[
 V=\left(r+2,-2/D_2,0,-r/D_1,0,0\right),\qquad A=(r+1)/2 .
\]
The weighted term is \(v(AU+nV)u(n)\).
Let \(S(X)\) be the shift of \(u\), given by the tensor of
\[
 \begin{pmatrix}(2X+1)b_i/(X+1)&-XD_i/(X+1)\\ D_i&0\end{pmatrix}
\]
for the first factor and the symmetric square of the second, times \(z\).
The required polynomial check, after multiplying by \(X+1\), is
\[
 d(v(AU+XV))+Xv(AU+XV)dK_0
    =d\ell\,\big((X+1)^2 S(X)-X^2I\big).
\]
Substitute \(da=dr/(2a),\,dv=dt/(2v),\,db=dP/(2b)\), then
\(a^2=r,v^2=t,b^2=P\). The identity holds coefficientwise, also at
\(X=0\), since \(U\) is the only surviving input for the first shift.
The certificate \texttt{linecheck.py} verifies all six coefficients
of both one-forms at \(X=0,1,2,3\), sufficient for the cleared degree
bound of three. Summing the identity proves \eqref{eq:line-diff}.

\subsection{An explicit primitive on the surface}

The surface is rational. For \(k=(b-1-v^2)/(a-v)\) its inverse chart is
\[
 a=\frac{k^2v-2k(1+v^2)+(v^2-1)v}{k^2+1-v^2},\qquad
 b=1+v^2+k(a-v).
\]
The following construction gives a row \(G\) of rational combinations
of the modified Coleman dilogarithm
\(D(y)=\operatorname{Li}_2(y)+\frac12\log y\log(1-y)\).
It uses the exterior square over \(\mathbb Q\) of the multiplicative
group of \(\mathbb Q(v,k)\) tensored with \(\mathbb Q\). In position
\(j\) start with \(E_j=\sum_i\ell_i\wedge(K_0)_{ij}\), here using
single indices \(0,\dots,5\). A subtraction \((y,c)\) replaces \(E_j\)
by \(E_j-c\,y\wedge(1-y)\) and adds \(cD(y)\) to \(G_j\), initially zero.
Write \(l_i\) for the arguments of \(\ell_i\).

\begin{enumerate}
\item In positions \(1,3\) subtract \((l_j,-2)\); in position \(3\)
also subtract \((-l_3,2)\). In position \(4\) put
\(q=2k/(v(k-v-1)(k-v+1))\) and subtract \((q,2),(-l_4/q,2)\).
\item Factor all functions into primitive irreducible polynomials
and rational primes. For distinct factors \(x,y\) of positive degree
in \(k\), now all linear, let \(A,B\) be their leading coefficients.
Subtract \((xB/(xB-yA),c)\), where \(c\) is the coefficient of
\(x\wedge y\). This removes the pair and introduces no other such pair.
\item In position \(4\) subtract \((-(v^2-1)/(2(v^2+1)),-2)\).
For \(w=v,v-1\), respectively, use the arguments
\(-v^2,-((v-1)/(v+1))^2\), with coefficient minus one half the
current coefficient of \((v^2+1)\wedge w\).
\item Repeat the second step for the remaining linear factors in \(v\).
\end{enumerate}
Exact polynomial factorization leaves zero in all six positions.
The counts of distinct recorded arguments before projection are
\(16,18,16,22,23,18\), respectively. The certificate
\texttt{reduce.py} uses \texttt{factor.py} for the chart.
This proves the exterior identities in the function field. Consequently
\[
 dG=\tfrac12(\ell\,dK_0-d\ell\,K_0).
\]
Indeed this is the image of the exterior identity under
\(x\wedge y\mapsto(\log x\,d\log y-\log y\,d\log x)/2\).

Let the three independent signs of \(a,v,b\) act on functions. Denote by
\(\epsilon_{ij}\) the character of \(D_1^iD_2^j\), and by \(\rho\) that
of \(v\). Replace \(G_{ij}\) by its \(\rho\epsilon_{ij}\) projection,
using the average over eight signs. Write \(\alpha,\beta,\gamma\) for the signs of \(a,v,b\),
respectively, so \(\rho=\beta\). In our order the six projected
characters are
\[
       \beta,\quad\gamma,\quad\beta,\quad\alpha,\quad
       \alpha\beta\gamma,\quad\alpha.
\]
None is trivial. Indeed the four nonconstant letters of \(\ell\)
are inverted under just the negative values of their respective
characters. Each off-diagonal logarithm in \(K_0\) has the character
of the product of its two coordinate signs. This proves that the
projection preserves the exterior identity and the differential.

\subsection{Integral division of weighted rows}\label{sec:normal}
To start the differential equation at the marked point, we shall
need equality on a free module even when scalar evaluations have a
kernel. The following division applies to arbitrary tensor products
of symmetric powers. Let \(\mathcal O\) be the unramified valuation
ring and put \(\mathcal T=\mathcal O\langle X\rangle\).
For pairs \((b_i,c_i)\) with unit discriminants
\(\Delta_i=b_i^2-4c_i\) use the unscaled adjacent shift
\[
 A_i(X)=\begin{pmatrix}(2X+1)b_i/(X+1)&-X\Delta_i/(X+1)\\
                         1&0\end{pmatrix},
 \qquad S_o(X)=\lambda\bigotimes_i\Sym^{d_i}A_i(X).
\]
Here \(\lambda\) is a unit, the positive multiplicities sum to
\(d\), and the symmetric powers act on monomials with no multinomial
prefactor. Write \(E_j\) for the coordinate row indexed by a
multi-index \(0\le j_i\le d_i\), \(|j|=\sum_i j_i\), and
\(n_0=\prod_i(d_i+1)\). We shall use
\[
 \mathcal R=\bigoplus_j X^{|j|}\mathcal T E_j,\qquad
 \mathcal D=\bigoplus_{|j|\le k<d}\mathcal O X^k E_j,\qquad
 L_e(h)=(X+1)^e h(X+1)S_o(X)-X^eh(X)
\]
for \(1\le e\le d\). Membership in a row space is tested after
removing any pole. Assume \(M_o=S_o(\infty)-I\) is invertible over
\(\mathcal O\).

\begin{theorem}[Integral division]\label{thm:rowdivision}
The following are direct sums over \(\mathcal O\).
\[
\begin{split}
 \mathcal R&=\mathcal D\oplus L_d(\mathcal T^{n_0}),\\
 \mathcal R\cap L_e(\mathcal T^{n_0})
   &=L_e(\mathcal K_e)\oplus L_d(\mathcal T^{n_0}),\\
 \mathcal K_e&=
    \bigoplus_{\max(e,|j|,d-|j|)\le k<d}
        \mathcal O X^{k-e}E_j .
\end{split}
\]
In particular the quotient of the first space by the second is
free of rank
\(\sum_j(\max(e,|j|,d-|j|)-|j|)\). The sums denote modules of
rows, with no evaluation on a sequence.

\end{theorem}
\begin{proof}
By factoring \(X+1\) from the denominators of the first
rows, or \(X\) from the second columns, we get respectively
\[
 S_o=\diag_j((X+1)^{|j|-d})\,U(X)
      =V(X)\diag_j(X^{|j|}).
\]
The polynomial \(U\) is invertible at \(-1\) since the two by two
matrices there have rows \((-b_i,\Delta_i),(1,0)\).
The matrix \(V\) is regular at zero. Thus regularity of \(L_e h\)
at \(-1\) is equivalent to
\(X^{\max(0,d-e-|j|)}\mid h_j(X)\) for every \(j\).
Under this condition its first term already lies in \(\mathcal R\),
so the second condition is
\(X^{\max(0,|j|-e)}\mid h_j(X)\). These are exactly the restrictions
on the terms below degree \(d-e\) defining \(\mathcal K_e\).
All remaining terms give \(L_e(X^{d-e}g)=L_d(g)\).

On \(X^l E_j\) the top coefficient of \(L_d\) is
\(E_jM_o\) in degree \(d+l\). Subtracting from highest degree
downward gives the first splitting for polynomials. All coefficients
of the two projections are integral, so both extend by continuity
with norm at most one. The triangular identities extend from
polynomials by density, proving uniqueness as well.
The image of \(\mathcal K_e\) lies in \(\mathcal D\).
At each degree \(k<d\) its leading rows are the corresponding subset
of the basis \(E_jM_o\). These remain independent modulo \(p\).
Taking successively the largest degree in a dependence proves
independence modulo \(p\) of the entire list, hence it spans a
direct summand. The rank formula follows by subtraction.
The argument also works after inverting \(p\).

\end{proof}
\subsection{Identification of the first two coefficients}

We take the branch \(\log_p(p)=0\),
which kills roots of unity. All appearances of \(\ell,K_0\) as
functions now use this logarithm.
With the angular basis just defined, let \(H_L\) denote the
candidate for the normalized boundary row attached to \(\mathcal W\).
In the angular coordinates put
\begin{equation}\label{eq:Llocal}
  H_L(X)=-\ell/p+X(G+\ell K_0/2)/p\pmod{X^2}.
\end{equation}
The coefficient convention here uses \(+D\).
More precisely, write
\[
 q=\frac{3996}{35v(r+2)},\qquad
 D_{\rm sc}=\operatorname{diag}_{ij}((100D_1)^i(24D_2)^j)
\]
at the marked point.
\begin{proposition}\label{prop:lineLift}
For the sum with weight \(q\mathcal W\) at the marked point, a
restricted endpoint exists as in \eqref{input}. The associated row
\(H\) in \eqref{eq:straighten} has
\(H=qH_L D_{\rm sc}\bmod X^2\). At \(23\) this statement uses the
row obtained by retaining all formal shift endpoints, and in
particular holds after projection to the observable coordinates.
\end{proposition}
\begin{proof}

Choose a Frobenius lift on the surface, denoting evaluation at the target
by a superscript \(*\), including pullback for differentials. Initially
take \(r^*=r_0(r/r_0)^p,\ t^*=t_0(t/t_0)^p\), where subscript zero
denotes the marked point, and lift the roots from their \(p\)-th powers.
Thus at the point the roots pass to their arithmetic conjugates.
Use the \(p\)-adic completion of the coordinate ring over
\(\mathbb Z_p\) localized at a finite, sign-stable set of required
denominators, all units at the marked point and its deck transforms.
In particular invert \(2avb\), the scales, the angular discriminants,
the arguments in \(\ell,K_0\) with their denominators, and the
determinant of the leading shift minus the identity below. Auxiliary
roots for the two angular variables may be adjoined and removed
by their sign invariances as in Appendix~\ref{app:n}.
The inverse chart above identifies its reduction with a subring of
\(\mathbb F_p(v,k)\). In fact \(a-v\) and \(k^2+1-v^2\) are units at every marked specialization. Expansion in two local coordinates
at an unramified smooth point of this open is injective modulo \(p\),
hence in the completion by successive division. For example, the norms of \(a-v\) and \(k^2+1-v^2\) in the
marked biquadratic field are \(49/625\) and \(65536/625\).
The first assertion on injectivity follows from the rational chart
and the injective map from the local ring at a smooth point to its
formal completion. Concretely, one may clear denominators in
\(v,k\) and translate a polynomial by the two coordinates of the
point. The completed localization is \(p\)-torsion free by flatness
of completion of the Noetherian localization. Its differential
constants after inverting \(p\) are scalars. Indeed expansion at a
smooth point is injective and the formal partial derivatives kill
only constants in characteristic zero. These assertions also hold
after finite unramified extension. On a further localization one
may first choose a point over a finite residue field extension;
the rational chart guarantees such a point on each nonempty open.

We use two related consequences. First, shrinking the nonempty open
induces an injection on the completed coordinate rings, by the same
argument modulo \(p\) and successive division. Second, values on
smooth integral points over all finite unramified extensions separate
the elements of any of these rings. A nonzero element can be scaled
to have nonzero reduction, and its reduction as a rational function
is nonzero at some geometric point of the open. This point lifts by
smoothness. The assertion applies also to regular one-forms in the
two local coordinates. We may therefore check a differential identity
for completed-ring expressions by checking the analytic germs on
all these disks.

Let \(T_L(X)\) carry \(u^*(n)\) to \(u(pn)\) at \(X=n\).
The construction in Appendix~\ref{angular} applies in this ring:
the source and the target angular parameters differ from the
power lift by a displacement divisible by \(p\).
In the present coordinates
\[
 T_L(0)=I,\quad T_L'(0)=pK_0-K_0^*,\qquad
 dT_L=X(p\,dK_0\,T_L-T_L\,dK_0^*).
\]
These follow from the same transport, with the factors \(D_i\)
already incorporated in both bases. In particular the logarithms
in the derivative occur only as logarithms of ratios reducing to one.
More explicitly, for each pair choose \(a_i^2=c_i\) and set
\(y_i=(b_i+D_i)/(2a_i)\). The two-dimensional column is
\(a_i^n w_n(y_i)\) in the notation of Appendix~\ref{angular}.
Its transfer is
\[
 (a_i^p/a_i^*)^X F(X,y_i)\,
       P_i(X,y_i^*,y_i^p),
\]
where \(F\) is the power-lift transfer and \(P_i\) is angular
transport from \(y_i^*\) to \(y_i^p\). The scalar \(z\) contributes
\((z^p/z^*)^X\) once. Reversing both signs \(a_i,a_i^*\) multiplies
each integer-index column by the corresponding parity sign, equal
at \(n,pn\). Single-factor uniqueness therefore gives descent. In
\(K_0\) the common diagonal is \(\log(za_1a_2^2)\), the increments
are \(\log(\Delta_i/c_i)\), and the off-diagonal multipliers are
\(\log y_i\). This gives the three displayed transfer formulas by
the two-dimensional calculation, including its pullback to a varied
target.

\paragraph{A continuation argument for a row of any finite length.}
We explain the algebraic step in detail, since it will be used again
on the cusp curve. Set \(\Omega=dK_0,\ \Omega^*=dK_0^*\).
In this argument \(d\) acts on the parameters alone and keeps \(X\)
fixed. Let \(U_L(X)=v(AU+XV)\) be the summand row above.
Put \(R_0(X)=I\) and \(R_{i+1}(X)=S(pX+i)R_i(X)\)
for \(0\le i<p\). Define the block row
\[
 \mathcal A_L(X)=
   \sum_{i=0}^{p-1} U_L(pX+i) R_i(X)T_L(X)-pU_L^*(X).
\]
Applied to \(u^*(n)\) at \(X=n\), this gives
\(Y(p(n+1))-Y(pn)-p(Y^*(n+1)-Y^*(n))\).
For \(i<p\) all shift denominators in \(R_i\) are among
\(pX+1,\dots,pX+p-1\). For a row \(h\), possibly with one-form
coefficients, write
\[
 \mathcal L(h)=(X+1)^2 h(X+1)S^*(X)-X^2h(X).
\]
We shall prove the following identities of rows on the surface,
with any shift denominators cleared:
\begin{align}
 \mathcal A_L/p^2&=\mathcal L(f_L),\label{eq:Lblock}\\
 df_L+Xf_L\Omega^*&=d\ell\,T_L-d\ell^*/p .\label{eq:fLd}
\end{align}
The first, summed from \(0\) to \(n-1\) after evaluation on the
target columns, gives
\[
 Y(pn)-pY^*(n)=p^2n^2 f_L(n)u^*(n).
\]
Its lower endpoint is zero because of the factor \(X^2\).

We need two matrix identities, in addition to the differential of
\(T_L\) already proved:
\[
 dS(X)=(X+1)\Omega S(X)-X S(X)\Omega,\qquad
 R_p(X)T_L(X)=T_L(X+1)S^*(X).
\]
The first follows by differentiating each two-dimensional shift and
using the product rule on the tensor and its scalar scale. For the
second, compare the two paths around the shift square for each
factor separately. The adjacent uniqueness in Appendix~\ref{angular}
applies after clearing \(p(X+1)\) in each factor. It applies also
over the completed ring, since the determinant used there is a unit.
The scalar scale contributes its \(p\)-th power on the left and the
same power on the right by the definition of its transfer. Taking the
tensor product proves the identity without a uniqueness assertion
on the six-dimensional column.

By the product rule,
\[
 d(R_i T_L)=(pX+i)\Omega R_iT_L-X R_iT_L\Omega^*.
\]
Thus the single-index row identity used to prove \eqref{eq:line-diff}, telescopes to
\begin{equation}\label{eq:Lcov}
 \frac{d\mathcal A_L+X\mathcal A_L\Omega^*}{p^2}
      =\mathcal L(d\ell\,T_L-d\ell^*/p).
\end{equation}
Indeed the top and bottom factors on the source are
\(p^2(X+1)^2R_pT_L\) and \(p^2X^2T_L\). The subtracted target
summand supplies the divisor \(p\) on \(d\ell^*\).
The target shift differential gives in the same manner
\[
 d\mathcal L(h)+X\mathcal L(h)\Omega^*
              =\mathcal L(dh+Xh\Omega^*)
\]
for every row of functions \(h\).

\paragraph{Inverting the terms of degree at least three.}
Set \(M=S^*(\infty)-I\), with \(S^*(\infty)\) the finite limit of
the rational shift at infinity. Its determinant is a unit. Indeed at
the marked point this leading shift is conjugate, by reordering and
diagonal change of basis, to \(C_3\) in (N4). The determinant of the
difference from the identity is
\[
 \left.\frac{81(x+1)(5x+9)(5x-3)^2(13x+9)^2}{(x+3)^{12}}
 \right|_{x=9/7}=\frac{2^4\cdot3\cdot7^6}{5^{10}}.
\]
Here the rank is even. The determinant and its reciprocal are in
our localization, also after the target lift.

Let \(\pi_{\ge3}\) discard terms of degrees \(0,1,2\).
The operator
\[
 h\longmapsto\pi_{\ge3}\big((X+1)\mathcal L(h)\big)
\]
maps polynomial rows bijectively to polynomial rows divisible by
\(X^3\). In fact \((X+1)^3S^*(X)\) is a polynomial of degree at
most three. An input \(X^j h_j\) has top output coefficient
\(h_j M\) in degree \(j+3\). Multiplication by \(M^{-1}\) on the
right and downward subtraction therefore give the inverse.
All subtractions have integral coefficients, including the binomial
coefficients from \(X\mapsto X+1\). Both maps have norm at most
one for the Gauss norm from the \(p\)-adic filtration. By density
they remain mutually inverse on restricted series, and also after
inverting \(p\). The same argument works componentwise for one-forms
in local coordinates.

Apply this inverse to the terms of degree at least three of
\((X+1)\mathcal A_L/p^2\), defining \(f_L\) uniquely. In fact
\begin{equation}\label{eq:Lestimate}
 v_p([X^j]f_L)\ \ge\ \omega(j+2)-2\qquad (j\ge0).
\end{equation}
Here \(v_p\) on the completed ring means the largest power of \(p\)
dividing all the entries, with valuation \(+\infty\) at zero.
The single-factor construction in Appendix~\ref{angular} bounds
degree \(k\) of \(T_L\) by \(\omega(k)\), including the change of
lift and the scalar scale. The bound is preserved by products since
\(\omega(i)+\omega(j)\ge\omega(i+j)\), by factorial divisibility.
In \(R_i\), \(i<p\), and \(U_L(pX+i)\) the corresponding bound is
\(k\), since their variable is \(pX\) with unit shift denominators.
The subtracted \(pU_L^*(X)\) is affine and satisfies the required
bound as well. Thus degree \(k\) of \(\mathcal A_L\) has valuation
at least \(\omega(k)\). Degree \(j\) in the inverse uses only input
degrees at least \(j+3\), giving \eqref{eq:Lestimate} after the
multiplication by \(X+1\) and division by \(p^2\). In particular the
row is integral and overconvergent in \(X\), since \(\omega(2)=2\)
and \(\omega(k)\ge k(1-1/(p-1))\). This bound is for the varying
row. The separate bound in \eqref{transfer} concerns the original
N16 sum.

\paragraph{The nine coordinates and the four exact differences.}
Take the original pairs \((2,49),(24,294)\), multiplicities \(1,2\)
and \(\lambda=-1/60000\). In the following comparison
\(b_i,c_i,\Delta_i\) with an index refer to these two original
pairs. The subscript \(o\) always refers to this unscaled frame. Now \(M_o\) has unit determinant by
the calculation above. For \(e=2\) the dimension of \(\mathcal D\)
is nine and \(\mathcal K_2\) is spanned by
\(E_{01},E_{02},E_{10},E_{11}\). Thus the entire obstruction has
rank five. We identify its four eliminated directions explicitly.

Use \(x_0=9/7\) in Appendix~\ref{app:n}. Put
\(\gamma_1=-1/7,\ \gamma_2=36/49\), the scales used there.
Write \(J_o(X)\) for the nine by six matrix whose rows, in order
(N2), are
\[
\begin{gathered}
 E_{00},\ XE_{00},\ \gamma_1^{-1}XE_{10},\
 \gamma_2^{-1}XE_{01},\ X^2 E_{00},\
 \gamma_1^{-1}X^2 E_{10},\ \gamma_2^{-1}X^2 E_{01},\\
 (\gamma_1\gamma_2)^{-1}X^2 E_{11},\
 \gamma_2^{-2}X^2 E_{02}.
\end{gathered}
\]
Each derivative lowers one factor and contributes \(X/\gamma_i\).
These rows are an integral basis of \(\mathcal D\).
With \(Q\) the four by nine matrix of the \(Q_j\) there,
the single-index calculation of (N6a) gives
\[
 QJ_o=L_2(G_o),\qquad
 G_o=\begin{pmatrix}-600E_{02}\\-7E_{10}\\
              (35/3)E_{01}\\140E_{11}\end{pmatrix}.
\]
Here and below \(L_e\) acts one row at a time. For example the
coefficient of \(E_{02}\) is
\(-777600\gamma_2^{-2}/2401=-600\).
For the other three positions the coefficients are
\(\gamma_1^{-1},(60/7)\gamma_2^{-1}\) and
\((-720/49)(\gamma_1\gamma_2)^{-1}\). Thus all four coefficients
are units. The equality is obtained by applying the shifted
recurrences and comparing nine coefficients, before summing.
It follows that \(QJ_o\) is a basis of precisely the part of
\(\mathcal D\) removed by \(L_2\).

\paragraph{Comparison of the two digit procedures.}
Write \(M_i(X)\) for the adjacent transfer of Appendix~\ref{angular}
for the original pair and put
\[
 C_{i,k}=A_i(pX+k-1)\cdots A_i(pX)M_i(X),\qquad
 C_k=\lambda^k(\lambda^{p-1})^X
                 (C_{1,k}\otimes\Sym^2 C_{2,k})
\]
for \(0\le k<p\), with the empty product before \(M_i\) at \(k=0\).
All denominators in these products have unit constant term.
Let \(P_{i,k}\) be the differentiated digit matrix of part~6 of
Appendix~\ref{app:n}, evaluated at \(x_0\) with the specified
Frobenius target. Choose \(\rho_i^2=\gamma_i^2 c_i\) and let
\(\delta_i\) be its angular difference in that appendix.
Put \(\xi_i=\gamma_i/\rho_i,\ \partial_i=\rho_i\delta_i/\gamma_i\),
so that \(\partial_i^2=\Delta_i\), and set
\(D_i(Y)=\diag(1,\partial_i Y)\) in this paragraph.
The target roots are the arithmetic conjugates. Then
\[
 P_{i,k}(X)D_i^*(X)=
   \xi_i^k(\xi_i^p/\xi_i^*)^X D_i(pX+k)C_{i,k}(X).
\]
To verify this, the angular solution column for the ordinary
trinomial at integer \(n\) is
\(\xi_i^n D_i(n)(T_n(b_i,c_i),T_{n-1}(b_i,c_i))^{\mathsf T}\).
The assertion after evaluation on that input pair is the
ordinary-column formula (N10) with the translation of part~5b.
Both matrix expressions are restricted, since
\(\xi_i^p/\xi_i^*\equiv1\bmod p\).
For the difference use single-factor uniqueness from
Appendix~\ref{angular}, row by row. In particular the proof
does not divide by \(X\), even at the initial digit.

Multiply the first matrix identity by the symmetric square of the
second in the tensor product. The scalar \(s\) of Appendix~\ref{app:n}
satisfies \(s\xi_1\xi_2^2=\lambda\).
Hence the scalar in part~5b gives exactly
\(\lambda^k(\lambda^{p-1})^X\) after combination.
Converting a differentiated output back to \(Z_i\) divides it by
\(\rho_i\delta_i\), leaving \((pX+k)/\gamma_i\).
It follows that before (N4) reduction the nine output rows are
exactly
\[
                 \sum_{k=0}^{p-1}J_o(pX+k)C_k(X).
\]
This equality is in the free row module. In particular we did not
invoke uniqueness on the tensor product.

\paragraph{The retained part of the matrix identity.}
After angular reduction every monomial \(N^aZ_I\) in the target
is the row \(X^{a+|I|}E_j\) times the corresponding inverse
scales, where \(j\) counts the occurrences in the two types.
For \(l\ge3\) the difference of the shifted and current degree
\(l\) endpoints in (N4) is exactly
\(L_3(X^{l-3}E_j)\) times those scales. Thus eliminating the
degree \(l\) coefficient by (N4) subtracts precisely the
leading-degree inverse in the division rule. In particular the
nine remaining coefficients are those of the matrix
\(\mathcal B_0=\mathcal B(x_0)\) actually constructed in part~5b.
The terms of degree at least three all carry a factor \(p^3\)
by that part. The two bounded projections allow passage from the
polynomial truncations to the restricted series with that factor
intact. We have proved the stronger, unsummed identity
\begin{equation}\label{eq:retainedrows}
 \sum_{k=0}^{p-1}J_o(pX+k)C_k(X)
       =\mathcal B_0 J_o(X)+p^3 L_3(H_o),\qquad
 H_o\in\mathcal T^{9\times6}.
\end{equation}
The plus sign corresponds to taking the shifted endpoint minus
the current endpoint. Equation (N11) alone would discard \(H_o\).

\paragraph{Vanishing of the five obstructions, including \(23\).}
Take the row in (N2) coordinates
\[
 l=\big(39F+140N-(100/63)R_A+(425/18)R_B\big)/q .
\]
Here \(q=1850/(7s)\) with \(s^2=-3\) in the notation of this
section. The letters \(R_A,R_B\) here denote the original
nine-coordinate rows of part~3 of Appendix~\ref{app:n}, specialized
at \(x_0\). Passing to the surface matrix in this section multiplies
their derivative coefficients by
\(1/(100\gamma_1)\) and \(1/(24\gamma_2)\), respectively.
We have \(lJ_o=U_L D_{\rm sc}\) by
\eqref{eq:line-combination}. In particular \(l\) is integral,
even at \(37\), since the right side is integral and the rows of
\(J_o\) are a basis of \(\mathcal D\).
It has degree at most one in the moment grading and \(l^*=\chi l\).

By the block calculations in parts 7--10 of Appendix~\ref{app:n},
\(l\mathcal B_0-p\chi l\) lies in the span of the four \(Q\)'s
over the fraction field. Its degree-two columns belong to
\(p^2\mathcal O\) by part~5b and integrality of \(l\).
The four degree-two projections of \(Q\) are independent modulo
\(p\), either by part~10 or by the leading coefficient \(G_oM_o\)
of \(QJ_o\). Inverting a unit minor gives
\[
                l\mathcal B_0-p\chi l=p^2 c Q,\qquad
                c\in\mathcal O^{1\times4}.
\]
This takes the degree-two projection after forming the integral
weight and incurs no loss of precision at \(37\).

Conjugating the individual factor shifts and transfers by their
constant scales gives \(R_k T_L D_{\rm sc}^*=D_{\rm sc}C_k\) and
\(S^* D_{\rm sc}^*=D_{\rm sc}^* S_o\). Indeed each follows
on the two individual factors by the change of adjacent bases,
with the scalar scale compensated by \(z\). Therefore
\[
\begin{split}
 \mathcal A_L D_{\rm sc}^*
  &=l\sum_{k=0}^{p-1}J_o(pX+k)C_k-p\chi l J_o(X)\\
  &=p^2L_2(c G_o+pX l H_o).
\end{split}
\]
The second equality uses \(L_3(h)=L_2(Xh)\). At the marked point
we have thus constructed the restricted solution of
\eqref{eq:Lblock} explicitly as
\[
              f_L=(cG_o+pX lH_o)(D_{\rm sc}^*)^{-1}.
\]
It agrees with the row of the high-degree inverse by uniqueness.
The splitting and the digit identities hold in all six coordinates
at \(23\). The rank-four quotient enters only on passing to scalar
observations. No assertion about lifting an arbitrary representative
of that quotient was needed.

\paragraph{Vanishing of the residual polynomial.}
Write
\[
 E=(X+1)\big(\mathcal A_L/p^2-\mathcal L(f_L)\big)
    =E_0+XE_1+X^2E_2,\]
\[
 g=d\ell\,T_L-d\ell^*/p-df_L-Xf_L\Omega^*.
\]
By \eqref{eq:Lcov} and the target shift identity,
\[
 dE+XE\Omega^*=(X+1)\mathcal L(g).
\]
The left side has degree at most three. Taking degrees at least
three and using the inverse just constructed shows that \(g\) is
constant in \(X\), with
\[
 g=E_2\Omega^*M^{-1}.
\]
Consequently the equation
\[
 dE=(X+1)\mathcal L(E_2\Omega^*M^{-1})-XE\Omega^*
\]
is a homogeneous linear differential system for the three rows of
coefficients of \(E\). Its degree-three terms cancel. Its coefficients
are regular in local coordinates at the marked point. Since all three
rows vanish there, they vanish in the formal expansion. Indeed a
nonzero homogeneous term of least positive total degree would have a
nonzero partial derivative of strictly smaller degree in characteristic
zero, whereas the right side starts in at least the original degree.
Injectivity of the expansion gives \(E=0\) globally and hence \(g=0\).
This proves both \eqref{eq:Lblock} and \eqref{eq:fLd}. On a curve the
same proof uses a single ordinary marked point. A logarithmic pole
elsewhere can be omitted during differentiation and included when
evaluating the regular high-degree inverse. Uniqueness of a solution
at the pole is not required.

The argument also permits independent variation of the target inside
its residue disk with the source fixed. In that case the transport
has differential \(-XT_L\Omega^*\), so \eqref{eq:Lcov} and the same
residual equation hold with \(d\ell=0\). Explicitly, take target
coordinates equal to their initial values plus \(p\) times new
variables. The angular translation converges in the resulting
restricted series ring by the factorial estimate in
Appendix~\ref{angular}. All the relevant unit denominators remain
units. Formal uniqueness at the initial target proves both
identities throughout this smaller closed disk, containing every
target in the same unramified residue class. The same construction
works on a product of the source and target disks by varying the
target from the chosen lift as a function of the source. Both
systems, with respect to each of the two groups of coordinates,
are obtained by applying the differential identity to the difference
of the two endpoints. Equivalently the identity for the sum of
the differentials follows from \eqref{eq:Lcov} on the product
and the vanishing of its residual polynomial there.

Finally the construction is equivariant under all eight deck signs.
A sign changes the two angular columns by the same diagonal matrix
with entries \(\epsilon_{ij}\) and the summand by the additional
character \(\rho\). Uniqueness in the high-degree inverse therefore
gives character \(\rho\epsilon_{ij}\) on component \(ij\) of \(f_L\).

\paragraph{The two coefficients.}
Consider the proposed row
\[
 f_L^{\rm cand}(X)=H_L^*(X)-pH_L(pX)T_L(X)\pmod{X^2}.
\]
It satisfies \eqref{eq:fLd} to this order because
\(dH_L+XH_L\,dK_0=-d\ell/p\bmod X^2\).
To see that this comparison uses functions in the completed ring,
first invert all arguments and their complements on the residue
surface. Put \(\delta l=l^*-pl\) for any logarithm \(l\).
The log differences belong to the completion.
For \(l=\log y,\ m=\log(1-y)\), the expression
\begin{equation}\label{eq:modified-unit}
 D(y^*)-p^2D(y)-\tfrac p2(l\delta m-m\delta l)
\end{equation}
belongs there as well. Indeed insert \(y^p\) between \(y^*\) and \(y\).
Explicitly, if \(w=y^p\), the depleted function
\(\operatorname{Li}_2(y)-p^{-2}\operatorname{Li}_2(y^p)\)
is represented by
\[
 \sum_{a=1}^{p-1} y^a
   \sum_{j\ge0}(-p)^j(j+1)a^{-j-2}
          (w\partial_w)^j\frac{1}{1-w}
\]
by the moment formula of Section~\ref{sec:coleman}. Each inner
term lies in \(p^j\) times the integral localization. In particular
this formula works uniformly on ordinary points over every finite
unramified extension and requires only \(1-w\) to be a unit. Taylor expansion from \(y^p\) to
\(y^*\) starts with \(-\log(1-y^p)\delta l\). After adding the
logarithmic products only
\((pm-\log(1-y^p))\delta l+\delta l\delta m/2\) and the terms of
order at least two in the Taylor series remain, besides the depleted
term. This proves the claim.

By the exterior identity the nonanalytic terms removed from
\(G^*-p^2G\) in \eqref{eq:modified-unit} are exactly
\(p(\ell\,\delta K_0-\delta\ell\, K_0)/2\).
They cancel in the linear coefficient of \(f_L^{\rm cand}\)
since \(T_L'(0)=-\delta K_0\). In detail, denote by
\(\widetilde G\) the sum with the projected coefficients of \(G\)
and the expression \eqref{eq:modified-unit} in place of \(D(y)\).
The paired logarithms in that expression define a linear map
on the exterior square because both \(\log\) and \(\delta\log\)
are additive on multiplicative classes. Therefore
\begin{align*}
 G^*-p^2G&=\widetilde G+
  \tfrac p2(\ell\,\delta K_0-\delta\ell\,K_0),\\
 f_L^{\rm cand}&=-\delta\ell/p+
 X(\widetilde G+\delta\ell\,\delta K_0/2)/p\bmod X^2 .
\end{align*}
Only these latter expressions require a global interpretation
in the completed ring. The primitive identities can first be
differentiated on residue disks and then the separation result
above applies. Subtract the two solutions of \eqref{eq:fLd}.
All localizations here may be made sign-stable. The degree-zero
difference is constant, hence zero since each character is nontrivial. The degree-one difference is now constant,
and vanishes for the same reason. This proves the claim on the
localized surface.

\paragraph{Specialization, including \(11\).}
At the marked point the factors in the recorded arguments and
complements are units away from \(2,3,5,7,11\).
For \(11\) the only nonunit irreducible factor is \(v^2+1\).
In the order \(0,\ldots,5\), the numbers of arguments before
projection with the indicated orders at this divisor are
\[
\begin{array}{c|rrrrrr}
  (\operatorname{ord} y,\operatorname{ord}(1-y))&0&1&2&3&4&5\\ \hline
  (0,1)&5&7&5&5&6&5\\
  (-1,-1)&0&1&0&0&1&0
\end{array}
\]
All other orders are \((0,0)\).
This is checked in \texttt{bad11.py} by evaluating every polynomial
factor, in both signs of \(a\), and taking the norm in
\(\mathbb Q(h,s)\). The conjugates account for the other signs.
At this prime use the lift
\[
          1+t^*=(1+t)^p,\qquad r^*=r_0(r/r_0)^p .
\]
The target at the marked point for this lift remains inside
its residue disk. For fixed source one carries the
initial block equation along that target disk by
\(df_L+Xf_L\,dK_0^*=-d\ell^*/p\), by the independent target variation proved above. Thus the initial row for the changed
lift exists at the marked point.

For each offending argument \(y\), use the elementary symmetries
\(D(1-y)=D(1/y)=-D(y)\) to move a zero of \(y\), \(1-y\) or \(1/y\)
to a zero of the argument. For the inversion and five-term identities of this normalization see
R.~de Jeu, \emph{Describing all multivariable functional equations of
dilogarithms}, arXiv:2007.11014, immediately before Proposition~2.10.
Adding the five-term relation at \((x,y)\) to that at
\((1-x,1-y)\) and using inversion shows that
\(D(x)+D(1-x)\) is constant. Evaluation at \(1/2\) and at \(-1\)
gives \(2D(1/2)=-D(1/2)\), so the constant is zero.
The alternating logarithmic correction transforms by the same signs.
Now the new argument is \((1+t)^e U\) with \(e>0\) and \(U\)
a unit at every marked specialization. Its complementary factor
is a unit and the quotient \(y^*/y^p=U^*/U^p\) is a unit reducing
to one. The proof of \eqref{eq:modified-unit} works without inverting
\(y\) in this situation. The depleted expression has denominators
only in \(1-y^p\), and all the higher Taylor coefficients are
polynomials in \(y^p/(1-y^p)\). Thus the comparison specializes to
the changed lift. To return to the original target, the formulas
\(H_L\) are analytic along the full target disk. Indeed each
small argument just described has convergent ordinary dilogarithm
series there. In fact there is an exact cancellation of the potentially
singular logarithm. Apply contraction by \(\operatorname{ord}_{1+v^2}\)
to the exterior identity, using
\[
 x\wedge y\longmapsto
       \operatorname{ord}(x)\langle y\rangle
       -\operatorname{ord}(y)\langle x\rangle
\]
in the rational multiplicative group of the \emph{function field}.
It is essential here to keep the second argument as a function,
without specializing it to the divisor. All letters of \(\ell,K_0\)
have zero order there. After reflection or inversion the small
arguments \(y_i=(1+t)^{e_i}U_i\), with adjusted coefficients \(c_i\),
therefore satisfy
\[
          \sum_i c_i e_i\langle1-y_i\rangle=0 .
\]
Consequently the coefficient of \(\log(1+t)\) in their modified
dilogarithms is zero identically. This also holds after projection
since the signs preserve \(1+v^2\). The remaining factors
\(\log U_i\) and \(\log(1-y_i)\) are analytic on the disk.
In the completed ring the identity on the open with \(1+t\)
inverted extends to the ring where that inversion
is omitted, by the injection established earlier. This applies to
the corrected difference for the changed lift, which has now been
written using no inverse of this factor.
For fixed source both the proposed and the constructed coefficients
satisfy \eqref{eq:fLd} with \(d\ell=0\), through degree one in \(X\).
Their constant terms therefore have constant difference in the target
coordinates. This difference is zero at the changed lift. The same
argument now applies to the linear terms. This gives the desired
comparison at the original lift.

Finally at the marked point \(u(n)=D_{\rm sc}w(n)\).
For the first summand of \eqref{eq:line-combination}, the ordinary
normalized row is
\(qH_L D_{\rm sc}\) through degree one. Indeed at the marked point
\(q^*=\chi q\) and \(T_L D_{\rm sc}^*=D_{\rm sc}T\);
the projection also gives
\(H_L^*D_{\rm sc}^*=\chi H_LD_{\rm sc}\) at this point. Hence
these identities convert the block equation back to
\eqref{eq:straighten}. Also \(K_0 D_{\rm sc}=-pD_{\rm sc}K_\infty\)
by the angular logarithm formulas. Thus its two normalized
coefficients in Proposition~\ref{prop:straighten} are
\[
     -q\ell D_{\rm sc}/p,\qquad qG D_{\rm sc}/p^2 .
\]
At \(23\) these are understood after the same compression used for
\eqref{eq:projectedColeman}. The table \texttt{L.json}, generated
by \texttt{specialize.py}, uses the convention
\(\mathcal D_\infty=-D/p^2\) and the same divisor \(63\) as the
original table. The sign in this conversion is essential.

For the specialization code, \(100D_1=8s\), \(24D_2=10hs\),
and \(63q=3330/v\). After averaging the two signs of \(a\),
the four signs of \(h,s\) are exactly coordinate extraction times
the corresponding radical. This explains every scalar conversion
in the table.
\end{proof}

\subsection{Continuation for arbitrary ranks and endpoint powers}

The row argument does not depend on the dimension of the column or
the power two at the endpoint. Here is a form which also specifies
a finite obstruction to continuation. Work in a \(p\)-adically
complete, \(p\)-torsion free coefficient algebra \(\mathcal R\)
over an unramified valuation ring. Assume injective Taylor expansion
at a chosen ordinary point in finitely many local coordinates and
continuous differentiation there, as above. Differentials are taken
in these coordinates and the identities hold over \(\mathcal R[1/p]\).
Use restricted series in \(X\) with bounded denominators.

\begin{theorem}\label{thm:rowContinue}
Fix integers \(e\ge1\), \(b\ge0\) and rank \(n\ge1\). Suppose
\(S(X)\) is a square matrix of size \(n\) for which
\((X+1)^b S(X)\) has integral polynomial entries of degree at most
\(b\). Put \(M=S(\infty)-I\), and assume \(M\) has an integral
inverse. Let \(\Omega\) be a matrix of regular one-forms independent of \(X\) with
\(dS=(X+1)\Omega S-XS\Omega\). Put
\[
 \mathcal L_e(h)=(X+1)^e h(X+1)S(X)-X^e h(X),\qquad
 q=\max(0,b-e),\qquad D=e+q .
\]
Let \(A\) be a restricted row and \(B\) a restricted row of
one-forms satisfying
\[
             dA+XA\Omega=\mathcal L_e(B).
\]
Equalities with the shift are read after clearing denominators.
There exists a restricted solution of \(A=\mathcal L_e(f)\) on
the whole domain if there is one at the chosen point. It is
unique and satisfies \(df+Xf\Omega=B\). Before imposing existence,
the obstruction consists of precisely \(D\) rows of length \(n\)
at that point, obtained by discarding the high-degree image.
\end{theorem}

\begin{proof}
Use the projection to degrees at least \(D\) after multiplication
by \((X+1)^q\). The top coefficient for the monomial \(X^j h_j\)
is \(h_j M\) in degree \(D+j\). The downward inversion described
above gives mutually inverse continuous maps with integral
coefficients, including on one-forms. Solve for the high image,
and set
\[
 E=(X+1)^q(A-\mathcal L_e(f)),\qquad g=B-df-Xf\Omega .
\]
Then \(E\) has degree \(<D\) and
\(dE+XE\Omega=(X+1)^q\mathcal L_e(g)\).
The high image on the left is \(X^D E_{D-1}\Omega\), writing
\(E_{D-1}=[X^{D-1}]E\). Its inverse is the constant
\(g=E_{D-1}\Omega M^{-1}\). Thus \(dE\) is homogeneous and
linear in the \(D\) coefficient rows of \(E\). Their vanishing at
the point forces all Taylor coefficients to vanish by the least-degree
argument. This proves the criterion and the differential equation.
The integer \(Dn\) counts residual coordinates. It makes no
assertion of independence among them on a prescribed class of
inputs \(A\).
\end{proof}

For the six adjacent coordinates we used \(b=3,e=2\), with \(S^*\)
in place of \(S\). This version separates the shift obstruction
from the problem of finding an ordinary initial point.

\subsection{Primitives of all orders on the residue disks}

Call a point of the reduction of the surface ordinary here if the
denominators used for \(u,S,\Omega,d\ell\), the leading inverse,
the chart, and all the letters and their reciprocals in
\(\ell,K_0\) are units there. Take the sign-stable open used in
the initial row argument. No inverses of dilogarithm arguments
are needed for the construction below. A disk over such a point
is the set of lifts to a finite unramified extension with fixed
reduction, with coordinates the two parameters centered and
divided by \(p\). If \(\xi,\eta\) belong to successive disks under
the \(p\)-power map on the residue field, use the independent target
construction of \eqref{eq:Lblock} and \eqref{eq:fLd} with source
\(\xi\) and target \(\eta\). Denote the resulting rows and matrices
by \(f_{\xi,\eta},T_{\xi,\eta}\). They are restricted in both disk
coordinates and \(X\), by the same translation estimate. In
particular they satisfy
\begin{align*}
 dT_{\xi,\eta}&=X(p\,\Omega_\xi T_{\xi,\eta}
                      -T_{\xi,\eta}\Omega_\eta),\\
 df_{\xi,\eta}+X f_{\xi,\eta}\Omega_\eta
             &=d\ell_\xi T_{\xi,\eta}-d\ell_\eta/p .
\end{align*}
Here \(\Omega_\xi=dK_0(\xi)\) and the differential acts in
\emph{both} sets of variables.

\begin{theorem}\label{thm:discTower}
There is a unique family of integral restricted rows
\(\mathcal H_\xi(X)\) on these disks such that for every pair as above
\[
 \mathcal H_\eta(X)=f_{\xi,\eta}(X)
                 +p\mathcal H_\xi(pX)T_{\xi,\eta}(X).
\]
This family is compatible with finite unramified base extension. It has
\(v_p([X^j]\mathcal H_\xi)\ge\omega(j+2)-2\) for every \(j\ge0\).
The rows \(\mathcal P_j=-p[X^j]\mathcal H\) satisfy
\[
 \mathcal P_0=\ell,\qquad
 d\mathcal P_{j+1}=-\mathcal P_j\,dK_0\quad(j\ge0).
\]
At the marked point the first two values are
\(\mathcal P_0=\ell\) and \(\mathcal P_1=-(G+\ell K_0/2)\).
\end{theorem}

\begin{proof}
Every geometric residue point is defined over a finite field and
therefore belongs to a finite Frobenius orbit. Choose a cycle of
length \(l\) divisible by the size of the orbit, with one
\emph{independent} variable \(\xi_i\) on each of its disks, even
when the disks repeat. Indices are read modulo \(l\). Over the
product of the disks let \(f_i,T_i\) correspond to
\((\xi_i,\xi_{i+1})\). In the Banach module of \(l\)-tuples of
integral restricted rows define a map by
\[
 (\Phi H)_{i+1}(X)=f_i(X)+pH_i(pX)T_i(X).
\]
The difference of two outputs has Gauss norm at most \(p^{-1}\)
times that of the inputs. Iteration from zero gives the unique
fixed point. The stated coefficient filtration is preserved at
each iteration by \eqref{eq:Lestimate} and
\(\omega(j+2)+\omega(k)\ge\omega(j+k+2)\).

For this fixed point put
\(R_i=dH_i+XH_i\Omega_{\xi_i}+d\ell_{\xi_i}/p\).
The two differential equations on the product give
\[
 R_{i+1}(X)=pR_i(pX)T_i(X).
\]
All the norms are finite, so the largest is zero. As a result the
partial derivatives of \(H_i\) with respect to every other disk
variable vanish. In characteristic zero these series depend only
on \(\xi_i\). A cyclic rotation by the orbit length preserves
the equations with the variables relabeled. By uniqueness, copies
of the same residue point give the same single-variable row, where
the variable is the point in its disk. Repeating the cycle or
extending the unramified field also preserves the row by the same
uniqueness. Taking a repeated cycle if necessary gives two
independent variables even for a fixed residue point. This proves
existence and uniqueness for arbitrary successive pairs.

The constant term of the row equation is solved by
\(-\ell_\xi/p\) since \(T_{\xi,\eta}(0)=I\) and
\(f_{\xi,\eta}(0)=\ell_\xi-\ell_\eta/p\).
For the latter equality one may start with the original lift
in the completed ring and then vary the target. The other
equations follow by taking coefficients in \(R_i=0\).
At the marked point and all its arithmetic conjugates the
degree-one comparison already established solves this same
contracting system modulo \(X^2\). This proves the last assertion.
\end{proof}

\begin{corollary}\label{cor:discConstants}
For any cycle as in the proof write \(T_{i,j}=[X^j]T_i\) and
\(f_{i,j}=[X^j]f_i\). Then at every depth \(j\ge0\) the constant
at a chosen lift is given recursively by
\begin{align*}
 B_{i,j}&=-p f_{i,j}+
       \sum_{k=0}^{j-1}p^{k+1}\mathcal P_k(\xi_i)\,T_{i,j-k},\\
 \mathcal P_j(\xi_i)&=
 \frac{\displaystyle\sum_{a=0}^{l-1}
    p^{a(j+1)} B_{i-1-a,j}}{1-p^{l(j+1)}}.
\end{align*}
At a marked lift \(\xi\), the normalized row in
\eqref{eq:straighten} for the rational weight \(q\mathcal W\)
is \(q\mathcal H_\xi D_{\rm sc}\) to every order.
\end{corollary}
\begin{proof}
The term with \(k=j\) has matrix \(I\), so the coefficient
recursion is
\(\mathcal P_j(\xi_{i+1})=B_{i,j}+p^{j+1}\mathcal P_j(\xi_i)\).
Going around the cycle gives the formula, whose denominator is a
unit. For the second assertion use the cycle of arithmetic conjugates
of the marked point. Its transition is one of the deck signs.
Applying a deck sign to the unique fixed point of the contraction
shows that the \(ij\)-coordinate of \(\mathcal H\) transforms by
\(\rho\epsilon_{ij}\), exactly as for \(f_L\). Hence
\(\mathcal H_{\xi^*}D_{\rm sc}^*=\chi\mathcal H_\xi D_{\rm sc}\).
The change of basis used at the end of Proposition~\ref{prop:lineLift}
gives the identity at every degree by uniqueness in
\eqref{eq:straighten}.
\end{proof}

In particular the next depth has differential
\[
       d\mathcal P_2=(G+\ell K_0/2)\,dK_0
\]
on disks where the first two coefficients are given by the same
primitive formulas as at the marked point. On the marked disk
this follows by the differential recursion and the initial values.
It gives analytic iterated primitives with specified constants.
Identification by classical polylogarithms at higher depths is a
separate question.

\paragraph{A test before compression.}
For an independent finite test consider the unscaled tensor \(w\)
and the three weighted rows of \eqref{eq:line-combination}, including
their multipliers. In \texttt{shiftcheck.py} we use the original
N16 pairs and recover the two single-factor transfers separately.
For \(11\le p\le43\) prime, put \(d=\min(9,\lfloor p/2\rfloor)\).
Since \(d<p\), \(\omega(j)\ge d\) for \(j\ge d\). Modulo \(p^d\)
each single-factor transfer has degree \(<d\). Its two rows are
determined by the first \(2d+2p\) consecutive positive nodes in
these tests. Full unit pivot rank is checked for each factor and
each prime. The inputs are exact integers from the recurrence.

Write \(\mathcal A\) for the unnormalized block for a rational
weight in this basis, with target multiplier \(p\chi\). The
polynomial \((X+1)\mathcal A\) has degree at most \(d\) modulo
\(p^d\), by the same coefficient bound. Use the \(d+1\) nodes
\(0,\ldots,d\) to solve for the three residual rows and the
coefficients through degree \(d-3\) of \(p^2f\). The nodes have
unit differences, and the high-degree inverse is integral. For
all three weights and their sum the \(18\) residual entries vanish
modulo \(p^d\). Replacing the weight with the constant \(1\)
gives a nonzero residual at every tested prime. The six constants
and six linear coefficients divided by \(p\) for each weight agree
with the formulas of Sections~\ref{sec:line-locus}--\ref{sec:join}
modulo \(p^{d-2}\) and \(p^{d-3}\), respectively. At \(23\) this
compares all six formal entries at precisions seven and six. The
scalar observations at this prime continue to have rank four.

\paragraph{Checking the nine by six identity.}
The program \texttt{bridge\_check.py} interpolates the block before
summing and divides by the leading matrix, keeping the entire
primitive. At the eight primes \(11,13,17,19,23,29,31,37\)
it uses respectively \(6,6,8,9,11,12,12,14\) digits. It checks the
degree-two filtration, the \(p^3\) factor in the eliminated terms,
the four exact directions and the five obstructions. It then
compares the first coefficients with the separate high-degree
inverse just described. In particular an error in a scalar-invisible
direction at \(23\) is detected. The independent explanation of
this direction in Section~\ref{sec:collisionlift} also supplies
another proof of the required initial value.

\section{The two corrections from the cusp}\label{cusp}
We now compute the two other terms of \eqref{eq:line-combination}.
We use the angular convention and the letter \(D(y)\) for the modified
dilogarithm of Section~\ref{sec:line-locus}. For clarity we give all the
data of this calculation. The starting cusp fixes integration constants
even in characters on which the sheet transformations act trivially.

\subsection{A rational coordinate and the two differential rows}
Use \(B=(3-x)(x+9),\ z=x/(B(x+3)^4)\) and the pairs
\((1-x,1),(B,9B)\) of Appendix~\ref{app:n}. Here \(D,E\) without
an argument denote the radicals
\[
 D^2=(x-3)(x+1),\qquad E^2=(x-3)(x+9).
\]
The two angular multipliers are \(D_1=D,\ D_2=(x+3)E\). Use \(u(n)\)
as in Section~\ref{sec:line-locus} with these new data. Let
\(N\) act by the index and \(Z_i\) by the single-factor derivatives
of (N2). For reference, in the order \(1,N,Z_1,Z_2\), the two rows
defined by the inverse matrix in part 3 of Appendix~\ref{app:n} are
\begin{align*}
 R_A&=\left(\frac{72x}{(x+3)^3},\frac{24x(x+9)}{(x+3)^3},
       \frac{18D^2}{(x+3)^2},\frac{6E^2}{x+3}\right),\\
 R_B&=\frac{D^2}{(x+3)^2}
       \left(x,3x,x^2-12x-9,2(x+9)(x+3)^2\right).
\end{align*}
For \(C=A,B\), let \(Y_C(M)\) sum the row \(sR_A\), respectively
\(R_B/D\), applied to \(u_{00}(n)\) for \(0\le n<M\). Use the field
\(F=\Q(\zeta_{24})\), with \(\zeta_{24}=\exp(2\pi i/24)\),
\(h=\zeta_{24}^3+\zeta_{24}^{-3},\ s=2\zeta_{24}^4-1\).
The angular differential is \(du(n)=n\,dK_0\,u(n)\).
For five additive arguments \(g,d,e,l,r\) write
\(\mathcal M(g,d,e,l,r)\) for the matrix with diagonal \(g+id+je\)
in position \(ij\) and the two skew tensor actions displayed in
Section~\ref{sec:line-locus} with multipliers \(l,r\). Then
\[
 K_0=\mathcal M\left(\log\frac{9x}{(x+3)^4},\log D^2,
 \log\frac{-(x+3)^2}{9},\log\frac{1-x+D}{2},
 \frac12\log\frac{B+(x+3)E}{B-(x+3)E}\right).
\]
These are logarithms modulo roots of unity, also read as formal
multiplicative classes. In particular the second angular diagonal
uses \(\Delta_2/c_2\).

Define logarithmic rows \(\ell_A,\ell_B\) by the differentials
\begin{align*}
 \frac{d\ell_A}{s\,d\log x}&=
 \left(0,\frac{18}{E},0,\frac6D,\frac{24x(x-3)}{DE(x+3)},0\right),\\
 \frac{d\ell_B}{d\log x}&=
 \left(0,\frac{2(x-3)^2}{DE},\frac xD,
 \frac{(x-1)(x+3)}{D^2},\frac{2x}{E},0\right).
\end{align*}
Their constants are specified below. We claim
\begin{equation}\label{cusp:der}
       dY_C(M)=M^2 d\ell_C\,u(M).
\end{equation}
Here is a way to verify it at a single index. Write
\(e_{ij}(n)=u_{ij}(n)/(D_1^iD_2^j)\) and let \(\Delta^+\) take the
forward difference of the entire expression to its right.
The four \(Q\)'s of (N5), on a summand, are
\[
 \Delta^+\left(n^2
  (\Delta_2 e_{02},\,e_{10},\,2(x+3)e_{01},\,
                    2(x-3)(x+3)e_{11})\right),\qquad \Delta_2=D_2^2 .
\]
This follows by substituting the trinomial recurrence in each difference,
as in \cite[\S6]{boundary}. Thus (N5), with
\(d\log D=L_2\,d\log x\), gives precisely the displayed differentials
on summation. Equivalently, write the summand row as \(U_C(X)\)
on \(u\), replacing each \(Z_i\) by \(X/D_i\) in its appropriate
adjacent position. Multiplication by the shift \(S(X)\) of the previous
section gives
\[
 dU_C+XU_C\,dK_0=d\ell_C((X+1)^2 S(X)-X^2I).
\]
The latter equality is polynomial on clearing \(X+1\). Thus the identity
is available before evaluation on a particular solution.
For a direct check before any moment reduction, divide the \(A\) row
by \(s\) and insert the coordinate \(k\) below. Both sides now have
coefficients in \(\Q(k)\) after taking the \(dk\) components.
The cleared polynomials have degree at most three, since \(U_C\)
has degree one and \((X+1)^3 S(X)\) has degree at most three.
The script \texttt{cusp\_direct.py} checks all six entries at
\(X=0,1,2,3\) for both rows. The separate check in
\texttt{C\_algebra.py} verifies the moment equations.

Write \(P=D/(x-3), Q=E/(x-3)\). Since \(Q^2=3P^2-2\), put
\[
 k=(Q-1)/(P-1),\quad P=\frac{k^2-2k+3}{k^2-3},\quad
 Q=1+k(P-1),\quad x=\frac{3P^2+1}{P^2-1}.
\]
The two points we use are
\[
 k_c=(3+s)/2,\ (x,D,E)=(0,s,3s),\quad
 k_m=\frac{-hs-1}{2s/3-1},\ (x,D,E)=(9/7,-8s/7,12hs/7).
\]
In the rest of this calculation a subscript \({\rm reg},a\) takes
the leading coefficient at \(k=a\), using \(k-a\) as uniformizer,
before applying the logarithm. Let \(c_C\) be the residue of
\(d\ell_C\) at \(k_c\), so that
\[
 c_A=(0,6,0,6,0,0),\quad c_B=(0,-2,0,1,0,0).
\]
Normalize \(\ell_{C,{\rm reg},k_c}=c_C K_{0,{\rm reg},k_c}\).
This condition is unchanged on replacing the uniformizer by any
other one since the residue matrix of \(dK_0\) at the cusp is \(I\).

\subsection{A finite primitive with its constant term}
Let \(\mathcal R\) be the following ordered list, writing \(\iota^2=-1\),
\(\sqrt3=-\iota s\) and using positive signs first.
\[
 0,1,3,\ (3\pm s)/2,\ \pm s,\ \pm\sqrt3,\ 1\pm \iota h,\
 3\pm h\sqrt3,\ (3+e s+f\sqrt3(1+e s))/2\quad(e,f=\pm1).
\]
Let \(M_a,L_a\) denote the residues at \(a\in\mathcal R\) of \(dK_0\)
and \(d\ell_C\), respectively. For the last group take \(e\) as outer
index. The following abbreviated residue table gives the calculation
of the \(M_a\). A number in a grouped column is repeated at both roots
or at all four roots unless a tuple is displayed.
\[
\begin{array}{c|rrrrrrrr}
 &0,1,3&(3\pm s)/2&\pm s&\pm\sqrt3&1\pm\iota h&3\pm h\sqrt3&
 \text{last four}\\ \hline
 g&3&1&1&0&0&0&-4\\
 d&-2&0&0&2&2&0&0\\
 e&-2&0&0&0&0&0&2\\
 l&(-1,-1,1)&0&0&0&0&0&0\\
 r&(1,-1,1)&0&0&0&0&0&0
\end{array}
\]
For \(L_a\), retain just the nonzero rows in the original numbering.
\[
\begin{array}{c|rrrrrrr}
 A_1&0&(6,-6)&(6,-6)&0&0&0&0\\
 A_3&0&(6,-6)&(-6,6)&0&0&0&0\\
 A_4&0&0&0&0&0&0&(12,12,-12,-12)\\ \hline
 B_1&(2,-2,-2)&-2&2&0&0&0&0\\
 B_2&(1,1,-1)&0&0&0&0&0&0\\
 B_3&-1&1&1&2&-2&0&0\\
 B_4&(-2,2,-2)&0&0&0&0&0&0
\end{array}
\]
To verify the tables factor
\(x=-(k^2+3)(k^2-3k+3)/(k(k-3)(k-1))\) and use the rational
expressions for \(P,Q\). For instance \(s^{-1}d\ell_{A,4}/dk\) becomes
\(24(k^2-3)/(k^4-6k^3+18k^2-18k+9)\), and \(d\ell_{B,2}\)
becomes \(d\log(k(k-1)/(k-3))\). In detail, if
\(T=k(k-1)(k-3)\) and \(W=k^4-6k^3+18k^2-18k+9\), then
\[
 x+3=-W/T,\qquad \frac{1-x+D}{2}=\frac{k-3}{k(k-1)},\qquad
 \frac{B+(x+3)E}{B-(x+3)E}=-\left(\frac{k(k-3)}{3(k-1)}\right)^2 .
\]
The five multiplicative classes for \(K_0\)
are products of \(k-a\) to the exponents in the first table times
\(9,1,1/9,1,1/3\), respectively, modulo roots of unity.
There are no polynomial parts in the differential rows.

Let \(R_1,R_2\) be the two angular off-diagonal matrices in
\(\mathcal M\) with every entry replaced by its absolute value.
Put \(\xi_1=((1+s)/2)^2,\ \xi_2=(3+s)/(3-s)\). Set
\begin{align}
 B_C(k)&=-c_C\big(R_1D(\xi_1)+R_2D(\xi_2)\big)\notag\\
 &\quad+\sum_{a>b}(L_b M_a-L_a M_b)
 \left[D\left(\frac{k-a}{b-a}\right)-
 D\left(\frac{k_c-a}{b-a}\right)\right].\label{cusp:primitive}
\end{align}
Here \(a>b\) means that \(a\) occurs later in the list.
Put \(D(0)=D(1)=0\), dropping these terms also in the formal class.

\begin{lemma}\label{cusp:tame}
Reading \(D(y)\) as \([y]\), one has
\(\partial B_C=-\ell_C\wedge K_0\) in the rational exterior square
over \(F(k)\), with row-by-matrix multiplication. In particular
\[
 dB_C=(d\ell_C\,K_0-\ell_C\,dK_0)/2 .
\]
\end{lemma}
\begin{proof}
For the coefficient of \((k-a)\wedge(k-b)\) this is the definition
of the sum. The remaining terms involve at least one constant.
At each \(a\), the tame residue of \(\ell_C\wedge K_0\) is zero,
that is,
\[
 \ell_{C,{\rm reg},a}M_a=L_a K_{0,{\rm reg},a}.
\]
For reproducibility the complete finite test is as follows.
Take \(t_b(a)=a-b\) if \(b\ne a\), and \(1\) otherwise. Form
\(K_{0,{\rm reg},a}\) by the first table with \(t_b(a)\) in place
of \(k-b\), including its five leading constants. Use
\[
 \ell_{C,{\rm reg},a}
  = c_C K_{0,{\rm reg},k_c}
    +\sum_b L_b\log(t_b(a)/t_b(k_c)).
\]
For each of the \(2\cdot17\cdot6\) entries take the quotient of the
products on the two sides. Its 24th power is one. These multiplications
are in \(\Q[Z]/(Z^8-Z^4+1)\), as implemented by \texttt{cal} in
\texttt{cusp.py}. Each Steinberg wedge has zero tame residue.
For \(y\) of nonzero order one uses the value \(1\) of \(1-y\)
at a zero or the ratio \(-1\) of leading terms at a pole. At
a zero of \(1-y\) the value of \(y\) is \(1\). A residual
sum involving a constant and one linear factor must consequently
vanish, since the valuation at \(a\) extracts exactly the
coefficient of \(k-a\) in the mixed term.
Thus only a constant exterior square remains. Taking leading
coefficients at \(k_c\) kills this too. Indeed the two logarithmic
values there have the form \(c_C K_{\rm reg},K_{\rm reg}\) with
\(K_{\rm reg}\) diagonal, and the only unsubtracted arguments in
the primitive are roots of unity. At a zero or one of a cross ratio,
the wedge of the two leading coefficients is zero. This proves the
identity, and the differential follows as on the surface.
\end{proof}

\subsection{A finite criterion at a logarithmic pole}
\label{cusp:criterion-sec}
The continuation in Section~\ref{sec:line-locus} starts at an ordinary
point. On this curve we can also prove the existence of the endpoint
starting at the cusp itself. There is a possible resonance. The pole
of the shift at \(X=-1\) gives exactly the additional test needed to
eliminate it.

Here is the version for arbitrary finite rank and arbitrary residue matrix. Work locally at a smooth
point, with parameter \(t\) and \(\theta=t\,d/dt\), in characteristic
zero. Rows are restricted in \(X\), with coefficients regular in \(t\),
and we assume the same integral bounds as in the high-degree inverse
of Section~\ref{sec:line-locus}. In particular, all the operator
identities may be expanded in \(t\) at zero. Let \(b\ge1,\ a\ge0\)
be integers and put \(d=a+b\). In this paragraph \(S_*(X)\) denotes
the target shift and \(W(t)\) the target connection matrix in the
coordinate \(d\log t\). Assume
\[
 \begin{gathered}
 P(X)=(X+1)^d S_*(X)\ \text{ has degree at most }d,\qquad
 M=[X^d]P-I\ \text{is invertible},\\
 \theta S_*=(X+1)W S_*-X S_*W,\qquad
 P|_{t=0}=0.
 \end{gathered}
\]
Here \(P\) is polynomial in \(X\), and the entries of \(P\) and \(M^{-1}\) are
integral. For a row \(h\) set
\[
 \mathcal L_b(h)=(X+1)^b h(X+1)S_*(X)-X^b h(X).
\]
Suppose the given restricted block \(A\) satisfies
\(\theta A+XA W=\mathcal L_b(q)\) for a regular restricted row \(q\).
Shift equations involving poles are understood after clearing
\((X+1)^a\).

\begin{lemma}\label{cusp:resonance}
Let \(f\) be the unique restricted row for which
\(E=(X+1)^a(A-\mathcal L_b(f))\) has degree less than \(d\) in \(X\).
Then \(A=\mathcal L_b(f)\) holds if and only if the following two tests pass.
\begin{enumerate}
\item \(A|_{t=0}\) is divisible by \(X^b\).
\item For each positive integer \(m\) which is an eigenvalue of
\(W(0)\), one has
\[
 [t^m]\big(f(Y)P(Y-1)\big)=0\pmod {Y^a}
\]
in the indeterminate \(Y\).
\end{enumerate}
The tests use only finitely many Taylor coefficients of the given data
at integer nodes. When they pass, \(\theta f+XfW=q\). In particular,
if \(W(0)=\lambda I\) for a positive integer \(\lambda\) and
\(P=t^\lambda P_1\) with regular \(P_1\), the second test reduces to
\[
 f_c(Y)P_1(Y-1)|_{t=0}=0\pmod {Y^a},
 \qquad f_c(X)=-X^{-b}A|_{t=0}.
\]
\end{lemma}
\begin{proof}
The high-degree inverse discards all degrees below \(d\) in
\((X+1)^a\mathcal L_b\). The top multiplier on \(X^j\) in degree
\(j+d\) is \(M\). The same downward subtraction and passage to the
completion as in Section~\ref{sec:line-locus} produce a unique
candidate \(f\). Put
\[
 E=(X+1)^a(A-\mathcal L_b(f)),\qquad
 g=q-\theta f-XfW,\qquad e=[X^{d-1}]E .
\]
Thus \(\deg_X E<d\). The shift equation and the product rule imply
\[
 \theta E+XEW=(X+1)^a\mathcal L_b(g).
\]
Only degree \(d\) can survive on the left after discarding the lower
degrees. Inverting this degree gives \(g=eWM^{-1}\), independent of
\(X\). In particular the resulting system for \(E\) is homogeneous.

The first condition is necessary since \(P|_{t=0}=0\). If it holds,
uniqueness of the high-degree inverse at \(t=0\) gives
\(f|_{t=0}=f_c\) and \(E|_{t=0}=0\). To see necessity of the other
test, substitute \(X=Y-1\) in the definition of \(E\). Restricted
series admit translation by \(-1\) since binomial coefficients are
integral. Hence
\[
 E(Y-1)\equiv -f(Y)P(Y-1)\pmod{Y^a}.
\]

Suppose \(E\ne0\), and write \(E=t^m V(X)+O(t^{m+1})\) with
\(m>0,\ V\ne0\). Since \(M(0)=-I\), putting \(W_0=W(0)\) gives
\[
 V(X)(mI+XW_0)=X^b(X+1)^a vW_0,\qquad v=[X^{d-1}]V .
\]
The matrix on the left is invertible at \(X=0\). Thus \(X^b\) divides
\(V\). If \(mI-W_0\) is invertible then \((X+1)^a\) also divides
\(V\), by expansion at \(-1\). Otherwise the second test gives this
same divisibility. Either way \(\deg V<d\) forces \(V=0\), a
contradiction. This argument allows nontrivial Jordan blocks.
Consequently \(E=0\) and \(g=0\).

To evaluate the tests in increasing order, the argument just given
shows that \(E\) vanishes through all orders strictly below the first
untested eigenvalue \(m\). Since \(P|_{t=0}=0\), the test at \(m\)
needs only the rows \(f_j=[t^j]f\) with \(j<m\). They are obtained by
the recursion
\[
 X^b f_j(X)=-[t^j]A+
 (X+1)^{-a}\sum_{i=1}^j f_{j-i}(X+1)[t^i]P(X).
\]
This equality at known orders is used near the nonnegative integers.
To get \(f_j\) through degree \(a-1\) at zero, the first division by
\(X^b\) requires \(b\) extra coefficients. Subsequent evaluations
use only the nodes \(1,\dots,j\), at which division by \(X^b\)
preserves the Taylor order over the fraction field. For \(a=0\)
the second test is empty. This proves finiteness and the scalar
specialization.
\end{proof}

\subsection{Determination by the cusp}
\begin{proposition}\label{cusp:end}
Use the lift \(x^*=x^p(9/7)^{1-p}\), carrying the roots to their
Frobenius branches, including the action on constants.
Let \(T_C(X)\) take the target angular column to the source column at
index \(pn\) for \(X=n\). For each of the two normalized rows there is
a restricted endpoint satisfying
\[
 Y_C(pn)-pY_C^*(n)=p^2n^2 f_C(n)u^*(n).
\]
The row obtained from the shift before evaluating on a column satisfies
at \(k_m\)
\begin{align*}
 f_C(X)&=H_C^*(X)-pH_C(pX)T_C(X)\pmod{X^2},\\
 H_C(X)&=-\ell_C/p+X(\ell_C K_0/2-B_C)/p\pmod{X^2}.
\end{align*}
\end{proposition}
\begin{proof}
\par\smallskip\noindent\textit{The equation of rows.}
In a fixed unramified component take the completed localization on the
conic containing \(k_c\) and \(k_m\). Invert the two discriminants,
both \(c_i\), the factor \(B(x+3)^4\), the denominator of the
coordinate \(k\), and the determinant for the high-degree inverse.
These are units at both points by the displayed formulas and (N4).
The map to \(x\) is unramified there. The lift of \(D,E\) is
uniquely determined by reduction to \(D^p,E^p\), since these are
units and \(p>7\). At the cusp we still have regular transfer.
In fact the factor \(9x/(x+3)^4\) occurs in the transfer only through
the quotient of its \(p\)-th power by its target value, which is a
unit after cancellation. The angular variables are units away from
their singularities at both points. The shift on the target has its
scalar factor \(z^*=x^*/(B^*(x^*+3)^4)\), of order \(p\) at \(x=0\).

Use the block \(\mathcal A_C\) of Section~\ref{sec:line-locus} with
\(U_C\) in place of \(U_L\). Apply Lemma~\ref{cusp:resonance} with
\(t=x,\ b=2,\ a=1,\ \lambda=p\), taking
\[
 A=\mathcal A_C/p^2,\quad S_*=S^*,\quad
 W=\theta K_0^*,\quad q=(\theta\ell_C)T_C-\theta\ell_C^*/p.
\]
Indeed \(W(0)=pI\), the shift has at most a triple pole and the
required covariance of the block follows from the single-index
equation above by the telescoping in \eqref{eq:Lcov}. The Euler
differentials in these formulas are regular at the cusp.

Each nonzero digit has a positive power of \(z\), hence vanishes
there. For the zero digit the two unnormalized rows on
\((1,N,Z_1,Z_2)\) at \(x=0\) are
\((0,0,-6,-54)\) and \((0,0,3,-54)\). Substitute \(D_1=s\),
\(D_2=9s\), and multiply the rows by \(s\) and \(1/s\), respectively.
It follows that \(U_C(X)|_{k_c}=-Xc_C\). On the target the result
is also \(-Xc_C\), as the entries of \(c_C\) are rational. Thus
\[
 \mathcal A_C|_{k_c}=-pXc_C(T_C|_{k_c}-I).
\]
Since \(T_C(0)=I\), the first test holds, and the necessary cusp value is
\begin{equation}\label{cusp:initial}
 f_c(X)=\frac{c_C(T_C(X)|_{k_c}-I)}{pX}.
\end{equation}
In the second test \(P_1(-1)|_{x=0}\) has only row \(00\) possibly
nonzero. In fact each single-factor shift, multiplied by \(X+1\)
and evaluated at \(-1\), has first row \((-b_i^*,D_i^*)\) and
zero second row. At the cusp the angular variables are roots of
unity with their \(p\)-th powers as targets, as computed below.
The angular derivative in Appendix~\ref{angular} is diagonal there.
Consequently \(f_c(0)=c_CT_C'(0)|_{k_c}/p\) has entry \(00\) zero.
This proves the second test.

We have proved the endpoint identity in the formal neighborhood of
the cusp, using the candidate obtained by high-degree inversion on
the whole localization. Injectivity of expansion, as in
Section~\ref{sec:line-locus}, proves it throughout that localization.
Summation gives the stated formula at \(k_m\), and the Euler identity
of the lemma gives
\[
 df_C+Xf_C\,dK_0^*=d\ell_C T_C-d\ell_C^*/p .
\]
As an alternative verification, the initial rows at \(k_m\) already
follow from parts 7--10 of Appendix~\ref{app:n}. There
\(s^*=\chi s,\ D^*=\chi D\), so the two normalizations convert the
multiplier \(p\chi\) to \(p\) on the conjugated target. Ordinary-point
continuation then gives the same restricted row by uniqueness. In
both arguments \eqref{cusp:initial} uses the block before applying
it to a column. The scalar sums at zero would discard this information.

\par\smallskip\noindent\textit{Quadratic coefficient of the angular transfer.}

For the angular calculation of Appendix~\ref{angular} write \(y\) for the angular variable,
and initially use \(y^*=y^p\). Denote its matrix by
\(F_{\rm ang}=I+XF_1+X^2F_2+\cdots\). The first coefficient is
\(\diag(0,c)\), with
\(c=2\log((1-y^2)^p/(1-y^{2p}))\). In
\(dF_{\rm ang}=X(p\Omega F_{\rm ang}-F_{\rm ang}\Omega^*)\) the quadratic coefficient has
differential
\[
 dF_2=p\Omega F_1-F_1\Omega^*
 =\begin{pmatrix}0&pc\,d\log y\\ pc\,d\log y&c\,dc\end{pmatrix}.
\]
Since \(d\operatorname{Li}_2(u)=-\log(1-u)d\log u\), this gives
\[
 (F_2)_{12}=(F_2)_{21}=
      \operatorname{Li}_2(y^{2p})-p^2\operatorname{Li}_2(y^2).
\]
Indeed the depleted expression belongs to the completed ring by the
same moment formula as in \eqref{eq:modified-unit}. The possible
additive constants vanish by inversion \(y\mapsto 1/y\), which
negates both off-diagonal entries. The inversion law for the
dilogarithm has cancelling log squares in this difference.

For the diagonal, take the constant term at \(y=\infty\).
The angular column multiplied by \(y^{-n}\) has constant column
\((1,1)^t\) for every \(n\ge1\). The transfer is regular there.
To check this fact, write
\(h=y+y^{-1},\ D_y=y-y^{-1}\) and
\(h_*=y^p+y^{-p},\ D_{y,*}=y^p-y^{-p}\).
In the projection of a product with indices \(A,k\) the
degree in \(y\) of the coefficient of \(Q_{h_*}^l\) is at most
\(A+pk-pl\), by triangular subtraction in the Laurent exponent,
assigning weight one to \(y\) and to the original Laurent variable.
The two entries of \(R_j\) grow at most as \(y^{-p(j+1)},y^{-pj}\)
by the recurrence evaluated at the target.
Indeed this is immediate
for \(R_0,R_1\), and the two terms in the recurrence multiply
\(R_{j-1},R_{j-2}\) by quantities of growth \(O(y^{-p}),O(y^{-2p})\),
respectively, in the source variable at infinity. After projection the
first row uses \(R_{j-1}\) with \(A=0,\ j=k-l>0\), and the second
uses \(R_j\) with \(A=p-1\). Including the right factor
\(\operatorname{diag}(1,D_{y,*}^{-1})\) and the left factor
\(\operatorname{diag}(1,D_y)\), the largest possible exponents
are \(pj-pj=0\) and \(p-1+pj+1-p(j+1)=0\). The unprojected
initial term in the first row is constant. The bounds remain uniform modulo every power of \(p\).
Consequently the constant transfer at infinity fixes \((1,1)^t\)
by interpolation. The off-diagonal expressions above vanish there
by inversion and the expansion at zero, and \(c\) vanishes there.
It follows that both
diagonal integration constants vanish. In particular this computation
works for any angular factor before specialization. In matrix form
\[
 F_2=
 \begin{pmatrix}0&L\\ L&c^2/2\end{pmatrix},
 \qquad
 L=\operatorname{Li}_2(y^{2p})-p^2\operatorname{Li}_2(y^2).
\]

\par\smallskip\noindent\textit{Regularization and comparison.}
Write \(\tau=k-k_c\) and
\(\tau^*=k^*-\sigma(k_c)\), where \(\sigma\) is arithmetic
Frobenius. If \(x=\tau U\), then
\[
 \tau^*=\tau^p(9/7)^{1-p}U^p/U^* .
\]
Both \(U,U^*\) are units at the cusp. Thus the quotient
\(\tau^*/\tau^p\) is a unit reducing to one. Use the same source
parameter \(\tau\) to take the constant term of both \(K_0\) and
its pullback \(K_0^*\), setting the formal symbol \(\log\tau\)
to zero. Denote the results by \(K,K'\), respectively.
In particular \(K'\) contains the contribution
\(\log(\tau^*/\tau^p)|_{\tau=0}\) on the diagonal. Both matrices
are diagonal, and
\[
 pK-K'=(p-1)\mathcal M\big(\log(1/7),\log(-3),0,0,0\big).
\]
Indeed \(9x/(x+3)^4\) starts with \(x/9\), and the other two
diagonal arguments have values \(-3,-1\). This is also a check that
the result is independent of the uniformizer.

Write \(R=R_1 D(\xi_1)+R_2 D(\xi_2)\) and let \(R'\) use
\(\xi_1^p,\xi_2^p\) instead. The angular variables square to
\(\xi_1,\xi_2\) here since \((b_i+D_i)/(b_i-D_i)\) evaluates to
these two numbers. They are roots of unity, so any consistent
choice of angular square roots has their \(p\)-th powers as targets.
Using the quadratic coefficient just proved, with the scalar scale
included, gives
\[
 T_C|_{k_c}=I+X(pK-K')+
 X^2\big((pK-K')^2/2+R'-p^2R\big)+O(X^3).
\]
To see the multiplicities, the derivative at the identity of the
symmetric square sends the off-diagonal pair \(1,1\) to
\(\left(\begin{smallmatrix}0&2&0\\1&0&1\\0&2&0\end{smallmatrix}\right)\).
The first-order diagonal actions on the distinct factors commute.
Their squares and mixed products give the displayed half-square.

Let \(f_{\rm cand}=H_C^*(X)-pH_C(pX)T_C(X)\) through degree one.
By Lemma~\ref{cusp:tame},
\(dH_C+XH_C\,dK_0=-d\ell_C/p\bmod X^2\).
It follows by the transfer differential that \(f_{\rm cand}\) solves
the equation for \(f_C\) modulo \(X^2\). To ensure that the constants
are determined in the same ring, put
\(\delta\ell=\ell_C^*-p\ell_C,\ \delta K=K_0^*-pK_0\). Direct expansion gives
\begin{align*}
 [X^0]f_{\rm cand}&=-\delta\ell/p,\\
 [X]f_{\rm cand}
 &=\frac{\delta\ell\,\delta K}{2p}
 -\frac{1}{p}\left(B_C^*-p^2B_C-
       \frac p2(\delta\ell\,K_0-\ell_C\,\delta K)\right).
\end{align*}
The bracket on the right is the sum of \eqref{eq:modified-unit}
over the primitive, including its constants, since
\(\partial B_C=-\ell_C\wedge K_0\). Both coefficients are thus in
the completed localization away from the argument divisors after
inverting \(p\). For clarity, the norms of all nonzero differences of
finite roots are supported on \(2,3\). Those of their differences
from \(k_m\) are supported on \(2,3,5,7\). This follows by multiplying
the conjugates under \(\zeta_{24}\mapsto\zeta_{24}^n\) for
\(n=1,5,7,11,13,17,19,23\), as verified in \texttt{cuspverify.py}.

We may retain the cusp itself in this localization. For the logarithm
differences this follows from the unit formula for \(\tau^*/\tau^p\).
For a cross ratio tending to one use reflection to move the zero to
its argument, negating both the modified dilogarithm and the
alternating logarithmic correction. Each vanishing argument \(y\) is
now \(\tau\) times a unit, so \(y^*/y^p\) is again a unit reducing
to one. The depleted series used in \eqref{eq:modified-unit} has
denominators only in \(1-y^p\), and the Taylor terms of order at
least two are polynomials in \(y^p/(1-y^p)\) times the corresponding
divided powers of \(\log(y^*/y^p)\). The series converge in the
completed localization retaining this zero. Hence the expansion at
the cusp computes the constants of the very same functions used at
\(k_m\).

In this expansion \(D(y)\) for a vanishing argument has zero constant
term by its ordinary series at zero and
\(\log(1-y)|_{\tau=0}=0\). Reflection gives the same result at
one. All other terms of the primitive specialize directly. Thus the
two pairs of regularized values of \(\ell_C,B_C\) are
\[
 (c_C K,-c_C R),\qquad (c_C K',-c_C R').
\]
The rule for the pulled-back logarithm uses the same leading factor
as in \(K'\), since \(c_C\) is rational. Substitution gives in
degrees zero and one
\[
  \frac{c_C(pK-K')}{p},\qquad
  \frac{c_C}{p}\big((pK-K')^2/2+R'-p^2R\big).
\]
These are exactly the two values of \eqref{cusp:initial}. For the
difference of the actual and proposed rows the degree-zero coefficient
has zero differential, so vanishes by its cusp value and injectivity
of expansion. The degree-one coefficient now has zero differential
as well and vanishes for the same reason. This proves the proposition.
\end{proof}

\subsection{A second proof at the collision prime}\label{sec:collisionlift}

We give a second way to pass from a scalar endpoint to an identity
of rows. Its input for N16 is existence of the restricted endpoint
in \eqref{input} from \cite[\S\S3--4, 6--8]{boundary}.
For the other two weights we use the proof at the cusp above.
This argument bypasses the comparison of the nine reduced coefficients
with the moment connection.

\paragraph{A quotient of rank one.}
Use the adjacent matrix \(A(X)\) of Section~\ref{sec:normal}
for a single pair \((b,c)\) of \(p\)-adic integers with
\(c\Delta\) a unit, \(\Delta=b^2-4c\), \(p>7\).
Let \(M(X)\) be the adjacent transfer of Appendix~\ref{angular}.
Set \(A_{[0]}=I\), \(A_{[k]}(X)=A(X+k-1)\cdots A(X)\) for \(k>0\).
Write \(\mathcal T=\Z_p\langle X\rangle\) and
\(Q_b(z)=1-2bz+\Delta z^2\). For a unit \(y\) with \(Q_b(y)\)
a unit put
\[
\begin{aligned}
 L_{1,y}(h)&=(X+1)h(X+1)yA(X)-Xh(X),\\
 \mathcal C_y(g)&=(y^{p-1})^X
     \sum_{k=0}^{p-1}y^k g(pX+k) A_{[k]}(pX)M(X).
\end{aligned}
\]
Powers with exponent \(X\) use a principal unit.
Let \(\mathcal R_1=\mathcal T\oplus X\mathcal T\).

\begin{lemma}\label{lem:scalarline}
The quotient \(\mathcal R_1/L_{1,y}(\mathcal T^2)\) is free on the
class of \(e_0=(1,0)\). The map \(\mathcal C_y\) acts on it by
the sign \(\leg{Q_b(y)}\).
\end{lemma}
\begin{proof}
The determinant of \(I-yA(\infty)\) is \(Q_b(y)\). Thus the first
assertion is the case \(d=e=1\) of the division rule. For \(k>0\)
the second column of \(A_{[k]}(pX)\) is divisible by \(X\), and
\(M(0)=\diag(1,\leg{\Delta})\). For \(k=0\) use that \(g(0)\)
is supported on \(e_0\). Thus the space is preserved. The shift
identity for \(M\) telescopes to
\[
 \mathcal C_y(L_{1,y}h)=
 p L_{1,y}\big((y^{p-1})^X h(pX)M(X)\big).
\]
To compute the induced scalar, work with indeterminates \(z,U\),
\(\alpha=1+pU\) and target \(z'=z^p/\alpha\). Use the \(p\)-adic
completion of \(\Z_p[z,U,1/Q_b(z)]\). Since \(Q_b(z')\)
reduces to \(Q_b(z)^p\), it is invertible. The same triangular
division in \(X\) works with target \(z'A\), even at \(z=0\),
since only the determinant of \(I-z'A(\infty)\) is inverted.
We obtain a scalar \(a(z,U)\) and a restricted row \(h\) with
\[
 \alpha^X\sum_{k=0}^{p-1}z^k e_0 A_{[k]}(pX)M(X)
     = a(z,U)e_0 + L_{1,z'}h.
\]
Expansion at \(z=0\) is injective by clearing denominators
modulo each \(p^j\). Apply this identity at \(X=n\) to
\((z')^n V_n\), where \(V_n=(T_n(b,c),T_{n-1}(b,c))^t\)
and \(V_0=(1,0)^t\). The transfer also holds at zero by its
constant matrix. Sum formally over \(n\ge0\). The upper endpoint
goes to zero in the \(z\)-adic topology and the lower endpoint
is zero. The trinomial generating series gives
\[
 Q_b(z)^{-1/2}=a(z,U) Q_b(z')^{-1/2}.
\]
Consequently \(a^2=Q_b(z')/Q_b(z)\), and reduction of the same
series gives \(a\equiv Q_b(z)^{(p-1)/2}\bmod p\), by the branch
with constant term one. Both identities hold in the completed ring.
Setting \(z=y\) and \(U=(y^{p-1}-1)/p\) makes \(z'=y\), so
\(a^2=1\) and Euler's criterion fixes the sign. No evaluation of
the generating series on its circle of convergence is involved.
\end{proof}

\paragraph{Two coincident parameters.}
Take two pairs \((b_i,c_i)\) as above with \(b_i\) units.
Let \(a=b_2/b_1\) and suppose \(c_2/a^2\equiv c_1\bmod p\).
For a unit scale \(\lambda\) put
\[
 S_o=\lambda A_1\otimes\Sym^2 A_2,\quad
 T_o=(\lambda^{p-1})^X M_1\otimes\Sym^2 M_2,\quad
 z_0=\lambda a^2,\quad y=z_0\Delta_1 .
\]
Assume \(\det(I-S_o(\infty))\) is a unit. For a shift and
transfer pair \(S,T\) use
\[
 \mathcal C_{S,T}(r)=\sum_{k=0}^{p-1}
     r(pX+k) S_{[k]}(pX)T(X),
 \qquad
 L_{2,S}(h)=(X+1)^2h(X+1)S(X)-X^2h(X).
\]
The products \(S_{[k]}\) have the same order as \(A_{[k]}\).
Use \(\mathcal R_o\) for the space \(\mathcal R\) from
Section~\ref{sec:normal} with multiplicities \(1,2\), and write
\(\mathcal R_4=\bigoplus_{j=0}^3 X^j\mathcal T E_j\)
for the corresponding cubic space. Denote the quotient of
\(\mathcal R_o\) by the intersection with the image of \(L_{2,S_o}\)
by \(\mathcal E_o\), and use \(\mathcal E_4\) for the same construction
with \(S_4=z_0\Sym^3 A_1\).

\begin{theorem}[Lifting at a collision]\label{thm:collisionlift}
The operator \(\mathcal C_{S_o,T_o}\) acts on \(\mathcal E_o\).
There is a split exact sequence intertwining block operators
\[
 0\longrightarrow\mathcal T_0
 \longrightarrow\mathcal E_o\longrightarrow\mathcal E_4
 \longrightarrow0
\]
of free \(\Z_p\)-modules of ranks \(1,5,4\), respectively.
The action on \(\mathcal T_0\) is by the scalar
\[
           \mu_0=p\leg{\Delta_1}\leg{Q_{b_1}(y)} .
\]
For every \(r\in\mathcal R_o\), if
\(\mathcal C_{S_o,T_o}(r)-\mu_0 r\) is an exact shifted difference
after cubic projection, it is an exact shifted difference in all
six coordinates.
\end{theorem}
\begin{proof}
Let \(P(X)\) be the matrix of Lemma~\ref{move} for the change
from \(c_1\) to \(c_2/a^2\) and put \(D=\diag(1,a^{-1})P\).
For the individual pairs \(V_{2,n}=a^nD(n)V_{1,n}\). By single-factor
uniqueness after clearing denominators this implies
\[
 A_2(X)D(X)=aD(X+1)A_1(X),\quad
 M_2(X)D(X)=(a^{p-1})^X D(pX)M_1(X).
\]
Define a constant invertible matrix \(L\) by its inverse
on an arbitrary column \(v=(v_0,\ldots,v_5)^t\),
\[
 L^{-1}v=\left(v_0,\frac{2v_1+v_3}{3},\frac{v_2+2v_4}{3},v_5,
                   v_1-v_3,v_2-v_4\right)^t .
\]
For every two by two matrix \(A\),
\[
 (A\otimes\Sym^2 A)L
    = L\,\diag(\Sym^3 A,(\det A)A).
\]
Indeed on \((xZ^2,xZT,xT^2,uZ^2,uZT,uT^2)^t\) the last two
coordinates after applying \(L^{-1}\) are
\((xT-uZ)(Z,T)^t\). The first four are the coefficients of
\((x+u t)(Z+Tt)^2\) divided by \(1,3,3,1\), in that order.
Expansion proves the identity on the entire module.

Put \(K(X)=(I_2\otimes\Sym^2 D(X))L\), with \(K_4\) its first
four columns. The preceding identities give
\[
\begin{aligned}
 S_o K(X)&=K(X+1)\diag(S_4,S_2),\\
 T_o K(X)&=K(pX)\diag(T_4,T_2),\\
 S_2&=y\,\frac X{X+1}A_1(X),\qquad
 T_2=\leg{\Delta_1}(y^{p-1})^X M_1(X),\\
 T_4&=(z_0^{p-1})^X\Sym^3 M_1(X).
\end{aligned}
\]
Here we used both determinant identities,
\(\det A_1(X)=\Delta_1 X/(X+1)\) and
\(\det M_1(X)=\leg{\Delta_1}(\Delta_1^{p-1})^X\).
Both leading shifts minus the identity are invertible. Indeed
modulo \(p\) the constant rescaling \(\diag(1,a^{-1})\) and \(L\)
conjugate \(S_o(\infty)\) to the direct sum of the leading shifts
since \(c_2/a^2\equiv c_1\). This requires no evaluation of a
restricted change of basis at infinity. In particular
\(Q_{b_1}(y)\) is a unit.

Right multiplication by \(K\) identifies \(\mathcal R_o\) with
\(\mathcal R_4\oplus X\mathcal R_1\). In fact the upper right entries
of \(D,D^{-1}\) are divisible by \(X\), and increasing the second
index by \(j\) costs at least \(X^j\) in the symmetric power.
The matrix \(L\) only mixes equal weights, the last two weights
being \(1,2\). The same multiplication intertwines the difference
operators on arbitrary restricted primitives, since the first shift
uses \(K(X+1)\). It intertwines the block operators by telescoping
the two displayed matrix identities at every digit.

These block operators preserve the indicated weighted spaces.
In a positive digit the first adjacent step contributes the required
column powers of \(X\). In digit zero use the diagonality of each
\(M_i(0)\) and the weight of the input coordinates. Moreover the
relation \(S_{[p]}(pX)T(X)=T(X+1)S(X)\) gives
\[
 \mathcal C_{S,T}(L_{2,S}h)=p^2 L_{2,S}(h(pX)T(X))
\]
whenever the input difference is regular, by cancellation over the
\(p\) digits. For the last two coordinates the corresponding formulas
simplify to
\[
 L_{2,S_2}h=X L_{1,y}h,\qquad
 \mathcal C_{S_2,T_2}(Xg)=p\leg{\Delta_1} X\mathcal C_y(g).
\]
Indeed the extra factors in the \(k\) steps multiply to
\(pX/(pX+k)\) for \(k>0\), cancelling the input \(pX+k\).
For \(k=0\) the input already supplies \(pX\).
The quotient therefore splits as \(\mathcal E_4\) and the line of
Lemma~\ref{lem:scalarline}. The division rule gives rank four for
the cubic quotient. The action on the line proves the theorem.
\end{proof}

In particular \(X(0,0,0,0,1,0)K^{-1}\) has zero cubic projection
and a nonzero class in \(\mathcal E_o\). Even vanishing on every
physical column cannot by itself imply exactness of a general block.
At any other multiplier the extra condition is precisely vanishing
of the line component of the input class, since the coefficient
ring has no torsion.

\paragraph{Application to the initial row of Section~\ref{sec:line-locus}.}
Here the subscript on \(Q_b\) denotes the first parameter \(b\),
with \(c=49\). At \(23\) the ratio \(a=12\) gives \(z_0=-3/1250\) and
\[
 y=288/625\equiv3,\qquad Q_2(y)=1-4y-192y^2\equiv9\pmod{23}.
\]
Thus \(\mu_0=p\chi=-23\). Also \(K_4=B\) of Section~\ref{collision}.
For \(r=(39+140X)E_{00}\), multiply \eqref{input} at index \(n\)
by \(p^2 n^2\) and subtract the result from the corresponding
equation at \(n+1\). This says that
\[
 \left(\mathcal C_{S_o,T_o}(r)-p\chi r-p^2 L_{2,S_o}(f)\right)(n)
 w(n)=0.
\]
After multiplying the row by \(K_4\) and clearing \(X+1\), it
annihilates the cubic column for every positive integer.
Theorem~\ref{B} gives uniqueness there, also over the fraction field
by clearing a common power of \(p\). The projected difference is
therefore exact. Theorem~\ref{thm:collisionlift} gives an exact
difference in the free six-coordinate space. Away from \(23\)
Theorem~\ref{B} gives this last step directly on that space.

The two remaining rational weights in \eqref{eq:line-combination}
already have exact block differences by the resonance argument of
Proposition~\ref{cusp:end}. At the marked point its factors \(s\)
and \(1/D\) both transform by \(\chi\), so removing either gives
the multiplier \(p\chi\). Constant changes of adjacent basis simply
conjugate each shift and each digit as above. Subtract their two
block differences according to \eqref{eq:line-combination}, and
divide in the fraction field by \(q\). This gives the required
initial identity \eqref{eq:Lblock} since \(q^*=\chi q\).
The high-degree inverse and \eqref{eq:Lestimate} recover an integral
primitive after division by \(p^2\), including at \(37\).
Only the elementary shift identities, differential covariance and
the high-degree inverse from Section~\ref{sec:line-locus} enter the
cusp existence argument. None requires the initial value being
proved. The two constructions of that value must agree by uniqueness
of the high-degree inverse.

As an independent finite check, \texttt{hidden.py} interpolates the
change of parameter at \(23\) from the original pairs. It uses the
row with value
\[
 XZ\big((D_{11}x+D_{12}u)T-(D_{21}x+D_{22}u)Z\big).
\]
Here \((Z,T)^t=D(X)(x,u)^t\) on the physical column, so this row
vanishes there. Before evaluation its reduction is
\(X(E_{01}-E_{10}/12)\) modulo \(23\). This has nonzero class since
the four eliminated directions have independent degree-two parts.
The block residuals for the row and its image agree after scaling
by \(-23\) modulo \(23^{11}\), and changing the sign fails the test.
This finite calculation illustrates the action on the quotient.

\section{Five-term relations and regulator comparison}\label{sec:join}

We first convert the three computations to the same angular frame.
We then compare the resulting logarithms and rational symbols. All
symbol identities in this section precede specialization to a
\(p\)-adic field. In particular the argument requires no independence
of \(p\)-adic periods. Set \(F=\Q(\zeta_{24})\), \(E=\Q(h,s)\subset F\),
and \(\mathcal G={\rm Gal}(F/\Q)\), with the choices of radicals
in Section~\ref{cusp}. We identify \(\mathcal G\) with
\((\Z/24\Z)^\times\) by the action on \(\zeta_{24}\).
For \(0\le j<6\) put
\[
 i=\lfloor j/3\rfloor,\quad l=j\bmod3,\quad
 (\nu_0,\ldots,\nu_5)=(2,1,2,0,3,0),\quad
 \theta_j(\sigma)=\sigma(e_{\nu_j})/e_{\nu_j}.
\]
Here \((e_0,e_1,e_2,e_3)=(1,h,s,hs)\) as in
Section~\ref{finite}. We write
\(P_j=\sum_{\sigma\in\mathcal G}\theta_j(\sigma)\sigma\).
In multiplicative notation \(P_j(y)=\prod_\sigma
\sigma(y)^{\theta_j(\sigma)}\). Thus \(P_j/8\) is the character
projector. Applied to elements from \(E\), it restricts to
\(\pi_{\nu_j}\) of Section~\ref{subsec:exterior}.

\subsection{Passage from the three angular frames}
Write \(m_j=(8s)^i(10hs)^l\), \(M=\diag(m_0,\ldots,m_5)\).
In each calculation the angular column at the marked point is \(Mw\).
Indeed, on the surface the two scalings of the original pairs are
\(1/100,1/24\). On the conic they are \(-1/7,36/49\).
Dividing the corresponding \(D_1,D_2\) by these respective scalings
gives \(8s,10hs\) in both cases. In order \(A,B,L\), the multipliers
of the normalized sums are
\[
 (q_A,q_B,q_L)=\frac1{63}\left(\frac{100}{s},\
 -\frac{425\cdot63}{18}\frac{-8s}{7},\
 \frac{3330}{v}\right),\qquad v=s/5 .
\]
In fact the conic weights were \(sR_A,R_B/D\), with \(D=-8s/7\),
and \(3996\cdot63/(35(r+2))=3330\) for \(r=4/25\).
Thus \eqref{eq:line-combination} gives the asserted multipliers.

Let \(C\) run over \(A,B,L\), writing \(L\) for the surface calculation
and \(B_L=-G\) for its sign-projected primitive. We use \(B_C\)
both for the row of symbols and its evaluation under the modified
Coleman dilogarithm \(D\). At the marked point the preceding sections
give the formal identity and the analytic formulas
\begin{align*}
 \partial B_C&=-\ell_C\wedge K_0,\\
 H_C&=-\ell_C/p+X(\ell_C K_0/2-B_C)/p\bmod X^2,\\
 f_C&=H_C^*-pH_C(pX)T_C\bmod X^2 .
\end{align*}
Here \(\ell_L=\ell\) and \(K_0\) is read in the frame of \(C\).

For formal expressions write \(\operatorname{Av}\) for the simultaneous
average of the eight Galois actions on coefficients and arguments.
Analytically this means averaging over all embeddings into a fixed
algebraic closure of \(\Q_p\), including embeddings in different
local factors. At the marked point
\[
 q_C^*=\chi q_C,\quad M^*=MJ,\quad T_C M^*=M T.
\]
The last equality follows by the single-factor transfer in each
scaled basis, before taking tensor products. In particular it is
valid at \(23\). Each \(q_C Y_C\) is the same rational weighted sum
under every embedding, and \(q_CY_C^*=\chi q_CY_C\).
Consequently a representative for \(f\) in \eqref{input} is
\(\operatorname{Av}\sum_C q_C f_C M^*\). Since the target permutes
the eight embeddings, we have
\begin{align*}
 \operatorname{Av}\sum_C q_C H_C^* M^*
    &=\chi\,\operatorname{Av}\sum_C q_C H_C M,\\
 \operatorname{Av}\sum_C q_C H_C(pX)T_C M^*
    &=\left(\operatorname{Av}\sum_C q_C H_C M\right)(pX)T.
\end{align*}
The constant and linear equations in \eqref{eq:straighten} are
invertible in succession. This gives
\(H=\operatorname{Av}\sum_C q_C H_C M\bmod X^2\).

In the rational multiplicative group, with logarithms treated as
classes and scalars extended to \(F\), we have
\(K_0 M=M\boldsymbol K\). Here are explicit checks. The diagonal
arguments of \(K_0\) at position \(j\), modulo roots of unity, are
\[
 \frac{343}{10000}\left(\frac{-192}{49}\right)^i
                  \left(\frac{-600}{294}\right)^l .
\]
The leading factor equals \(\lambda \sqrt{49}\,294\) up to sign.
The two off-diagonal logarithms are those of
\((2+s)/(2-s)\) and \((1+hs)/(1-hs)\) modulo roots of unity. Indeed
\((1+4s)/7=(2+s)/(2-s)\) and
\((12+5hs)/(12-5hs)=-((1+hs)/(1-hs))^2\).
These are the off-diagonal entries after scaling the first angular
pair by \(8s\) and the second by \(10hs\), taking the symmetric
square derivative in the second factor. Thus analytically
\(K_0 M=-pM K_\infty\), in view of the definition of \(Q_\infty\).
In \(H_1\) we subtract \(H_0K_\infty/2\) from \(H'(0)/p\).
This cancels the term in \(\ell_C K_0/2\) and gives
\begin{equation}\label{join:forms}
 H_0=-\frac1p\operatorname{Av}\sum_C q_C\ell_C M,\qquad
 H_1=-\frac1{p^2}\operatorname{Av}\sum_C q_C B_C M .
\end{equation}
At \(23\) these formulas apply to the representative just chosen.
The intrinsic assertion will follow after compression of \(f\).

\subsection{Exact arithmetic of the logarithms and symbols}
The numbers \(t_{Cj}=63q_Cm_je_{\nu_j}\) are rational.
Write \(\ell_{Cj}=\log y_{Cj}\) with the arguments from the surface
or the leading-coefficient products of Lemma~\ref{cusp:tame}.
Let \((u,d)\in I_j\) list the arguments and coefficients of
\(63\alpha_j\) in Section~\ref{finite}, taken before coefficient
extraction. Then
\[
 \prod_C P_j(y_{Cj})^{t_{Cj}}
       =\prod_{(u,d)\in I_j} P_j(u)^d
 \quad\text{in } F^\times\otimes\Q .
\]
Here products with rational exponents are read additively in the
rational tensor product. Clear denominators, divide the resulting
integer exponents on both sides by their common gcd and raise the
quotient to power 24. The results in order are \(1,1,1,1,1,1\),
by reduction modulo \(Z^8-Z^4+1\). The function \texttt{logtest} in
\texttt{join.py} performs these steps. Dividing the additive
equality by \(8\cdot63e_{\nu_j}\) and applying \(-\log_p/p\)
proves the assertion on \(H_0\) in Theorem~\ref{conj:coleman}.

To compare the second coefficients, use the rational pre-Bloch group
of \(F\). Write \(\Delta_j\) for the difference of the two symbol
rows in position \(j\), with the normalization
\[
 \Delta_j=63e_{\nu_j}
 \left(\left(\operatorname{Av}\sum_C q_C B_C M\right)_j
                  -\boldsymbol\Gamma_j\right).
\]
The expression is rational because \(63q_Cm_j=t_{Cj}/e_{\nu_j}\)
and every nonzero table entry in position \(j\) has label \(\nu_j\).
Explicitly,
\[
 \Delta_j=\frac{P_j}{8}\left(
      \sum_C t_{Cj} B_{C,j}-\sum_{\nu=1}^{31}c_{\nu,j}[y_\nu]\right).
\]
It transforms by \(\theta_j\). Its exterior boundary is zero.
Indeed \(K_0M=M\boldsymbol K\), where \(\boldsymbol K\) is invariant
under the simultaneous action on scalars and classes. Consequently
averaging \(-\ell_C\wedge K_0\) after multiplication by \(q_C,M\)
gives \(-\boldsymbol\alpha\wedge\boldsymbol K\) by the logarithm
calculation. This equals \(\partial\boldsymbol\Gamma\) by
Theorem~\ref{thm:exterior}. This scalar extension causes no ambiguity
since it is faithful on rational vector spaces.

\subsection{A certificate using only five-term relations}\label{join:five}

We give an explicit reduction that avoids any regulator comparison.
The regulator proof below provides a separate way to check the same
rational identities. Write \(\mathcal D(F)=\Z[F\setminus\{0,1\}]\)
for the free symbol group. At first this group has no relations.
Use the following input \(V_j\in\mathcal D(F)\otimes\Q\).
\begin{enumerate}
\item Add \(t_{Aj}B_{A,j}(k_m)+t_{Bj}B_{B,j}(k_m)\) from
\eqref{cusp:primitive}, replacing \(D(y)\) by \([y]\).
\item For the surface use the unprojected sum \(G_j\) of the
four-step subtraction procedure. Add
\(-t_{Lj}\sum_{\epsilon=\pm1}\epsilon^i
G_j(\epsilon a,v,b)/2\) at the marked point.
Since \(v=s/5,\ b=12h/25\), the two remaining signs are the
Galois signs of \(s,h\). The character on these signs is
\(\theta_j\), as is also seen from \(q_Lm_je_{\nu_j}\in\Q\).
\item Subtract \(\sum_{\nu=1}^{31}c_{\nu,j}[y_\nu]\).
Combine equal arguments and discard zero coefficients.
\end{enumerate}
Then \(P_jV_j/8=\Delta_j\), since applying the character projector
twice has the same effect as applying it once. The function
\texttt{testdata} in \texttt{join.py} constructs precisely these
six unprojected inputs.

For distinct \(x,y\in F\setminus\{0,1\}\), put
\[
 r=y/x,\quad t=(1-x)/(1-y),\qquad
 \Phi(x,y)=[x]-[y]+[r]+[t]-[rt].
\]
The integral pre-Bloch group in this argument is the quotient
of \(\mathcal D(F)\) by these five-term expressions, in the convention
of \cite[\S3.3.4]{BDG}. Define an operator on the free group by
\[
 \mathcal A[z]=[z]-[1-z]-[1/z]+[1-1/z]
                 +[1/(1-z)]-[1-1/(1-z)].
\]
These six terms are the alternating sum over the fractional linear
transformations permuting \(0,1,\infty\).

\begin{lemma}\label{join:alternate}
Over any number field containing a primitive twelfth root of unity,
an integral symbol sum \(U\) with even coefficients and
\(\mathcal A U=0\) in the free group is zero in the integral
pre-Bloch group. For a rational sum \(\mathcal A U=0\) alone suffices
in the rational pre-Bloch group.
\end{lemma}
\begin{proof}
Work first in the integral quotient. Put
\(T(z)=[z]+[1/z]\) and \(C(z)=[z]+[1-z]\).
Adding the relations at \((x,y)\) and \((1/x,1/y)\) gives
\(T(y)=T(x)+T(y/x)\). Interchanging \(x,y\) shows
\(2T(y/x)=0\), and every admissible argument occurs as such a
ratio. Also \(T(uv)=T(u)+T(v)\) when \(u,v,uv\) are admissible,
by taking \(x=u,y=uv\). Adding the relations at \((x,y)\) and
\((1-x,1-y)\) now gives
\[
 C(x)-C(y)=-T(r)-T(t)+T(rt)=0 .
\]
For a primitive twelfth root \(\xi\) take \(z=\xi^2\). Then
\(1-z=1/z\), so \(C(z)=T(\xi^2)=2T(\xi)=0\).
Thus reflection changes sign exactly, and inversion changes sign
after multiplication by two. Both operations generate the six
transformations in \(\mathcal A\).

Consider one orbit. If the stabilizer of a representative contains
only even transformations, each argument has a well-defined sign
relative to the representative. Its coefficient in the alternating
sum at the representative contributes its signed coefficient
times the stabilizer size. Hence the signed sum of coefficients
vanishes as an integer. Evenness lets us replace every term by
the corresponding signed multiple of the representative. If the
stabilizer contains an odd element, that element is a transposition
and its fixed argument belongs to \(\{-1,1/2,2\}\).
Now \(2[-1]=T(-1)=2T(\xi^3)=0\), \(2[1/2]=C(1/2)=0\)
and \([2]= -[-1]\). This proves the integral assertion. Clearing
denominators and doubling proves the rational assertion.
\end{proof}

\begin{proposition}\label{join:certificate}
For each \(j\) the signed sum \(P_jV_j\) divided by the integer \(g_j\)
in the table below belongs to \(\mathcal D(F)\) and is zero in the
integral pre-Bloch group. In particular every \(\Delta_j\) vanishes
rationally.
\end{proposition}
\begin{proof}
The supplied file \texttt{five.json} has six lists of triples
\((x,y,n)\). Each of \(x,y\) is encoded by a list of rational
coefficients in increasing powers of \(Z=\zeta_{24}\), omitting
trailing zeros. The third entry is an integer. Let
\[
 \Psi_j=\sum_{(x,y,n)\ {\rm in\ list}\ j} n\,\Phi(x,y),
 \qquad U_j=P_j(V_j-\Psi_j).
\]
The table records the checks in the free group, before using any
five-term or symmetry relation. The column \(d_j\) gives a common
denominator for \(V_j\). The column \(N_j\) counts distinct keys
before cancellations in the expansion of \(\mathcal A U_j\)
following the order specified below.
\[
\begin{array}{c|r|r|r|r|r|c}
 j&\# V_j&d_j&\#\text{ triples}&g_j&N_j&\mathcal A U_j\\ \hline
 0&79&2&68&75&1961&0\\
 1&117&1&212&1000&5663&0\\
 2&55&1&63&45000&1757&0\\
 3&191&1&106&600&4313&0\\
 4&166&1&208&72000&7715&0\\
 5&62&1&73&120000&2519&0
\end{array}
\]
We describe how to verify all 730 triples by exact arithmetic.
\begin{enumerate}
\item Work modulo \(Z^8-Z^4+1\), using the Euclidean algorithm
for inverses. For every triple check \(x,y\ne0,1\), \(x\ne y\)
and \(g_j\mid n\). Accumulate \(V_j-\Psi_j\) in a dictionary
indexed by the reduced polynomial of each argument.
For example the forty-ninth triple of list \(3\) is
\((-5/2,5/2,40800)\). It subtracts \(40800\) times
\[
 [-5/2]-[5/2]+[-1]+[-7/3]-[7/3].
\]
\item For every nonzero entry \((z,c)\) and every
\(a\in\{1,5,7,11,13,17,19,23\}\), substitute \(Z^a\) for \(Z\),
obtaining \(z'\). Put \(c'=c\theta_j(\sigma_a)\), where
\(\sigma_a(Z)=Z^a\). The sign of \(h\) is positive precisely
for \(a\equiv\pm1\bmod8\), that of \(s\) precisely for
\(a\equiv1\bmod3\).
\item Accumulate \(c'[z']\) and \(c'\mathcal A[z']\) in two
separate dictionaries. Every coefficient of the first belongs
to \(2g_j\Z\), and every coefficient of the second is zero.
The script \texttt{five.py} implements these three steps.
\end{enumerate}
It follows that \(U_j/g_j\) satisfies Lemma~\ref{join:alternate}.
Also \(P_j\Psi_j/g_j\) is an integral sum of five-term relations,
since \(\Phi\) commutes with each field automorphism. Adding these
two statements proves the assertion. No primitivity or optimality
of the displayed factors is claimed.
\end{proof}

The search for the triples can be separated entirely from verification.
One can start with the arguments of \(V_j\), the cross ratios of
the marked and cusp points and the roots in Section~\ref{cusp},
and additional units outside \(2,3,5,7,11\). Close finite lists
under the six transformations and the Galois action. Each pair
\(x,y\) with \(r,t,rt\) in the list supplies a sparse relation.
One can also include a missing argument when the other four are
present. Rational elimination after identifying signed orbits
produces candidate coefficients. Only the explicit lists and the
three exact checks above enter the proof.

\subsection{A direct check of the specialized exterior boundaries}
For an independent computation of \(\partial\Delta_j\), the script
\texttt{exterior\_direct.py} starts from \(V_j\), ignoring both the
tables of five-term relations and the differential identities.
Here are the details. Write \(\iota=Z^6,\ u=-\iota s\) and
\[
 (a_0,\ldots,a_7)=(1,h,s,hs,\iota,\iota h,u,uh).
\]
The following ordered blocks give eighteen generators \(b\) of
the multiplicative subspace used in the test. In a nontrivial
quadratic block, a bracket \(\{z\}\) denotes \(z/\bar z\)
with the nonidentity conjugation of that quadratic field.
\[
\begin{array}{c|l}
 i& b\\ \hline
 0&2,\ 3,\ 5,\ 7,\ 11\\
 1&\{3+h\},\ 1+h\\
 2&\{2+s\}\\
 3&\{1+2hs\},\ \{1+hs\},\ \{5+4hs\}\\
 4&\{1+2\iota\}\\
 5&\{1+\iota h\},\ \{3+\iota h\}\\
 6&\{1+2u\},\ 2+u\\
 7&\{1+uh\},\ 5+2uh
\end{array}
\]
For each of 463 distinct arguments and complements \(z\), the
calculation produces integers \(n_b(z)\) and checks directly
\[
              \left(z^{16}/\prod_b b^{n_b(z)}\right)^{24}=1 .
\]
To find them, square the eight signed products of conjugates with
signs \(\sigma(a_i)/a_i\). Their product is \(z^{16}\) by
orthogonality. In each quadratic block, remove powers of the
displayed ratios by cancelling the prime denominators and try
exponents between \(-40\) and \(40\) on the final unit if present.
Verification of the displayed equality makes uniqueness of the
coordinates unnecessary. In rational multiplicative classes each
generator in block \(i\) transforms by the character of \(a_i\).
For the terms \(c[z]\) in row \(V_j\), form
\[
 \sum c\left(n_b(z)n_{b'}(1-z)-n_{b'}(z)n_b(1-z)\right)
\]
for pairs \(b<b'\) in the displayed order whose character product
is \(\theta_j\). All \(17,19,17,17,23,17\) entries, respectively,
are zero. All other pairs are killed by the projector itself.
This establishes the claimed zero rational boundaries without
any independence assumption on the eighteen generators.

\subsection{A separation bound for the two missing characters}
Let \(D_{\mathbf C}(z)=\Im\operatorname{Li}_2(z)+
\log|z|\arg(1-z)\) be the Bloch--Wigner function, extended by zero
on the real axis. The conversion from an interval to an equality
requires the following bound. We use ordinary absolute values on
the imaginary axis, without dividing regulator values by \(2\pi i\).

\begin{lemma}\label{reggap}
Let \(b\) be an integral sum of symbols in \(F\) of zero rational
boundary. Suppose its rational class transforms by the character
of \(s\) or \(hs\). If \(|D_{\mathbf C}(b)|<1/96\) at the chosen
embedding, the rational class of \(b\) is zero.
\end{lemma}
\begin{proof}
We separate the integrality, transfer and normalization steps.

\emph{Integrality.}
For any number field \(L\) put \(w=|\mu(L)|\), the number of roots
of unity in \(L\). In the notation of \cite[(3.2)]{BDG} the boundary
is
\[
 \widetilde\delta[y]=(1-y)\,\widetilde\wedge\,y,\qquad
 \widetilde\wedge^2 L^\times
   =(L^\times\otimes_{\Z}L^\times)/
          \langle(-x)\otimes x:x\in L^\times\rangle .
\]
After tensoring with \(\Q\) this boundary is the negative of ours.
In this quotient transposing the factors negates the product,
by polarizing the defining relations. The subgroup generated by
products with one factor in \(\mu(L)\) is killed by \(w\).
The quotient by that subgroup is exactly
\(\bigwedge^2(L^\times/\mu(L))\), since the relations reduce to
the alternating ones. This exterior square is torsion-free. Indeed
every finite set in \(L^\times/\mu(L)\) lies in the image of a
finitely generated group of units outside a finite set of places,
free modulo torsion, and exterior products commute with directed
unions. Thus \(w\) annihilates the entire torsion of the modified
square. For \(L=F\) we have \(w=24\). It follows that
\(\widetilde\delta(24b)=0\) integrally.

By \cite[Theorem~3.4(i),(iii)]{BDG} we obtain a class in
\(K_3(F)_{\rm tf}^{\rm ind}=K_3(F)_{\rm tf}\), where \({\rm tf}\)
denotes quotient by torsion and \({\rm ind}\) quotient by
decomposables. Choose an integral \(K_3(F)\) lift \(\xi\).
For each embedding \(\iota\) its regulator is
\(24i D_{\mathbf C}(\iota b)\), with a common orientation.
The construction is defined on the kernel of \(\widetilde\delta\).
Rational injectivity on the Bloch group follows from
\cite[Theorems~3.23, 3.25, Corollary~3.29 and its proof]{BDG}
and Borel's regulator theorem \cite[Theorem~2.1]{BDG}. In detail,
the ordinary and modified Bloch groups agree rationally. The
induced map to \(K_3\) has finite cokernel by
\cite[Theorem~3.4(ii)]{BDG}, and the ranks agree by the exact
sequence \cite[(3.22)]{BDG}. We use no integral surjectivity
statement for this map.

\emph{Transfer.}
Let \(K=\Q(s)\) or \(\Q(hs)\) be the quadratic field for the given
character and \(H={\rm Gal}(F/K)\). Transfer \(\xi\) on integral
\(K_3\) by restriction of scalars. Extending scalars back to \(F\)
gives \(\sum_{\sigma\in H}\sigma\xi\), since
\(F\otimes_K F\simeq\prod_{\sigma\in H}F\) and the induced functor
is a direct sum of twists. The four regulators agree because \(H\)
acts trivially on the rational class of \(b\). Thus the absolute
regulator of the transfer at the restricted embedding is
\[
                      4\cdot24\,|D_{\mathbf C}(b)|.
\]
Any torsion in the choice of lift is immaterial. This argument
uses no transfer on a presentation by dilogarithm symbols.

\emph{Regulator normalization.}
For an imaginary quadratic field \(K\), in precisely this convention,
\cite[Corollary~4.10(i)]{BDG} gives an element whose regulator
divided by \(2\pi i\) is \(-12\zeta'_K(-1)\) and whose index in
the infinite cyclic group \(K_3(K)_{\rm tf}^{\rm ind}\) equals
\(|K_2(\mathcal O_K)|\). Both indices here are one by
\cite[\S7, p.~24, first table, entries \(3,24\)]{BGK}.
Consequently the least positive absolute regulator equals
\(24\pi|\zeta'_K(-1)|\). With \(d=|\operatorname{disc}K|\), the
functional equation for
\(d^{z/2}(2\pi)^{-z}\Gamma(z)\zeta_K(z)\) at \(2\) and \(-1\)
gives
\[
 \frac{2\pi}{\sqrt d}|\zeta'_K(-1)|
     =\frac{d}{4\pi^2}\zeta_K(2),\qquad
 24\pi|\zeta'_K(-1)|=\frac{3d^{3/2}}{\pi^2}\zeta_K(2)>1 .
\]
Here \(\Gamma\) has residue \(-1\) at \(-1\).
The assumed bound forces the transferred regulator to be zero.
All embeddings of \(b\) have the same absolute regulator by its
character property. They all vanish, proving the claim by rational
injectivity.
\end{proof}

\subsection{A second comparison and completion of the proof}
We now check the rational conclusion of Proposition~\ref{join:certificate}
independently by the regulator, using only the zero boundaries and
the signed sums \(d_jP_j V_j=8d_j\Delta_j\) with the common
denominators above.
The counts in the second column below are taken before the signed sum.
The bounds concern the full integral sums.
\[
\begin{array}{c|r|r|l}
 j &\#\text{ terms}&d_j&|D_{\mathbf C}(8d_j\Delta_j)|\\ \hline
 0&79&2&<10^{-55}\\
 1&117&1&<10^{-55}\\
 2&55&1&<10^{-55}\\
 3&191&1&<10^{-55}\\
 4&166&1&<10^{-55}\\
 5&62&1&<10^{-55}
\end{array}
\]
The interval certificate \texttt{join.py} evaluates at
\(Z=\exp(i\pi/12)\) with 230-bit Arb balls. It tests reality by
exact conjugation \(Z\mapsto Z^{23}\) before evaluating on a
branch cut. For nonreal arguments it encloses each of the three
factors \(\Im\operatorname{Li}_2(z),\log|z|,\arg(1-z)\) and tests
the absolute bound on the final ball. All eight embeddings use
integer powers of \(Z\). Rational arithmetic up to this last step
uses no approximation.

For \(j=1,3,5\) complex conjugation acts trivially, so the class is
zero already by the oddness and rational injectivity of the real
regulator. For \(j=0,2,4\) apply Lemma~\ref{reggap}. In particular
the comparison resolves both imaginary quadratic directions missed
by the exterior calculation. The rational classes are now identical.
For the application either the five-term certificate alone or the
independent regulator comparison suffices. The modified Coleman
dilogarithm with \(\log_p p=0\) respects five-term relations
\cite[p.~6, immediately before Proposition~2.10]{deJeu}. It
therefore gives equality at every \(p>7\),
even if auxiliary arguments used in representing the classes
are nonunits. The localized comparison at 11 was made before this
last substitution in Section~\ref{sec:line-locus}.
This proves the second equality of Theorem~\ref{conj:coleman}.
Reducing by Lemma~\ref{lem:coleman-reduction}, then applying
\eqref{rowvalue}, proves Theorem~\ref{finiteconj} and the general
assertion of Corollary~\ref{C}. At 23 use
\(S B=B_0 S_4\) as in \eqref{eq:projectedColeman}, so that the
correction in the compressed derivative cancels in \(aK_\infty-b\).
The only primality condition throughout is \(p>7\).
\hfill\(\square\)

\section{Higher differences and exact coefficient precision}\label{sec:hier}

The factorial bound for N16 is given in \cite[Theorem A]{boundary}. We derive it here in
the normalization of \(Z_r\), allowing a scalar return after any
number of steps. We then determine the best uniform precision for
a monic difference of prescribed degree and the exact uncertainty
of each coefficient from finitely many noisy observations.
The precision statements concern all rows with the specified
coefficient bounds. An arithmetic row can have extra cancellations.

\subsection{An arbitrary scalar return}

Fix \(p>7\). In any finite rank \(d\), let \(T,f,w\) satisfy
\eqref{transfer}, with \(J=T(0)\) invertible over \(\Z_p\),
\(w(n)\in\Z_p^d\) for positive integers \(n\), and
\[
 J^h=\xi I,\qquad h\ge1,\quad \xi\in\Z_p^\times .
\]
For \(r,m\ge1\) put \(N=mp^{r-1}\), \(s=v_p(m)\), \(t=r-1+s\)
and define
\[
 d_r(m)=p^{2r}m^2 f(N)w(N),\qquad
 Z^{[h]}_r(m)=\frac{d_{r+h}(m)-\xi p^{2h}d_r(m)}{p^{3r+2h}},
 \qquad (\mathcal E_h z)_r=\xi^{-1}z_{r+h}.
\]
The operator holds \(m\) fixed. For N16 these definitions give
the original \(d_r\) and \(Z_r=Z^{[2]}_r\), by \eqref{input}.
Here \(h=1\) is also admissible if \(\chi=\eta=1\).

\begin{lemma}\label{lem:projectivereturn}
There are an invertible integral restricted matrix \(S\) with
\(S(0)=I\), and an integral restricted row \(B\), such that
\[
 S(pX)T(X)=JS(X),\qquad
 \frac{Z^{[h]}_r(m)}{m^3}= B(N)u_r,\qquad
 u_r=J^{r-1}S(m)w(m).
\]
The rows \(B=\sum_{n\ge0}B_n X^n\) obtained by varying \(f\) over
all rows permitted by \eqref{transfer} are precisely those satisfying
\[
 v_p(B_n)\ge a_n,\qquad a_n=\omega(n+2)-2 .
\]
\end{lemma}
\begin{proof}
Use \(T_{[i]}\) from Section~\ref{sec:coleman} and set
\(S=\lim_i J^{-i}T_{[i]}\). Successive differences belong to
\(p^{i+1}X\) in the integral restricted ring. Taking the limit
gives the displayed functional equation and \(S-I\in pX\).
The estimate \(\omega(b+c)\le\omega(b)+\omega(c)\) follows by
adding two minimizing indices and using the integrality of the
binomial coefficient. Consequently the bound \(\omega(n)\) on
the coefficient of degree \(n\) is preserved by products, the
limit defining \(S\), and the geometric series for its inverse.
Multiplication by either matrix preserves the row bounds
\(\omega(i+1)-1\), including \(i=0\). In particular
\(g=f S^{-1}=\sum_i g_iX^i\) runs over the same class as \(f\).

Iterating the equation for \(S\) gives \(S(N)w(N)=u_r\).
Since \(u_{r+h}=\xi u_r\) and \(pN=mp^r\), subtraction gives
\[
 B(X)=\xi\,\frac{g(p^h X)-g(X)}{pX},\qquad
 B_n=\xi(p^{h(n+1)}-1)g_{n+1}/p .
\]
The factor multiplying \(g_{n+1}/p\) is a unit. Thus one can
prescribe all \(B_n\) within their bounds, set \(g_0=0\), and
take \(f=g S\). These series are restricted since \(\omega(n)\)
tends to infinity. Only the transfer was interpolated. No analytic
dependence of \(w(m)\) on the integer \(m\) was required.
\end{proof}

\subsection{The optimal uniform exponent for a monic difference}

Put
\[
 Q_k(Y)=\prod_{j=0}^{k-1}(Y-p^{hj}),\qquad Q_0=1.
\]
For a column \(u\) let \(v_p(u)\) denote the minimum entry
valuation, with \(v_p(0)=+\infty\).

\begin{theorem}\label{thm:hier}
For every \(k\ge0\),
\begin{equation}\label{eq:hierarchy}
 v_p\big((Q_k(\mathcal E_h) Z^{[h]})_r(m)\big)
 \ \ge\ 3s+v_p(w(m))+kt+h\binom{k}{2}+\omega(k+2)-2 .
\end{equation}
Fix \(T,w,r,m\) with \(w(m)\ne0\). Among all monic polynomials
of degree \(k\) over \(\Q_p\), \(Q_k\) maximizes the minimum
valuation over the admissible rows \(f\), and the maximum is the
right hand side of \eqref{eq:hierarchy}.
\end{theorem}
\begin{proof}
For a nonzero polynomial \(Q\) the exact minimum is
\[
 3s+v_p(w(m))+
 \min_{n\ge0}\big\{a_n+nt+v_p(Q(p^{hn}))\big\}.
\]
Indeed \(u_{r+h}=\xi u_r\) cancels the operator twist, so the
individual terms are \(m^3B_n N^n Q(p^{hn})u_r\).
The minimum exists since \(a_n\to\infty\) and the polynomial
values are bounded. Invertibility gives \(v_p(u_r)=v_p(w(m))\).
One row monomial supported on a coordinate attaining that minimum
gives equality by Lemma~\ref{lem:projectivereturn}.
For \(Q_k\), the first \(k\) terms vanish and all later polynomial
values have valuation \(h\binom{k}{2}\). The weights \(a_n+nt\)
are nondecreasing.

For any monic \(Q\) of degree \(k\), Lagrange interpolation of
its leading coefficient gives
\[
 1=\sum_{i=0}^k\frac{Q(p^{hi})}
                {\prod_{0\le j\le k,\ j\ne i}(p^{hi}-p^{hj})}.
\]
The denominator at \(i\) has valuation
\(h(\binom{i}{2}+i(k-i))\le h\binom{k}{2}\).
At least one summand has valuation at most zero. Its index gives
the required upper bound on the minimum.
\end{proof}

For \(h=2\) the bound without the column valuation is
\[
 k(r-1)+k(k-1)+(k+3)s+\omega(k+2)-2 .
\]
To compare directly with \cite[Theorem A]{boundary}, let \(E\)
advance the height by one. Then
\[
 \left[\prod_{j=0}^{k}(E^2-p^{4+2j})d\right]_r(m)
 =p^{3r+4+6k}\big[Q_k(\mathcal E_2)Z\big]_r(m).
\]
The first factor gives \(p^{3r+4}Z_r\), and moving each further
factor through this power contributes \(p^6\) and divides the
root by \(p^6\). Thus the displayed exponent for N16 is already
known. For \(0\le k\le p-3\) one has \(\omega(k+2)-2=k\),
by \(v_p(n!)\le(n-1)/(p-1)\) and evaluation at \(n=k+2\).
In particular
\begin{align*}
 Z_r(m)&\in m^3\Z_p,\qquad
 Z_{r+2}(m)-Z_r(m)\in p^r m^4\Z_p,\\
 Z_{r+4}(m)-(1+p^2)Z_{r+2}(m)+p^2Z_r(m)
    &\in p^{2r+2}m^5\Z_p .
\end{align*}
The last exponent gains a digit over $2r+1$, as in \cite{boundary}.

\subsection{Exact ambiguity from a finite number of levels}

On a fixed progression the quantities
\(\xi^{-i} Z^{[h]}_{r+hi}(m)/m^3\) sample the single scalar series
\(B(X)u_r\) at \(X=p^{hi}N\). We treat the more general block
problem of Theorem~\ref{A}. This will also give a sharper
recovery procedure for the original row \(f\).

Return to the complete discrete valuation ring \(\mathcal O\) of
Theorem~\ref{A}. Let \(L\ge1\), \(0\le s_0<\cdots<s_{L-1}\),
\(S_i=\sum_{\ell<i}s_\ell\), and let \(b_j\) be nonnegative,
nondecreasing integers tending to infinity. Take arbitrary
\(D_{ij}\in{\rm GL}_d(\mathcal O)\) for \(0\le i<L,\ j\ge0\).
The unknown columns \(c_j\in\pi^{b_j}\mathcal O^d\) are observed
through the \(L\) columns
\[
 y_i=\sum_{j\ge0}\pi^{s_i j}D_{ij}c_j\pmod{\pi^P},
 \qquad P\ge1.
\]
By ambiguity in \(c_j\) we mean the set of all changes to that
column preserving the observations, with all other columns free
to change within their bounds.

\begin{theorem}[Exact coefficient precision]\label{thm:exactprecision}
Let \(K\) count the indices \(0\le i<L\) for which \(b_i+S_i<P\).
The ambiguity in \(c_j\) is exactly \(\pi^{e_j}\mathcal O^d\), where
\[
 e_j=
 \begin{cases}
 \min\{P-S_{K-1}+S_{K-1-j},\ b_K+S_{K-j}\},&j<K,\\
 b_j,&j\ge K .
 \end{cases}
\]
In particular one may discard all levels of index at least \(K\)
and interpolate in degrees below \(K\). The formula gives each
projection of the ambiguity separately. It does not require that
changes in different coefficients can be prescribed simultaneously.
\end{theorem}
\begin{proof}
It suffices to work with data zero modulo \(\pi^P\). If \(K=0\)
all columns are invisible and the result holds. Suppose \(K>0\)
and let \(A\) be the square matrix on the first \(K\) levels
and degrees. By the reversed pairing in Theorem~\ref{A},
\[
 v(\det A)=d\sum_{i<K}(K-1-i)s_i .
\]
For a degree \(n\ge K\) let \(V_n\) denote its block column on
these levels. Write \([\,\cdot\,]_j\) for output block \(j\).
We use Cramer's rule to prove the two identities
\begin{align}
 [A^{-1}V_n]_j
   &\in \pi^{S_{K-j}+(n-K)s_0}{\rm GL}_d(\mathcal O),\label{eq:blocktail}\\
 [A^{-1}\mathcal O^{Kd}]_j
   &=\pi^{-S_{K-1}+S_{K-1-j}}\mathcal O^d .\label{eq:blocknoise}
\end{align}
For \eqref{eq:blocktail}, replacing one column of degree \(j\)
by one of degree \(n\) increases the minimum pairing cost by
\(\sum_{i=1}^{K-1-j}s_i+(n-K+1)s_0\). Replacing the whole block
increases it by \(d\) times this amount, and the determinant
attains that cost. Indeed the new degrees are distinct at the
block level and each reversed block is invertible after removing
its power of \(\pi\). Dividing the replaced determinant by
\(\det A\) gives, up to sign, the determinant of \([A^{-1}V_n]_j\),
as is seen by multiplying the replaced matrix by \(A^{-1}\).
Together with the entrywise bound this proves the first assertion.

For noise, replace one degree-\(j\) column by an integral column.
The minimum cost treats the new column as degree zero and assigns
it to the last level. In the reversed list the resulting cost
change is \(-\sum_{i=K-1-j}^{K-2}s_i\). This bounds all entries.
For attainment, replace the full degree-\(j\) block by a block
equal to \(I\) at the last level and zero elsewhere. Expansion
there deletes that level and degree \(j\), leaving a square
matrix with distinct block degrees. Its determinant attains the
reversed cost, giving the entrywise exponent times \(d\) for the
determinant quotient. Hence even noise supported on the last
of these \(K\) levels gives the entire image in \eqref{eq:blocknoise}.

Choose any tail \(c_n\) for \(n\ge K\) within its bounds and any
\(e\in\pi^P\mathcal O^{Kd}\). The first \(K\) columns are forced by
\[
 (c_0^t,\ldots,c_{K-1}^t)^t
       =A^{-1}e-\sum_{n\ge K}A^{-1}V_n c_n .
\]
These columns obey their bounds since \(P-S_{K-1}>b_{K-1}\)
and \(b_K\ge b_j\) for \(j<K\). The noise and degree \(K\)
alone realize the two full lattices in the minimum, by
\eqref{eq:blocktail} and \eqref{eq:blocknoise}.

Finally, if \(K<L\), these choices automatically give zero
modulo \(\pi^P\) at every later level \(i\). Indeed
\(S_{K-1}-S_{K-1-j}\le js_i\) and
\(S_{K-j}+js_i\ge S_K\), so the interpolated noise contributes
at valuation at least \(P\) and the interpolated tail at least
\(b_K+S_K\ge P\). The original tail satisfies the latter bound
as well. This proves both necessity and attainment.
\end{proof}

\begin{corollary}\label{cor:weightedsmith}
The image lattice of the untruncated observation map into
\(\mathcal O^{Ld}\) has Smith exponents \(b_i+S_i\), each
repeated \(d\) times, for \(0\le i<L\).
\end{corollary}
\begin{proof}
Modulo \(\pi^P\) the first \(K\) levels determine the others
by the last paragraph of the proof. The image there is generated
by the first \(K\) weighted block columns alone, since any
permitted tail is cancelled by a permitted choice of these columns.
Their lattice contains \(\pi^P\mathcal O^{Kd}\) by
\eqref{eq:blocknoise}. Its determinant has valuation
\(d\sum_{i<K}(b_i+S_i)\) by the reversed pairing. Thus the
length of the image modulo \(\pi^P\) is
\(d\sum_{i<L}\max(P-b_i-S_i,0)\), also valid for \(K=0\).
Successive differences in \(P\) count the exponents below each
precision and prove the assertion.
\end{proof}

For the progression above take \(d=1\), \(s_i=t+hi\) and
\(b_j=a_j+v_p(w(m))\) when \(w(m)\ne0\). The scalar coefficient
lattices are attained independently by Lemma~\ref{lem:projectivereturn}.
Thus \(S_j=jt+h\binom{j}{2}\) gives the exact precision on each
projected coefficient from any number of equally spaced heights.

For a different application, take the original observations
\eqref{input} when six unit multipliers give a basis modulo \(p\).
Use the three levels \(s_i=i\), \(0\le i\le2\), and \(P=6\).
By \eqref{transfer}, \(b_j=\omega(j+1)-1\) is admissible.
Here \(K=3\), \(b_3=3\), and the constant is recovered to
\(\min(6,3+S_3)=6\) digits. The raw numerator needs at most
\(6+2+2\cdot2=12\) digits. This improves the sufficient sampling
budget following Corollary~\ref{recovery} by using the factorial
bound and the coefficient-specific loss together.

\section{Two families at the marked values}\label{sec:intro}
We now recover the mixed quantities from the two systems. We return to $m=1$ in $d_r,Z_r$ unless
a length is explicitly indicated. All primes are greater than seven.
Here $J$ denotes a two by two matrix, $v$ a fixed two-vector, and $h$
a lag. We write $(a)_n=\prod_{j=0}^{n-1}(a+j)$, with empty product one.

We use \emph{Family 10} for the following ordered pair with denominator ten. For $a=a_-,a_+$ in that order, put
\[
 (a_-,A_-)=(1/10,13),\quad (a_+,A_+)=(3/10,21),\quad z_0=1/243,
 \;c_a(n)=\frac{(1/2)_n(a)_n(1-a)_n}{(n!)^3}.
\]
Define $S_a(N)=\sum_{0\le n<N}(A_a+220n)c_a(n)z_0^n$ and
\[
 V(N)=\binom{S_-(N)}{S_+(N)},\quad v=V(1)=\binom{13}{21}.
\]
The subscripts $a_\pm$ are abbreviated to $\pm$.
Use $\varphi=(1+\sqrt5)/2$. Denote the real limits of $V(N)$ and
$W(N)$ by $V_\infty$ and $W_\infty$, respectively.
Put $a_0=2\sqrt5\sin(\pi/5)$, $b_0=2\sqrt5\sin(2\pi/5)=\varphi a_0$ and
\[
 \mathcal P=\begin{pmatrix}a_0&b_0\\-b_0&a_0\end{pmatrix}.
\]
By the two real evaluations of \cite{periods} and the N16 evaluation of \cite{Iplus},
\begin{equation}\label{eq:real}
 V_\infty=\frac{9\sqrt3}{\pi}\binom{a_0}{b_0},\quad
 \frac{230}{567}\mathcal P V_\infty=\binom{W_\infty}{0},\qquad
 W_\infty=\frac{5750\sqrt3}{63\pi}.
\end{equation}
Indeed $a_0^2+b_0^2=25$. The second coordinate vanishes exactly. For truncations at prime powers we will see that it has a prescribed finite valuation. Equation \eqref{eq:real} compares these specific values. A family of isogenies or a transformation in a variable would require further evidence.

\subsection{Arithmetic inputs}

Let $p>7$ be prime, set $v_p(p)=1$, and take the minimum of the coordinate valuations for vectors. Put
\[
 \chi=\leg{-3},\ \delta=\leg5,\ \tau=\leg2,\qquad
 J=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad
 \rho=(-1)^{\lfloor p/30\rfloor}J^{(1-\delta)/2},\ \rho^2=\delta I .
\]
When a different size of matrix is used locally, its definition will be specified. Define $\pi_p$ and $\eps_a$ by $(\rho x)_a=\eps_a x_{\pi_p(a)}$.

\begin{theorem}[Hypergeometric endpoint]\label{thm:factor}
For each row $a$, writing $b=\pi_p(a)$, there is a series $f_a(X)\in\Z_p[[X]]$ converging on a disk of radius greater than one such that, for every integer $N\ge1$,
\begin{align}
 S_a(pN)-p\eps_a S_b(N)&=p^3N^3c_b(N)z_0^N f_a(N),\label{eq:factor}\\
 v_p([X^k]f_a)&\ge\left\lceil\frac{p-2}{p-1}(k+3)\right\rceil-3\qquad(k\ge0).\label{eq:fbnd}
\end{align}
\end{theorem}
\begin{proof}
This is the full-length signed endpoint theorem of \cite{signed},
with the order of the two parameters as displayed above.
\end{proof}
\begin{theorem}[Trinomial endpoint]\label{thm:n16}
For $m,r\ge1$ write $d_r(m)=W(mp^r)-p\chi W(mp^{r-1})$. Then
\[
 d_r(m)\in p^{2r}\Z_p,\qquad d_{r+2}(m)-p^4d_r(m)\in p^{3r+4}\Z_p .
\]
\end{theorem}
\begin{proof}
This follows from \eqref{input} and Proposition~\ref{heightid}.
For the original nine-moment argument see Appendix~\ref{app:n}.
\end{proof}
Write $V_i=V(p^i)$, $W_i=W(p^i)$, $d_i=d_i(1)$ and
\begin{equation}\label{eq:base}
 E_i=\frac{V_i-p\rho V_{i-1}}{p^{3i}}\in\Z_p^2,\qquad
 D_i=\frac{d_i}{p^{2i}}\in\Z_p,\qquad
 Z_i=\frac{d_{i+2}-p^4d_i}{p^{3i+4}}\quad(i\ge1).
\end{equation}
The first two integrality statements are the \emph{base congruences}. They imply $V_i\in p^i\Z_p^2$, $W_i\in p^i\Z_p$. Theorem~\ref{thm:n16} gives the additional conclusion $Z_i\in\Z_p$.
\subsection{What can be read from a mixed difference?}

With $r\ge1$ and $h\ge0$ form the column
\[
 C_{r,h}=W_r V_{r+h-1}-\chi W_{r-1}\rho^{-1}V_{r+h}.
\]
Theorem~\ref{thm:lag} proves, using only the two base congruences, that for $0\le k\le 2h$
\begin{equation}\label{eq:equiv}
 C_{r+2,h}-\delta p^6 C_{r,h}\in p^{4r+h+5+k}\Z_p^2
 \ \Longleftrightarrow\
 d_{r+2}-p^4d_r\in p^{3r+4+k}\Z_p .
\end{equation}
Thus a divisibility test on a scalar is equivalent to one on a pair of mixed sums. For $h>0$ the same calculation recovers $Z_r$ to $2h$ digits. A determinant can improve this to $2h+r+2$ digits under a unit condition. Theorem~\ref{thm:lengths} takes a different approach, varying the length of Family 10 at fixed height. It uses \eqref{eq:fbnd} and a primitivity calculation for two rational columns. It works even when the determinant vanishes modulo $p$.
\section{Mixed supercongruences and recovery by height}\label{sec:mixed}

\paragraph{Normalization and prior scalar laws.}
For the factorial blocks of Pineda Montoya
\cite[(1.1), Theorem A and Proposition 5.1]{PMblocks}, write
$I_{a,m}$ for the weighted sum on $[mp^a,(m+1)p^a)$ and
let $g_m\omega^m$ denote the underlying factorial term at $m$
in that reference, normalized to one at zero, and put
$B_a(m)=I_{a,m}/(p^a g_m\omega^m)$. Write $\chi_\beta$ for the
character attached there to the chosen base $\beta$.
For the three bases $1,4096,81$ of Theorem A, setting $a=i-1$
and $m=0$ gives the equivalence
\[
 B_i(0)-\chi_\beta B_{i-1}(0)\in p^{2i}\Z_p
 \quad\Longleftrightarrow\quad
 I_{i,0}-p\chi_\beta I_{i-1,0}\in p^{3i}\Z_p .
\]
This is the same exponent conversion as for $y_i$ below.
The stronger normalized $p^{3i}$ in Theorem E(1) at base 81
corresponds to $p^{4i}$ before division. Theorem 9.1 of
\cite{PMblocks} characterizes this gain by vanishing of a scalar
boundary value under its eigenrow hypotheses. Here the two
parameters have denominator ten and the signed action can exchange
the rows. The comparison with the trinomial sequence uses a second
input of precision $p^{2i}$ before division, from \cite{lev6}.
Neither the exponent conversion nor scalar block transfer is
claimed as new.

Return to the $2\times2$ matrices $J,\rho$ of Section~\ref{sec:intro}. Write $x_i=W_i/p^i$ and $y_i=V_i/p^i$. Under the base congruences alone,
\begin{equation}\label{eq:xy}
 x_i=\chi x_{i-1}+p^iD_i,\qquad
 y_i=\rho y_{i-1}+p^{2i}E_i,\qquad
 x_i\equiv39\chi^i\bmod p,\quad y_i\equiv\rho^i v\bmod p^2 .
\end{equation}
In particular $y_i$ is primitive, meaning that at least one entry is a unit. The scalar $x_i$ can fail to be a unit at $13$.

\subsection{The golden ratio and the signed action}

\begin{proposition}\label{prop:gold}
In an unramified extension containing the entries of $\mathcal P$, with arithmetic Frobenius $\sigma_p$,
\[
 \mathcal P\rho=\chi\sigma_p(\mathcal P),\qquad
 v_p\big(S_+(p^i)-\varphi S_-(p^i)\big)=i\qquad(i\ge0).
\]
\end{proposition}
\begin{proof}
Put $\zeta=e^{\pi i/5}$ and $u_*=\sqrt3(\zeta-\zeta^{-1},\zeta^2-\zeta^{-2})\tr$. The substitution $\zeta\mapsto\zeta^3$ acts on the differences by $J$. Taking the sign of $\sqrt3$ into account gives $\sigma_p u_*=\rho u_*$ as follows. If $3^j\equiv p\bmod10$, the action is
$(\frac3p)J^j$. For residues $1,7,11,13,17,19,23,29$ modulo $60$
its exponents after absorbing $-I=J^2$ are respectively
$0,1,0,1,1,0,1,0$. Adding $30$ reverses both signs. Now $(a_0,b_0)\tr=\sqrt5\,u_*/\sqrt{-3}$ with compatible signs. Thus Frobenius acts on this column by $\delta\chi\rho=\chi\rho^{-1}$. On passing to the two rows of $\mathcal P$ this gives the first identity. For the second observe
\[
 \mathcal P v=a_0\binom{\varphi^8}{-\varphi^{-7}},\qquad
 \mathcal P y_i\equiv\rho^i\mathcal P v\pmod{p^2}.
\]
Indeed $\mathcal P=a_0 I+b_0J$ commutes with $\rho$. The entries on the right are units since $\varphi$ is a unit and $a_0^2 b_0^2=125$. Take the second coordinate and multiply by $p^i/a_0$.
\end{proof}

The exact order $i$ describes how the real relation in \eqref{eq:real} changes on passing to the two finite sums.

\subsection{Changing the height of Family 10}

Put $j=r+h$ and normalize the second difference by
\[
 \widehat A_{r,h}=\frac{C_{r+2,h}-\delta p^6 C_{r,h}}{p^{4r+h+5}},
 \qquad C_r=C_{r,0},\quad\widehat A_r=\widehat A_{r,0}.
\]
\begin{theorem}[Recovery by height]\label{thm:lag}
Assume the two base congruences in \eqref{eq:base}. For every $r\ge1$ and $h\ge0$ one has the identity
\begin{equation}\label{eq:lag}
 \widehat A_{r,h}= Z_r y_{j+1}
  +p^{2h}\left(x_r\rho E_j+p^{r+2}D_r E_{j+1}
                      -p^2\chi x_{r+1}\rho^{-1} E_{j+2}\right).
\end{equation}
It implies \eqref{eq:equiv} without any integrality assumption on $Z_r$. For $h\ge1$ put $\ell=(-8,5)\rho^{-(j+1)}$. If $Z_r$ is integral, then
\[
 Z_r\equiv \frac{\ell\widehat A_{r,h}}{\ell y_{j+1}}
       \equiv \frac{\ell\widehat A_{r,h}}{\ell\rho^{r+2}y_{h-1}}\pmod{p^{2h}} .
\]
Moreover $v_p(\widehat A_{r,h}-Z_r y_{j+1})=2h$ if and only if $39E_j\not\equiv 0\bmod p$.
\end{theorem}
\begin{proof}
Substituting the definition of $E_j$ gives
\[
 C_{r,h}=d_r V_{j-1}-\chi W_{r-1}p^{3j}\rho^{-1}E_j.
\]
Use the analogous expansion two steps later and substitute
\[
 d_{r+2}=p^4d_r+p^{3r+4}Z_r,\qquad
 V_{j+1}-\delta p^2 V_{j-1}=p^{3j+1}\rho E_j+p^{3j+3}E_{j+1}.
\]
After division by $p^{4r+h+5}$ the coefficient of $\rho E_j$ is
$p^{2h}(p^rD_r+\chi x_{r-1})=p^{2h}x_r$. This proves \eqref{eq:lag}.
The bracket is integral and its reduction is $39\chi^r\rho E_j$. Since $y_{j+1}$ is primitive, the left side belongs to $p^k\Z_p^2$ precisely when $Z_r\in p^k\Z_p$ for the indicated range of $k$. Finally $(-8,5)v=1$ and \eqref{eq:xy} implies $y_{j+1}\equiv\rho^{r+2}y_{h-1}\bmod p^{2h}$.
\end{proof}

The row $\varphi^{-8}(1,\varphi)\rho^{-(j+1)}$ works as well in the unramified algebra containing $\varphi$. This version uses the first row of the very matrix that occurs in \eqref{eq:real}. Both formulas measure precision from mixed data. Computing that data from scratch still involves $W_{r+2}$.

\subsection{A determinant and its first error term}

\begin{lemma}\label{lem:parity}
For every $j\ge1$, Theorem~\ref{thm:factor} implies
\[
 E_{j+2}\equiv E_j\pmod{p^j}.
\]
In addition $E_{j+1}\equiv L_j E_j\bmod p$ with
\[
 L_j=\begin{cases}
 I &\delta=1,\\
 \diag(3/7,7/3) &\delta=-1,\ j\ \text{odd},\\
 \diag(7/3,3/7) &\delta=-1,\ j\ \text{even}.
 \end{cases}
\]
\end{lemma}
\begin{proof}
For $u\ge1$, remove the factors divisible by $p$ in the three rising factorials defining $c_a(p^u)$, and likewise in the denominator. The remaining factors for each parameter run once through all units modulo $p^u$. The divisible factors, after cancelling powers of $p$, have the parameter triple of $\pi_p(a)$, as detailed in Section~\ref{sec:lengths}. Hence
\[
 c_a(p^u)/c_{\pi_p(a)}(p^{u-1})\in1+p^u\Z_p.
\]
All these coefficients are units since $c_-(1)=9/200$ and $c_+(1)=21/200$. In row $a$, $E_j$ is the product of $c_b(p^{j-1})$, $z_0^{p^{j-1}}$ and $f_a(p^{j-1})$ for $b=\pi_p(a)$. Applying the coefficient comparison twice changes the first factor by a multiple of $p^j$. The second has the same property by Euler's theorem, and the third by \eqref{eq:fbnd}, since all positive-degree coefficients lie in $p\Z_p$. This proves the first assertion. Reducing the three factors modulo $p$ gives $c_{\pi_p^j(a)}(1)z_0 f_a(0)$ and hence the indicated $L_j$.
\end{proof}

\begin{proposition}\label{prop:det}
Let $F=\rho E_j$ and write $[u,w]=\det(u,w)$. Under the base congruences and Theorem~\ref{thm:factor},
\begin{equation}\label{eq:det}
 [F,\widehat A_{r,h}]-Z_r[F,y_{j+1}]\in p^{2h+r+2}\Z_p .
\end{equation}
For $h\ge1$ the quotient by this power of $p$ reduces to $D_r[F,E_{j+1}]$ modulo $p$. If $[F,y_{j+1}]$ is a unit we can therefore recover $Z_r$ to $2h+r+2$ digits by division.
\end{proposition}
\begin{proof}
Taking the determinant in \eqref{eq:lag} kills the first error term. The difference on the left of \eqref{eq:det} becomes
\[
 p^{2h+r+2}D_r[F,E_{j+1}]
 -p^{2h+2}\chi x_{r+1}[F,\rho^{-1}(E_{j+2}-E_j)] .
\]
Here $[F,\rho^{-1} E_j]=0$ because $\rho^{-1}=\delta\rho$. The last term has valuation at least $2h+2+j$ by Lemma~\ref{lem:parity}, which gives both claims.
\end{proof}

\subsection{Separation at a common height}

For $i\ge0$ put
\[
 G_i=p^{-1}\rho^{-1}V_{i+1},\qquad
 Y_i=\frac{W_{i+2}-p^4W_i}{p^2(1-p^2)},\qquad
 \widehat B_r=\frac{Y_r G_{r-1}-\chi Y_{r-1}\rho^{-1}G_r}{p^{4r+1}} .
\]
The following residue formulas assume $Z_r$ integral, as in Theorem~\ref{thm:n16}.
\begin{proposition}\label{prop:residues}
For $r\ge1$ the following reductions hold modulo $p$.
\begin{align*}
 C_r/p^{3r-1}&\equiv D_r\rho^{r-1}v,\\
 \widehat A_r&\equiv Z_r\rho^{r+1}v+39\chi^r\rho E_r,\\
 \widehat B_r&\equiv Z_r\rho^{r-1}v-39\delta\chi^r E_{r+1}.
\end{align*}
Under Theorem~\ref{thm:factor} the last two columns determine $Z_r$ and $E_r$ modulo $p$ whenever $\rho\ne-I$ and $p\ne13$. At $p=13$ they determine $Z_r$ directly.
\end{proposition}
\begin{proof}
The first two lines follow from the expansion of $C_{r,h}$ and \eqref{eq:lag} at $h=0$. For the last line use
\[
 Y_r-p\chi Y_{r-1}=p^{3r+2}Z_r/(1-p^2),\qquad
 G_r-p\rho G_{r-1}=p^{3r+2}\rho^{-1}E_{r+1}
\]
and $Y_{r-1}/p^{r-1}\equiv39\chi^{r+1}\bmod p$. Subtracting $\delta\widehat B_r$ from $\widehat A_r$ leaves
\[
 39\chi^r(\rho+L_r)E_r\bmod p.
\]
For $\rho=I$ the matrix is $2I$. For $\rho=\pm J$ its determinant is $2$. After solving for $E_r$ at $p\ne13$, one recovers $Z_r$ from the primitive column $\rho^{r+1}v$. At $13$ its coefficient is already isolated. For $\rho=-I$ the two observations coincide and are invariant under
\[
 E_r\longmapsto E_r+t v,\qquad
 Z_r\longmapsto Z_r+39\chi^r(-1)^{r+1}t .
\]
This ambiguity concerns the two residue equations in isolation.
\end{proof}

Proposition~\ref{heightid} gives $Z_{r+2}\equiv Z_r\bmod p$, allowing one more projection. When $\delta=-1$, Lemma~\ref{lem:parity} and the second line of Proposition~\ref{prop:residues} give
\[
 \tfrac12(\widehat A_r-\widehat A_{r+2})\equiv Z_r\rho^{r+1}v\pmod p .
\]
The next construction works for either sign of $\delta$ and avoids the two-step assumption on $Z_r$.
\section{Recovery from two or three lengths at the same height}\label{sec:lengths}

\paragraph{Which length varies.}
The scalar normalization has a close precedent in
\cite[Theorem G and Corollary 11.1]{PMblocks}. Denote that
paper's base-648 sum by $L(N)$, with weight $7k+1$,
$g_N=(4N)!/(N!)^4$ and $\eta=(-1)^{(p-1)/2}$. Its definition
of $e_p(N)$ reads, after rearrangement,
\[
 L(pN)-p\eta L(N)=p^3N^3 g_N(1/648)^N\,648e_p(N).
\]
Thus the scalar counterpart of $f_a(N)$ in \eqref{eq:factor}
is $648e_p(N)$, including the factor 648. The quartic
factorial kernel has Gauss-square parameter $1/4$ and argument
$256/648$, whereas our rows use $1/10,3/10$ at $1/243$.
A scalar residue independent of the multiplier modulo $p$ alone
does not give the coefficient estimates in \eqref{eq:fbnd}.
For $N=np^r$ the length $np^r$ combines offsets $0$ through
$n-1$ of a block of size $p^r$. In contrast, the two cutoffs in
Z.-H. Sun \cite[Theorem 1 and Corollary 1]{SunCuts} have lengths
$(p^r+1)/2$ and $p^r$ for a single quartic kernel at
$256/48^2=1/9$. Our operators below cancel the first one or
two Taylor terms of a signed boundary while keeping the N16
lengths fixed. The primitive column left after cancellation
is what allows recovery of a separate error.

Fix a prime $p>7$ and an integer $r\geq1$. Keep the trinomial sums $W_i$ fixed and vary
only the length of the hypergeometric sums. We use the analytic
factorization \eqref{eq:factor} and $W_i\in p^i\Z_p$. No periodicity
assumption on $Z_r$ or $E_r$ enters the argument. For $n\geq1$ write
\[
 V_i(n)=V(np^i),\quad
 E_i(n)=\frac{V_i(n)-p\rho V_{i-1}(n)}{p^{3i}},\quad
 G_i(n)=p^{-1}\rho^{-1}V_{i+1}(n).
\]
Here $i\geq1$ for $E_i(n)$ and $i\geq0$ otherwise. Put
\begin{align*}
 \Xi_r(n)&=Y_r G_{r-1}(n)-\chi Y_{r-1}\rho^{-1}G_r(n),\\
 \mathcal B_r(n)&=p^{-4r-1}\Xi_r(n),&
 H_r(n)&=p^{-r}\rho^{-1}V_r(n).
\end{align*}
Thus $\mathcal B_r(1)$ retains all the digits of the quotient
whose first residue is $\widehat B_r$ when the quotient is integral.

Let $\pi_p$ be the permutation of the two parameters obtained by
ignoring the signs in $\rho$. At the fixed height $r$ define
\begin{equation}\label{eq:length-q}
 Q_n=\operatorname{diag}_{a}\left(
 n^3 z_0^{(n-1)p^r}
 \frac{c_{\pi_p(a)}(np^r)}{c_{\pi_p(a)}(p^r)}\right).
\end{equation}
These matrices are integral, as proved below, and $Q_1=I$.
For any column-valued function $L$ of $n$, put
\begin{align*}
 \mathcal D_1 L&=L(2)-Q_2 L(1),\\
 \mathcal D_2 L&=Q_2Q_3L(1)-2Q_3L(2)+Q_2L(3).
\end{align*}

\begin{theorem}\label{thm:lengths}
For $d=1,2$ the vector $\mathcal D_d H_r$ is primitive over $\Z_p$ and
\begin{equation}\label{eq:lengths}
 (1-p^2)\mathcal D_d\mathcal B_r-Z_r\mathcal D_d H_r
    \in p^{d(r+1)}\Z_p^2.
\end{equation}
In particular, when $Z_r$ is integral, division in any unit coordinate
recovers $Z_r$ modulo $p^{r+1}$ from two lengths and modulo $p^{2r+2}$
from three. Even without assuming its integrality, for $0\leq k\leq d(r+1)$
we have
\[
 \mathcal D_d\Xi_r\in p^{4r+1+k}\Z_p^2
 \quad\Longleftrightarrow\quad
 d_{r+2}-p^4d_r\in p^{3r+4+k}\Z_p.
\]
\end{theorem}

\begin{proof}
We first record the coefficient reduction. Each $c_a(m)$ is integral
since $(\alpha)_m/m!=(-1)^m\binom{-\alpha}{m}$ for the three parameters.
In a block of $p$ consecutive factors of $(\alpha)_{pm}$,
let $j_\alpha\in\{0,\ldots,p-1\}$ satisfy
$\alpha+j_\alpha\equiv0\pmod p$. The factors divisible by $p$,
after division by $p$, give the rising factorial with parameter
$(\alpha+j_\alpha)/p$. For $\alpha=1/2$ this parameter stays $1/2$.
For the pair $a,1-a$ the numerators modulo ten are multiplied by
$p^{-1}$ and represented in $\{1,3,7,9\}$. This preserves the pair
for $p\equiv\pm1\pmod5$ and interchanges the pairs otherwise.
The transformed triple therefore belongs to $\pi_p(a)$.
The remaining numerator factors for each parameter run once through
$\mathbb F_p^\times$ in each block, just as in the denominator.
Consequently
\[
 c_a(pm)=u_a(m)c_{\pi_p(a)}(m),\qquad u_a(m)\in1+p\Z_p.
\]
Since $c_{1/10}(1)=9/200$ and $c_{3/10}(1)=21/200$, both
$c_a(p^r)$ are units. This proves the integrality in \eqref{eq:length-q}
without dividing by $c_a(2p^r)$ or $c_a(3p^r)$.

For the cancellation use
\[
 Y_r-p\chi Y_{r-1}=\frac{p^{3r+2}Z_r}{1-p^2},\qquad
 G_r(n)-p\rho G_{r-1}(n)=p^{3r+2}\rho^{-1}E_{r+1}(n).
\]
Substitution and $\rho^{-2}=\delta I$ give the exact identity
\begin{equation}\label{eq:length-exact}
 \mathcal B_r(n)=\frac{Z_r}{1-p^2}H_r(n)
    -\delta\chi\frac{Y_{r-1}}{p^{r-1}} E_{r+1}(n).
\end{equation}
The scalar multiplying $E_{r+1}(n)$ is integral by the definition
of $Y_{r-1}$. In row $a$, \eqref{eq:factor} says that
\[
 E_{r+1,a}(n)=(Q_n)_{aa}\,c_{\pi_p(a)}(p^r)z_0^{p^r} f_a(np^r).
\]
Thus $\mathcal D_1$ leaves the first difference of $f_a$ at
$p^r,2p^r$ times an integral factor. The operator $\mathcal D_2$
leaves its second difference at $p^r,2p^r,3p^r$ with the common
factor $(Q_2Q_3)_{aa}c_{\pi_p(a)}(p^r)z_0^{p^r}$.
The coefficient bound in \eqref{eq:fbnd} gives
$v_p([X^j]f_a)\geq d$ for all $j\geq d$ and $d=1,2$.
The difference of order $d$ kills all degrees below $d$, while
every term of degree $j\geq d$ contributes a multiple of
$p^{rj+d}$. This proves \eqref{eq:lengths}.

Finally, $H_r(n)\equiv\rho^{r-1}V(n)\pmod p$ follows by iteration
of the hypergeometric congruence. Put
\[
 q_n=\operatorname{diag}_{a}\left(n^3 z_0^{n-1}c_a(n)/c_a(1)\right).
\]
Conjugation by a signed permutation acts on diagonal entries by
the underlying permutation. The coefficient reduction and Fermat's
theorem therefore give
$\rho^{1-r}Q_n\rho^{r-1}\equiv q_n\pmod p$, since
$\pi_p^{r+1}=\pi_p^{r-1}$. Direct substitution yields
\[
 q_2=\frac{\operatorname{diag}(209,221)}{16200},\qquad
 q_3=\frac{\operatorname{diag}(42427,45747)}{419904000}.
\]
Using the first three partial sums we obtain, modulo $p$,
\begin{align*}
 \rho^{1-r}\mathcal D_1 H_r
 &\equiv V(2)-q_2v
   =\frac{1}{8100}\begin{pmatrix}104291\\168623\end{pmatrix},\\
 \rho^{1-r}\mathcal D_2 H_r
 &\equiv q_2q_3v-2q_3V(2)+q_2 V(3)
   =\frac{1}{2125764000000}\begin{pmatrix}352144821259\\602312926397\end{pmatrix}.
\end{align*}
The two numerator pairs have greatest common divisors $1$ and $7$,
respectively. The denominators have prime factors only in $\{2,3,5\}$.
This proves primitivity for every $p>7$. Applying a unit coordinate
to \eqref{eq:lengths} proves both the recovery and the equivalence.
\end{proof}

\paragraph{The exceptional valuation at seventeen.}
For $p=17$ and $r=2$, direct summation gives
$\mathcal D_1\mathcal B_2\equiv0\pmod{17^3}$. With three lengths,
the second coordinates of $\mathcal D_2\mathcal B_2$ and
$\mathcal D_2 H_2$ are $13039102$ and $7089715$ modulo $17^6$.
The latter is $1$ modulo $17$. Thus
\[
 Z_2\equiv (1-17^2)\frac{13039102}{7089715}
 \equiv 3434187=699\cdot17^3\pmod{17^6}.
\]
The three lengths give $v_{17}(Z_2)=3$.
The script \texttt{checks/lengths.py} also evaluates the defining
trinomial difference independently of this projection.

\paragraph{More lengths.}
For any $d\geq1$ the same cancellation works with
\[
 \mathcal D_d L=\sum_{n=1}^{d+1}(-1)^{d+1-n}\binom d{n-1}
  \left(\prod_{\substack{1\leq m\leq d+1\\m\ne n}}Q_m\right)L(n).
\]
In row $a$ the error in \eqref{eq:lengths} has valuation at least
\[
 rd+\left\lceil\frac{p-2}{p-1}(d+3)\right\rceil-3
    +v_p(d!)+\sum_{m=1}^{d+1}v_p((Q_m)_{aa}).
\]
Indeed, all $Q_m$ factor out of the error before the difference is
taken. For $j\geq d$ the order-$d$ forward difference of $n^j$ at
$n=1$ is divisible by $d!$. This follows by expanding in falling
factorials with integer coefficients. The coefficient estimate for
$f_a$ then gives the displayed bound. To recover $Z_r$ from a nonzero
coordinate of $\mathcal D_d H_r$, subtract its valuation from the
bound for that row. The explicit computations for $d=1,2$ guarantee
a unit coordinate uniformly in the prime.
\section{Sharpness and exceptional heights at 13 and 17}\label{sec:examples}

\paragraph{Two-step stability and the prime 17.}
For an affine weight at a double Hasse root in the four elliptic
signatures, Pineda Montoya \cite[Theorem C]{PMdigit} obtains
$B_{a+2}(m)\equiv B_a(m)\pmod{p^{2a+2}}$ for normalized blocks.
Here $D_{r+2}-D_r=p^rZ_r$ follows directly from \eqref{eq:base}.
Stability of the divided error $Z_{r+2}\equiv Z_r\pmod{p^r}$
requires the further input of Proposition~\ref{heightid}.
The distinction concerns both the sequence and the level of
division.

For a concrete comparison let $R_N,S_N$ denote only in this
paragraph the half and full sums of \cite{SunCuts}, with summand
$(8k+1)(4k)!/((k!)^4 48^{2k})$. Put
$T_r=(S_{p^r}-R_{p^r})/p^r$ and $\epsilon=(\frac{-3}{p})$.
Subtracting the formulas in \cite[Corollary 1, (15)]{SunCuts}
gives $T_r\equiv-17\epsilon^{r-1}p^2U_{p-3}/12\pmod{p^3}$,
where $U_n$ is Sun's sequence defined by $U_0=1$ and
$U_n=-2\sum_{k=1}^{\lfloor n/2\rfloor}\binom n{2k}U_{n-2k}$ for $n>0$. At $p=17$ the stronger
transport \cite[(16)]{SunCuts}, from the two recurrences of
Guo and Zudilin \cite{GZcuts}, gives
\[
 T_r\equiv(-1)^{r-1} T_1\pmod{17^4},\qquad
 T_1=\frac1{17}\sum_{k=9}^{16}
 \frac{(8k+1)(4k)!}{(k!)^4 48^{2k}}
 \equiv 10\cdot17^3\pmod{17^4}.
\]
The last reduction is a direct finite calculation modulo $17^5$
before division. Hence $v_{17}(T_r)=3$ for all $r\ge1$.
This rules out equality with the $Z_r$ of
Corollary~\ref{cor:seventeen} up to a fixed nonzero scalar
and height-dependent units, since its valuations vary with $r$.
This deduction uses Sun's transport and is included for comparison.

Here are direct reductions from the defining sums. The entries of the last three columns are pairs of residues, in the order $-,+$. For $Z_r$ the table shows both its reduction and its valuation.
\begin{center}
\begin{tabular}{rrrrrccc}
\toprule
$p$&$r$&$D_r$&$Z_r$&$v_p(Z_r)$&$E_r$&$\widehat A_r$&$\widehat B_r$\\
\midrule
11&1&3&10&0&$(8,9)$&$(5,2)$&$(2,0)$\\
13&1&10&1&0&$(7,0)$&$(0,5)$&$(0,8)$\\
13&2&1&8&0&$(3,0)$&$(1,0)$&$(12,0)$\\
17&1&6&8&0&$(2,1)$&$(10,12)$&$(5,9)$\\
17&2&14&0&3&$(13,8)$&$(6,3)$&$(10,5)$\\
17&3&6&8&0&$(2,1)$&$(14,8)$&$(1,13)$\\
19&2&7&16&0&$(3,18)$&$(15,14)$&$(2,12)$\\
31&1&17&17&0&$(16,4)$&$(0,15)$&$(0,15)$\\
\bottomrule
\end{tabular}
\end{center}
At $17$ the first digit of $Z_2$ disappears, but each mixed numerator still has a nonzero leading digit after normalization. The common-height observations coincide at $31$, where $\rho=-I$. At $181$, a separate first-block calculation gives $C_1/181^3\equiv(37,141)\tr\bmod181$, one digit beyond the elementary bound.

\begin{proposition}\label{prop:13}
At $p=13$, for all $h\ge0$ the valuation of $\widehat A_{r,h}-Z_r y_{r+h+1}$ equals $2h+2$ for $r=1$ and $2h+3$ for $r\ge2$.
\end{proposition}
\begin{proof}
Directly, $(x_0,x_1,x_2,x_3)\equiv(39,23998,2197,24167)\bmod 13^4$.
Since $\chi=1$, \eqref{eq:xy} shows that $x_i\equiv x_3\bmod 13^4$ for $i\ge3$. Thus $x_1$ has valuation two and $x_i$ has valuation three for $i\ge2$. Each $E_j$ is primitive by the first two values and Lemma~\ref{lem:parity}. In the bracket of \eqref{eq:lag} the first summand has strictly smaller valuation than either of the other two.
\end{proof}

\begin{corollary}[The full valuation sequence at seventeen]\label{cor:seventeen}
For the normalized N16 errors at $p=17$,
\[
 v_{17}(Z_r)=\begin{cases}
 0 & r\ \text{odd},\\
 3 & r=2,\\
 2 & r\ge4\ \text{even}.
 \end{cases}
\]
In particular, $Z_4/17^2$ and the even limit divided by $17^2$ both reduce to $13$ modulo $17$.
\end{corollary}
\begin{proof}
Proposition~\ref{heightid} gives $Z_{r+2}\equiv Z_r\bmod 17^r$.
The table gives $Z_1\equiv8\bmod17$ and Section~\ref{sec:lengths} gives the valuation at height two. The last initial value is a finite integer calculation. The recurrence
\[
 nT_n=(2n-1)bT_{n-1}-(n-1)(b^2-4c)T_{n-2},\qquad (T_0,T_1)=(1,b)
\]
in the two factors gives the following residues modulo $17^{19}$.
\begin{center}
\begin{tabular}{rr@{\qquad}rr}
\toprule
$i$&$W_i$&$i$&$W_i$\\\midrule
1&51032579206813303834638&4&101674104747514929917652\\
2&25255787834558767694621&5&112015897727027561280007\\
3&206266711601086922409914&6&23997420275848177743980\\
\bottomrule
\end{tabular}
\end{center}
The complete loop is in \texttt{checks/trinomial17.cpp}. Its recurrence precision is $24$ digits, five more than the displayed precision, as justified below. Since $\chi=-1$, these values give
\[
 Z_4=\frac{W_6+17W_5-17^4(W_4+17W_3)}{17^{16}}
 \equiv 3757=13\cdot17^2\pmod{17^3}.
\]
All later even values agree with $Z_4$ modulo $17^4$, proving the result.

An independent implementation of the summation in \texttt{checks/horner.cpp}
works modulo $M=17^{25}$. For a recurrence numerator reduced to $R$,
write $n=gu$ with $g=17^{v_{17}(n)}$. Choose $0\le k<u$ so that
$R/g+kM$ is divisible by $u$ and use the exact quotient. This gives
the required recurrence modulo $M$, even when the solution is not unique.
With $A_n=T_n(2,49)$ and $C_n=T_n(24,294)$, iterate
$S_{-1}=0$, $S_n=-60000S_{n-1}+(39+140n)A_nC_n^2$.
At $n=17^i-1$ multiply by $(-60000)^{-n}$. The defect estimate below
leaves twenty digits. The residues of $Z_1,\ldots,Z_4$ are respectively
$5362540169857485$, $610225316076$, $139619257$, $38148$ modulo
$17^{13},17^{10},17^7,17^4$. Thus every even height from four on
has residue $38148$ modulo $17^4$ by Proposition~\ref{heightid}.
\end{proof}

\subsection{Exact loss and gain at 13 and 17}\label{sec:localdet}
The first digits distinguish two behaviours of the determinant
projection. We use $D_i=d_i/p^{2i}$, $x_i=W_i/p^i$ and
$E_i=(V_i-p\rho V_{i-1})/p^{3i}$. Assume the signed boundary
factorization \eqref{eq:factor} and the two scalar estimates
$d_i\in p^{2i}\mathbb Z_p$, $Z_i\in\mathbb Z_p$ at every height.
For $u=r+h$ and $U=y_{u+1}$ write
\[
 F=\rho E_u,\qquad
 A=\frac{C_{r+2,h}-\delta p^6 C_{r,h}}{p^{4r+h+5}},
 \qquad
 P_{r,h}=\frac{\det(F,A)}{\det(F,U)}.
\]
Here $\det$ takes its two arguments as columns. Division is in
$\mathbb Q_p$, even if the second determinant is a nonunit.

\begin{proposition}\label{prop:localdet}
For $r\geq1$ and $h\geq0$, the denominator is nonzero at both
primes, and
\[
 v_p(P_{r,h}-Z_r)=
 \begin{cases}
  2h+r+2-\mathbf 1_{\{u\ \mathrm{odd}\}},&p=13,\\
  r+2,&p=17,\ h=0,\\
  2h+r+3,&p=17,\ h\geq1.
 \end{cases}
\]
\end{proposition}

\begin{proof}
Both primes have $\delta=-1$ and $\rho=J$, where $J(x,y)=(y,-x)$.
Put $K_i=(E_{i+2}-E_i)/p^i$. We first justify that $K_i$ is integral
and constant modulo $p$ on each parity class.
In a fixed coordinate the boundary formula is
$E_{i,a}=c_b(p^{i-1})z_0^{p^{i-1}} f_a(p^{i-1})$,
where $b=\pi_p(a)$. By \eqref{eq:fbnd} the linear coefficient of $f_a$ belongs to
$p\mathbb Z_p$ and those of degree at least two belong to
$p^2\mathbb Z_p$. Consequently
\[
 \frac{f_a(p^{i+1})-f_a(p^{i-1})}{p^i}
 \equiv -f_a'(0)/p\pmod p.
\]
Removing multiples of $p$ in each Pochhammer product gives
\[
 c_b(pn)/c_{\pi_p(b)}(n)=\prod_{t=0}^{n-1}Q_b(t),
\]
where $Q_b(t)$ is the ratio of the remaining unit factors with indices
$pt,\dots,pt+p-1$. Each shifted factorial runs through all nonzero
residues, so $Q_b(0)\equiv1\pmod p$. In
$\log(Q_b(t)/Q_b(0))$ the linear coefficient belongs to $p^2\mathbb Z_p$
by summing the inverses of those residues. The coefficient of degree
$d\geq2$ has valuation at least $d-v_p(d)$. For $m\geq1$ the sums
over $0\leq t<p^m$ of $t$ and $t^2$ belong to $p^m\mathbb Z_p$.
All higher power sums belong to $p^{m-1}\mathbb Z_p$ by induction,
grouping modulo $p^{m-1}$. Summing logarithms and exponentiating gives
\[
 c_b(p^{m+1})/c_{\pi_p(b)}(p^m)
 \equiv 1+p^m(Q_b(0)-1)\pmod{p^{m+2}}.
\]
The same formula holds for $m=0$ directly. Applying it with $m=i,i-1$
gives $c_b(p^{i+1})/c_b(p^{i-1})\equiv
1+p^{i-1}(Q_{\pi_p(b)}(0)-1)\pmod{p^{i+1}}$. Also
$z_0^{p^{i+1}-p^{i-1}}\equiv1+p^{i-1}(z_0^{p-1}-1)\pmod{p^{i+1}}$.
The unshifted $c_b(p^{i-1})$ modulo $p$ depends only on parity and
the remaining unshifted factors are constant modulo $p$. Expanding
the product proves the assertion about $K_i$.

The small inputs below use $D_i$ modulo $p$ and $E_i$ modulo $p^2$.
The script \texttt{checks/parity.py} computes them from the original
sums through height three using eleven digits.
\[
 \begin{array}{c|cc|ccc}
 p&D_1&D_2&E_1&E_2&E_3\\\hline
 13&10&1&(85,39)&(81,52)&(59,143)\\
 17&6&14&(189,205)&(149,246)&(223,154)
 \end{array}
\]
Since $D_{i+2}-D_i=p^i Z_i$, the first two columns determine $D_i$
modulo $p$. Similarly $E_2,E_3$ determine $E_i$ modulo $p^2$ for
$i\geq2$. Now $U\equiv J^{u+1}(13,21)^t\pmod{p^2}$ and
$\det(JE_u,U)=E_u\cdot U$. At 13 this determinant is a unit for
even $u$. For odd $u$ it reduces, up to sign, to $65$ or $52$ modulo
$169$, according as $u=1$ or $u\geq3$. At 17 the determinant is
always a unit.

Expanding the mixed numerator and using $J^{-1}=-J$ gives
\[
 \frac{\det(F,A-Z_rU)}{p^{2h+r+2}}
 =D_r(E_u\cdot E_{u+1})
  +p^h\chi x_{r+1}\det(E_u,K_u).
\]
Indeed $A-Z_rU=p^{2h}\{x_r F+p^2[(x_r-\chi x_{r-1})E_{u+1}
-\chi x_{r+1}\rho^{-1} E_{u+2}]\}$. At $13$ the dot product reduces
to $8$, and $x_{r+1}\equiv39\chi^{r+1}\equiv0\pmod{13}$.
Thus the displayed quotient is a unit.

At 17 the dot product is $17$ modulo $289$ for $u\geq2$ and is zero
modulo $17$ also for $u=1$. The same script, now using fifteen digits
through height four, gives $K_1\equiv(2,14)^t$ and
$K_2\equiv(13,10)^t\pmod{17}$. Hence
$\det(E_u,K_u)\equiv9\pmod{17}$ for either parity. For $h=0$ the
displayed quotient is a unit. For $h\geq2$ it has valuation one.
At $h=1$ division by $17$ gives $D_r-9x_{r+1}$ modulo $17$, equal
to $12$ for odd $r$ and $8$ for even $r$. Subtracting the valuation
of the denominator completes the proof.
\end{proof}

\section{Irregular lengths and a general regulator test}\label{extension}

\subsection{Arbitrary length grids}
We state an extension of the mixed length test that pays explicitly
for collisions and for denominators. It also separates the question of
the best linear combination from the choice of nodes.
Fix \(r\ge1\) and one component \(a\) of \eqref{eq:length-exact}.
Write \(q_n=(Q_n)_{aa}\), \(H_n=H_{r,a}(n)\) and
\(B_n=(1-p^2)\mathcal B_{r,a}(n)\). The equation has the shape
\[
 B_n=Z_r H_n+q_n\sum_{j\ge0} b_j n^j,\qquad
 v_p(b_j)\ge w_j=rj+\omega(j+3)-3 .
\]
Indeed the other factors in the coefficient are integral, and the
full endpoint theorem of \cite{signed} gives the factorial estimate
before rounding in \eqref{eq:fbnd}. This formulation allows a
replacement by any nondecreasing weights tending to infinity.

\begin{proposition}\label{irregular}
Take distinct positive integers \(n_0,\ldots,n_d\), \(q_{n_i}\ne0\),
and define
\[
 h_i=q_{n_i}\prod_{l\ne i}(n_i-n_l),\quad
 \mu=\max_i v_p(h_i),\qquad L(V)=\sum_i p^\mu V_{n_i}/h_i .
\]
If \(L(H)\ne0\) and the \(B\)'s are known modulo \(p^P\), then
\(L(B)/L(H)\) recovers \(Z_r\) with error of valuation at least
\[
           \min(P,\mu+w_d)-v_p(L(H)).
\]
When all \(b_j\) and measurement errors vary independently within
the model bounds, this is sharp for this functional.
\end{proposition}
\begin{proof}
The weights are integral and at least one is a unit. The partial
fraction decomposition
\[
 \sum_i\frac1{\prod_{l\ne i}(n_i-n_l)(1-n_i t)}
       =\frac{t^d}{\prod_i(1-n_i t)}
\]
annihilates degrees below \(d\), gives one at \(d\) and integral
coefficients thereafter. Thus the nuisance series contributes at
least \(\mu+w_d\), with equality attainable by varying only \(b_d\).
An error in a unit-weight observation attains the other bound.
Divide by \(L(H)\). For consecutive nodes beginning at 1 this is
the binomial cancellation above up to scalar normalization.
\end{proof}

\begin{proposition}[Exact simultaneous recovery]\label{mixedSmith}
Stack any finite set of observations of the displayed type, with
shared or independent nuisance series as appropriate. Suppose the
common unknown \(Z\) is integral, with known signal column \(H\)
and errors modulo \(p^{P_i}\). For each series form the columns
\(p^{w_j}(q_{n_i}n_i^j)_i\), using zero in rows in which that
series does not occur. Retain \(w_j<\max_i P_i\) and append
\(p^{P_i}\mathbf e_i\) for every observation. Let \(U\) be the
left transformation in a Smith reduction of this matrix over
\(\Z_p\) with diagonal entries \(p^{s_i}\). The exact uniform
precision for \(Z\) in this model is
\[
                \max\bigl(0,\ \max_i\{s_i-v_p((UH)_i)\}\bigr).
\]
\end{proposition}
\begin{proof}
All dropped columns lie in the measurement lattice. A change \(z\)
in \(Z\) preserves the data if and only if \(zH\) lies in the column
module. In Smith coordinates this is exactly
\(v_p(z)+v_p((UH)_i)\ge s_i\) for every \(i\).
A maximizing row of \(U\) gives the desired division whenever the
precision is positive. This proves both directions. Arithmetic
dependencies beyond the stated model may improve the result.
\end{proof}

\subsection{Transfer and integral tests for symbol identities}
There are two extensions of the argument of Section~\ref{sec:join}.
One uses an explicit relation certificate. The other uses a bound on
the real regulator in a single character. They can be applied
independently.

\begin{proposition}\label{prop:genericfive}
Let \(L\) be a number field, \(G\) a finite group of automorphisms,
\(\theta:G\to\{1,-1\}\) a character and \(P=\sum_{\sigma\in G}
\theta(\sigma)\sigma\). Use \(\Phi,\mathcal A\) of
Section~\ref{join:five} on \(L\). Let \(V\) be a rational symbol
sum. Assume \(U=P(V-\sum_i n_i\Phi(x_i,y_i))\) satisfies
\(\mathcal A U=0\) in the free rational symbol space, with
\(n_i\in\Q\) and admissible pairs \(x_i,y_i\). Then \(PV\)
vanishes in the rational pre-Bloch group. If \(L\) contains a
primitive twelfth root, \(g\) is a positive integer, \(n_i\in g\Z\)
and \(U\) has coefficients in \(2g\Z\), then \(PV/g\) vanishes
in the integral pre-Bloch group.
\end{proposition}
\begin{proof}
For the rational statement over arbitrary \(L\), use the proof of
Lemma~\ref{join:alternate} up to the constancy of \(C(z)\).
In the rational quotient \(T=0\), and evaluation of \(C\) at
\(1/2\) and \(-1\) gives \(2[1/2]=-[1/2]\), so \(C=0\).
Hence the image of \(\mathcal A U\) in the quotient is \(6U\).
This proves the first assertion, since every Galois transform of a
five-term expression is a five-term expression. Under the additional
assumptions apply the integral assertion of Lemma~\ref{join:alternate}
to \(U/g\) and add back the integral five-term expressions.
\end{proof}

\begin{proposition}\label{prop:genericreg}
Let \(L/\Q\) be finite Galois and \(K\subset L\) imaginary quadratic.
Write \(w=|\mu(L)|\) and let \(M\ge |K_2(\mathcal O_K)|\) be a
proved upper bound. Suppose \(b\) is an integral symbol sum over
\(L\) with zero rational boundary whose rational class transforms
by the quadratic character of \(K\). If the rational class is
nonzero, its Bloch--Wigner value at every embedding satisfies
\[
 |D_{\mathbf C}(b)|\ge
 \frac{24\pi|\zeta'_K(-1)|}{w[L:K]\,M}
 >\frac{3|\operatorname{disc} K|^{3/2}}{\pi^2 w[L:K]\,M}.
\]
The factor \(w\) may be replaced by any positive integer killing
the modified integral boundary of this particular \(b\).
\end{proposition}
\begin{proof}
Apply the integrality argument of Lemma~\ref{reggap}, which uses
\(w\) for any number field. Transfer to \(K\) multiplies the
absolute component by \([L:K]\) because the character is trivial
on \({\rm Gal}(L/K)\). A zero component would force all conjugates
to vanish by the same character property, hence the rational
class would vanish. For a nonzero component the index calculation
of that lemma bounds the absolute regulator after transfer from
below by \(24\pi|\zeta'_K(-1)|/M\). The inequality follows from
the functional equation and \(\zeta_K(2)>1\). Only the initial
integral lift required multiplying by \(w\).
\end{proof}

For a multiquadratic extension this last test can be applied to
each odd character after clearing projector denominators. Even
characters vanish rationally on the Bloch kernel by complex
conjugation and regulator injectivity. An interval
for an arbitrary symbol sum without zero boundary gives no such
vanishing criterion.

\section{An integral formula for the next N16 coefficient and its successors}
\label{sec:allperiods}

We give a formula using iterated $p$-adic integrals of rational
differentials. No values of the N16 sums, or of the inverse on
high degrees, enter its evaluation. Three integrations suffice for
the quadratic coefficient, counting the length of a product as the
sum of the lengths of its factors. Section~\ref{sec:classicalthree} evaluates
these integrals through classical trilogarithms.

Here and below a star on a differential includes pullback. The
coefficient $[X^j]$ is the ordinary Taylor coefficient, without
division by $p^j$. Write $\sigma$ for arithmetic Frobenius on the
unramified coefficient field. We first specify the integral used
in the formula, including its meaning between different residue disks.

\begin{lemma}[Integration on a rational open]\label{lem:ratopen}
In an affine coordinate $u$ remove finitely many residue classes
from the integral line. We may pass to a finite unramified extension
so that the excluded points of the reduction are rational, and
choose lifts $b$ of them. Write $\mathcal A$ for the $p$-adic
completion of the integral polynomial ring with the $u-b$
inverted, tensored afterwards with the fraction field. Suppose
$\omega$ is a one-form on this open with a primitive in
$\mathcal A$. Suppose its coefficients in the partial fractions
\[
 u^m\quad(m\ge0),\qquad (u-b)^{-m}\quad(m\ge1)
\]
have valuations at least $\delta m-C$ for some $\delta>0$.
Then $\mathcal I_d\omega$, the primitive vanishing at an integral
point $d$ of the open, is obtained by the rules
\begin{align*}
 u^m\,du&\longmapsto (u^{m+1}-d^{m+1})/(m+1),\\
 (u-b)^{-m}\,du&\longmapsto
 \big((u-b)^{1-m}-(d-b)^{1-m}\big)/(1-m)\quad(m>1).
\end{align*}
The simple pole coefficients vanish. The output has a bound of
the same type, with a possibly smaller positive slope. These bounds
hold for rational inputs regular on the open and persist under
finite sums and products. We use $\int_d^e\omega$ for evaluation
of $\mathcal I_d\omega$ at $e$.
\end{lemma}
\begin{proof}
Partial fractions over the valuation ring use only inverses of
differences of distinct lifts, which are units. They are unique
also modulo each $p^N$, by monic division and coprimality. Thus
the completion consists of the indicated expansions with
coefficients tending to zero, allowing a common denominator after
scalar extension. Differentiation acts termwise. Its kernel consists
of constants and its image has zero simple pole coefficients.
The displayed divisions lose at most $\log_p(m+1)$ digits. Thus
the series converge and represent the asserted unique primitive.

For a denominator $D$ with nonzero reduction write
$D=D_0+pD_1$ with $D_0$ a unit times a product of the $u-b$,
lifting its factorization modulo $p$. The expansion in
$-pD_1/D_0$ has term of index $n$ divisible by $p^n$, with both
polynomial degree and pole orders bounded by $A(n+1)$ for some
computable $A$. Clearing a fixed scalar first allows coefficients
in the fraction field. Multiplying expansions adds the bounds on
orders and degrees, and integral partial fractions do not lose
precision. This proves the estimates. In particular, for a desired
precision one can discard indices beyond which
$\delta m-C-\log_p(m+1)$ exceeds that precision, allowing the
same loss at each preceding integration. If a displayed
differential has an apparent simple pole at a retained point $d$,
one first cancels its residue. Division of $g(u)-g(d)$ by $u-d$
preserves the linear estimate, by the difference of powers formula
applied to the partial fractions, since $d-b$ is a unit.
\end{proof}

\paragraph{The three rational parameters.}
We use $0,1$ as endpoints in each of the following coordinates $u$.
In a rational parametrization $P(u)$ of either deformation take
the target to be $P^\sigma(u^p)$, with $\sigma$ acting only on
coefficients. The star at either endpoint is therefore the
arithmetic conjugate.
\begin{enumerate}
\item For the angular calculation take $u=y/(y-1)$, from $y=0$
to $y=\infty$, and keep the power target $y^*=y^p$ of
Appendix~\ref{angular}.
\item For the conic put $k=k_c+(k_m-k_c)u$, from the cusp
to the marked point of Section~\ref{cusp}. Write
$g=9x/(x+3)^4$, $g_1=[u]g$ at the cusp and
$\varepsilon=g_1^p/\sigma(g_1)$. Here $g_1$ is a unit by the
formula for $x$ and the unit differences in Section~\ref{cusp}.
\item For the surface use the inverse chart of
Section~\ref{sec:line-locus}. Interpolate $(v,k)$ linearly from the
marked point to the point obtained by
$(a,v,b)\mapsto(-a,-v,-b)$. Thus $v$ goes from $s/5$ to $-s/5$
and $k$ goes from $(b-1-v^2)/(a-v)$ to $(b+1+v^2)/(a-v)$,
where the endpoints on the right use the original marked values.
\end{enumerate}
In each parameter remove the finite residue classes needed to
invert the denominators of the construction, retaining $0,1$.
At the conic cusp use $g/u$ in the list of units and cancel
the two powers $u^p$ in $g^p/g^*$. We write $\Omega=dK_0$ and
$\lambda_C=d\ell_C$ on the respective parametrizations, with
$C=A,B$ on the conic and $C=L$ on the surface. On the angular
line $\Omega$ denotes the two-by-two form in
Appendix~\ref{angular}.

\paragraph{Angular constants.}
Set $F_0=I_2$. For $j\ge1$ put
\begin{align*}
 D_j&=\mathcal I_0\big(p\Omega F_{j-1}-F_{j-1}\Omega^*\big),
 &d_j&=D_j(1),\\
 A_j&=\tfrac12\begin{pmatrix}
 -(d_j)_{12}&(d_j)_{12}\\
 (d_j)_{21}&-(d_j)_{21}
 \end{pmatrix},
 &F_j(u)&=A_j+D_j(u)-d_j .
\end{align*}
Here the matrix indices are $1,2$. Put
$\mathcal F(y)=\sum_{j\ge0} X^j F_j(y/(y-1))$.
For $y_i^2=\xi_i$ of Section~\ref{cusp} form
\begin{equation}\label{eq:cuspall}
 C(X)=\exp(X\log_p\varepsilon)\,
 \mathcal F(y_1)\otimes\Sym^2\mathcal F(y_2),\qquad C_j=[X^j]C(X).
\end{equation}
One can take the square roots in a further unramified extension.

\paragraph{Two integrations with prescribed initial values.}
On the conic and surface compute the matrices $T_{D,j}$, respectively
$D=\mathrm c,\mathrm s$, with $T_{D,0}=I_6$, by
\begin{align*}
 T_{D,j}(u)&=T_{D,j}(0)+
 \mathcal I_0\big(p\Omega T_{D,j-1}-T_{D,j-1}\Omega^*\big),
 \qquad j\ge1,\\
 T_{\mathrm c,j}(0)&=C_j,\qquad
 T_{\mathrm s,j}(0)=T_{\mathrm c,j}(1).
\end{align*}
Write $D(C)=\mathrm c$ for $C=A,B$ and $D(L)=\mathrm s$.
Beginning with $r_{C,-1}=0$, define for $j\ge0$
\begin{align}
 I_{C,j}(u)&=\mathcal I_0\left(
 \lambda_C T_{D(C),j}
  -\mathbf 1_{j=0}\lambda_C^*/p-r_{C,j-1}\Omega^*\right),
 \label{eq:ratintegral}\\
 r_{C,j}(u)&=
 \begin{cases}
 c_C C_{j+1}/p+I_{C,j}(u),& C=A,B,\\
 -I_{L,j}(1)/2+I_{L,j}(u),& C=L .
 \end{cases}\label{eq:ratconstant}
\end{align}
These prescriptions use rational one-forms and the preceding
integrals. The logarithm of the principal unit $\varepsilon$ in
\eqref{eq:cuspall} is itself a single integral of
$(\varepsilon-1)\,du/(1+(\varepsilon-1)u)$ from $0$ to $1$.

\begin{theorem}[An integral of length three for the next coefficient]
\label{thm:allperiods}
For every $p>7$ use $M,q_C,\operatorname{Av}$ of
Section~\ref{sec:join}. Set $u_A=u_B=1$, $u_L=0$. The above
integrals exist. The formal representative and transfer at N16 are
given in every degree by
\begin{equation}\label{eq:allsummed}
 f_j=\operatorname{Av}\sum_{C=A,B,L} q_C r_{C,j}(u_C)M^*,\qquad
 T_j=M^{-1}T_{\mathrm c,j}(1)M^* .
\end{equation}
Here $f_j=[X^j]f$ and $T_j=[X^j]T$ in \eqref{input}
and \eqref{transfer}. The lengths are at most $j+1$ and $j$,
respectively, allowing products as above.

More explicitly put $U_j=[X^j]H$, $V_j=[X^j]S$ in
\eqref{eq:straighten}. With $V_0=I$ use
\begin{align*}
 U_j&=\left(f_j+\sum_{i<j}p^{i+1}U_iT_{j-i}\right)
                       (\chi I-p^{j+1}J)^{-1} \quad(j\ge0),\\
 V_j-p^j JV_jJ&=J\sum_{i<j}p^i V_iT_{j-i}\quad(j\ge1).
\end{align*}
Then the next coefficient in the normalization of
Proposition~\ref{prop:straighten} is
\begin{equation}\label{eq:Htwo}
 H_2:=\frac{[X^2](HS^{-1/2})}{p^2}
  =\frac{U_2-U_1V_1/2+U_0(3V_1^2/8-V_2/2)}{p^2}.
\end{equation}
It requires only $C_1,C_2,C_3$ in the cusp calculation.

At $23$ the intrinsic quadratic coefficient of the unstraightened
boundary, divided by $p^2$, is
\[
 \frac{f_2B_0+p f_1B_1+f_0[X^2]B}{p^2}.
\]
For the intrinsic counterpart of \eqref{eq:Htwo}, replace $U_j$
by $[X^j](HB)$ and $V_j$ by $[X^j]S_4$ before forming its right
side. These operations are on four coordinates.
\end{theorem}

\begin{proof}
We justify existence of the primitives before using any integral
to identify a constant. On the angular line the power-lift matrix
of Appendix~\ref{angular} is defined away from $0,\infty,\pm1$.
It extends over $\infty$ by the degree estimate in the proof of
Proposition~\ref{cusp:end}, which applies to every coefficient of
the matrix. Inversion gives the extension at $0$. To see the
assertion in the ring of Lemma~\ref{lem:ratopen}, use the partial
fractions modulo each $p^N$, at first also removing $u=0,1$.
Regularity of the expansions there kills both principal parts.
Thus the angular coefficients have primitives for their displayed
differentials in the required ring, by the angular differential
equation. Its apparent simple poles at the two endpoints cancel.

Inversion conjugates the matrix by $J_0=\diag(1,-1)$ and
interchanges the endpoints. Its value at infinity fixes
$(1,1)^t$, as proved in Section~\ref{cusp} from the leading
terms of the adjacent columns. Consequently, if $A$ is its
degree-$j$ coefficient at infinity, $j>0$, then
\[
 A-J_0 A J_0=d_j,\qquad A(1,1)^t=0 .
\]
The first equation gives both off-diagonal entries and the
second gives the diagonal entries. This is exactly $A_j$.
Induction proves the angular prescription. The choice of the
sign of $y_i$ is immaterial since $y\mapsto-y$ multiplies an
integer-index angular column by $(-1)^n$ at both indices $n,pn$,
and single-factor uniqueness applies.

For clarity we justify the changes of target on the other two
lines. On the ordinary locus both the source coordinates and the
specified target coordinates are rational functions of $u$. The
target reduces to the $p$-th powers of the source coordinates. In
the completed localization its difference from the lift first
used in Sections~\ref{sec:line-locus} and \ref{cusp} is divisible
by $p$. The single-factor translation series of Appendix~\ref{angular}
therefore converges, and the high-degree inverse defines the rows
over this ring. Auxiliary square roots of the two $c_i$ can be
adjoined in a finite \'etale algebra. Simultaneous reversal of a
root and its target leaves the transfer unchanged by single-factor
uniqueness, so it descends. The block identity persists under this
translation. Indeed, fixing an ordinary source point, vary the
target in its disk. The homogeneous residual equation in the
proof of Proposition~\ref{prop:lineLift} has zero initial residual,
so its formal solution is zero throughout that disk. This argument
uses just the single-index differential and the invertible leading
matrix, also available for both conic rows. Ordinary points over
finite unramified extensions separate the completed localization
by reduction modulo $p$ and successive division. Thus the identities
hold on the stated open, also for its pulled-back forms.

At the conic cusp $x=u$ times a unit. The scalar transfer is
$(g^p/g^*)^X$, whose base is a principal unit after cancellation.
The angular transfers are regular and the target shift has a
zero of order $p$. Thus the same high-degree inverse is regular
at the cusp. The block identity extends there by injectivity upon
inverting $u$, which follows already modulo $p$ on the reduced
rational open. The angular arguments at $u=0$ are roots of unity
with power targets. The scalar ratio has value $\varepsilon$.
This gives precisely \eqref{eq:cuspall}. The zero digit calculation
of \eqref{cusp:initial} now gives $c_C C_{j+1}/p$ for every $j$.
Only the scalar ratio at the cusp has changed with the lift.
At the marked point both deformations have the same angular
transfer, since $T_C M^*=MT$ in each frame. This proves the two
initial conditions for the transfer recursion.

The preceding constructions provide actual primitives in the
completed ring. Indeed the equations for their differentials are
\[
 dT_D=X(p\Omega T_D-T_D\Omega^*),\qquad
 df_C=\lambda_C T_D-\lambda_C^*/p-Xf_C\Omega^* .
\]
At the cusp one can also check cancellation of residues directly.
The residues of $\Omega,\Omega^*$ are $I,pI$, those of
$\lambda_C,\lambda_C^*$ are $c_C,pc_C$, and for $j>0$
the residue of the row differential is
$c_C C_j-p r_{C,j-1}(0)=0$. On the surface the simultaneous
change of all three signs fixes both $D_i$ and reverses the weight.
It does the same at the target endpoints. The unique high-degree
inverse therefore has opposite values at the two ends in all six
coordinates. Its difference between the ends is $I_{L,j}(1)$.
This proves the factor $-1/2$ in \eqref{eq:ratconstant}.

Beginning with rational forms, Lemma~\ref{lem:ratopen} applies
inductively in each of these computations. It gives both a
coefficient bound for the next integrand and the unique value
with the required constant. Thus the recursions use the block
identities only for the proof of exactness, and require no block
calculations for their evaluation. The length bounds follow by
induction, since taking a degree-$j$ tensor coefficient adds
indices totalling $j$. The argument still applies at $11$, since
we never invert complements of the auxiliary dilogarithm arguments.

Averaging the three formal rows as in Section~\ref{sec:join}
proves \eqref{eq:allsummed}. Comparing degrees in
\eqref{eq:straighten} gives both recursions for $U,V$. The
map $W\mapsto W-p^j JWJ$ is inverted by
$Z\mapsto(Z+p^j JZJ)/(1-p^{2j})$. Expanding the binomial series
through degree two proves \eqref{eq:Htwo}. Finally
$T(X)B(X)=B(pX)T_4(X)$ implies that $HB$ solves the equation
for the compressed row $fB$. Also $SB=B_0 S_4$. The latter
identity determines $S_4$ by a constant left inverse of $B_0$,
and Lemma~\ref{move} supplies the entire series $B$. Multiplication
of the three coefficients of $f$ by those of $B$ proves the
stated formula, with $B_1=B'(0)/p$ as before.
\end{proof}

\begin{corollary}[A criterion in arbitrary rank]\label{cor:ratconstants}
Suppose a formal endpoint on a rational parameter open satisfies
the two differential equations in the proof, with rational
one-forms, constant transfer $I$ at $X=0$, and with coefficients
in the completed ring of Lemma~\ref{lem:ratopen}. Assume the
transfer is known at one point. For each degree $j$ let
$r_j=[X^j]f$ satisfy finitely many conditions
\[
        r_j(e_i)=r_j(d) A_i+b_{ij},
\]
where the $A_i$ are fixed matrices and $b_{ij}$ are known at that
stage. The integration constants are determined uniquely by
these conditions and the lower degrees if and only if
$\bigcap_i\ker_{\rm left}(A_i-I)=0$. A prescribed value at
one point is allowed by setting $A_i=0$.
\end{corollary}
\begin{proof}
Subtract the value at $d$ from each condition. The resulting
left side is the integral of the already determined differential.
Thus one solves $r_j(d)(A_i-I)=I_j(e_i)-b_{ij}$, with $I_j$ the
primitive vanishing at $d$. Existence follows from the endpoint
assumption. Differences of solutions are exactly the indicated
intersection. This criterion concerns determination at the
specified degree from these data alone.
\end{proof}

\section{A finite reduction to classical trilogarithms}\label{sec:classicalthree}

There are two issues in replacing the integrations of
Section~\ref{sec:allperiods} by values of classical functions. Pulling
back all the forms first can introduce a growing number of poles.
Also, an antiderivative found by formal differentiation might not
carry the correct constant from one residue disk to another. We
separate the source from the target before integration, and fix
the constants on basic wide opens, including the annuli at the
deleted points.

Put
\[
        F_{\rm arg}=\Q(\zeta_{24},\sqrt5,\sqrt{-7}).
\]
This is a multiquadratic extension of degree $32$, since the five square classes
$-1,2,3,5,7$ are independent. Fix an embedding in $\overline{\Q}_p$.
The extension is unramified at our primes. For a finite subset
$\mathcal E\subset (F_{\rm arg})^\times$ let $\mathcal P_d(\mathcal E)$
be the span over $F_{\rm arg}$ of products of
\[
     \log_p z,\qquad \operatorname{Li}_2(z),\qquad
                          \operatorname{Li}_3(z)
           \qquad (z\in\mathcal E)
\]
of total weight at most $d$, assigning the three types weights
$1,2,3$ and the empty product weight zero. We use Coleman's
polylogarithms and the branch $\log_p p=0$.

\begin{theorem}[A fixed finite set of arguments]\label{thm:classicalthree}
For every $p>7$ the formal coefficients $f_j$ for $0\le j\le2$
and $T_i$ for $0\le i\le3$ in \eqref{eq:allsummed} have entries
in $\mathcal P_{j+1}(\mathcal E)$ and $\mathcal P_i(\mathcal E)$,
respectively, for one effectively specified finite $\mathcal E$
independent of $p$. In particular $H_2$ in \eqref{eq:Htwo}
belongs entrywise to $\mathcal P_3(\mathcal E)$.
At $23$ this holds for the four observable coordinates as well.
The formulas below use only classical values and their products.
The coefficients are rational functions of $p$ over $F_{\rm arg}$
after the finite choices of Frobenius, route and compression.
\end{theorem}

\subsection{Three scalar primitive rules}

For a nonconstant fractional linear coordinate $x$ let $l=\log_p x$.
For a nonzero scalar $\mu$ define
\begin{align*}
 \mathcal J_0(x,\mu)&=\log_p(1-x/\mu),\\
 \mathcal J_1(x,\mu)&=l\log_p(1-x/\mu)+\operatorname{Li}_2(x/\mu),\\
 \mathcal J_2(x,\mu)&=l^2\log_p(1-x/\mu)
             +2l\operatorname{Li}_2(x/\mu)-2\operatorname{Li}_3(x/\mu).
\end{align*}
For $\mu=0$ put $\mathcal J_i(x,0)=l^{i+1}/(i+1)$, and for
$\mu=\infty$ put $\mathcal J_i(x,\infty)=0$.
The differential rule
$d\operatorname{Li}_n(z)=\operatorname{Li}_{n-1}(z)d\log z$,
with $\operatorname{Li}_1(z)=-\log_p(1-z)$, gives
\[
 d\mathcal J_i(x,\mu)=l^i d\log(x-\mu)\quad(\mu\ne\infty).
\]
In particular, if $c$ is finite, an antiderivative of
$(\log_p x)^i d\log(u-c)$ is
\begin{equation}\label{eq:Jprimitive}
 \mathcal J_i(x,x(c))-\mathcal J_i(x,x(\infty)).
\end{equation}
Indeed $u-c$ has divisor $(x(c))-(x(\infty))$ in the $x$-coordinate.

Hereafter the letters of a rational parameter are the finite poles
$a$ in its logarithmic differentials, with $\infty$ also allowed as
a marked point. The differential forms are linear combinations of
$d\log(u-a)$, with constant coefficients. Write $l_a=\log_p(u-a)$.
At length one take these logarithms. At length two use
\eqref{eq:Jprimitive} with $x=u-a$ and $i=1$.
At length three a product of two logarithms is reduced by
\[
  2l_a l_b=l_a^2+l_b^2-
                  \log_p^2\!\left(\frac{u-a}{u-b}\right).
\]
For $a=b$ use just the square. Apply \eqref{eq:Jprimitive} with
$i=2$ to each square. The remaining type of integral is reduced by
\[
 \operatorname{Li}_2(z)\,d l_c
   =d\big(l_c\operatorname{Li}_2(z)\big)
            +l_c\log_p(1-z)\,d\log z .
\]
Here $z$ is fractional linear and its preimages of $0,1,\infty$
are marked points. Factoring its numerator, denominator and those
of $1-z$ expresses the last term by the preceding rules. The same
factorization applies to the logarithms introduced at length two.
Scalar constants multiply shorter primitives. These identities
prove termination by length three, including repeated letters.

For each integration subtract the value of the primitive at the
specified base point. At a pole $e$ a value means the coefficient
of $(u-e)^0\log_p^0(u-e)$ in the expansion in $u-e$ and its
logarithm. We denote this operation by $\operatorname{ct}_e$,
also at regular points. The expansions used here have no negative
powers, so this operation is multiplicative. For the logarithm of
a rational function take the logarithm of its leading coefficient.
For $\operatorname{Li}_n(z)$ with $n=2,3$ take its ordinary value
when $z(e)\notin\{0,1,\infty\}$, and zero when $z(e)=0$.
At a pole use
\[
 \operatorname{Li}_n(z)+(-1)^n\operatorname{Li}_n(1/z)
                   =-\log_p^n(z)/n! .
\]
At $z(e)=1$ the two constants are $0$ and
$-4\operatorname{Li}_3(-1)/3$, respectively. In fact the
differential rule at one gives a constant plus positive powers
of $z-1$ with coefficients polynomial in $\log_p(z-1)$.
Inversion gives the first constant, and taking constant terms in
$\operatorname{Li}_3(z^2)=4(\operatorname{Li}_3(z)+
\operatorname{Li}_3(-z))$ gives the second.
For inversion and duplication with this branch see
\cite[Section 18.2]{signed}. Thus the rule uses no unspecified
regularized constants.

\paragraph{Compatibility across residue disks.}
We spell out why these manipulations apply to the primitives in
Section~\ref{sec:allperiods}. Work on the projective line, deleting
the reductions of the poles, infinity and any additional exceptional
classes. An integration endpoint can temporarily be deleted as well.
The underlying affinoid has basic wide open neighbourhoods obtained
by removing slightly smaller closed disks. We use the algebra and
pullback of Coleman functions, constancy for zero differential
and the description on boundary annuli in
\cite[Proposition 4.4, Definition 4.7, Corollary 4.14 and
Theorem 5.7]{BesserTan}. In particular overconvergent functions
are in this algebra and the constant for zero differential is a
single scalar on this connected open. On the boundary annuli one
uses analytic functions with polynomial dependence on the
logarithm of the local coordinate. All these assertions apply
entrywise over our finite local extensions.

To check the pullbacks in the formulas, first consider an argument
$z$ with distinct reductions above $0,1,\infty$. Its projective
linear map has good reduction, as is seen by sending the three
points to $0,1,\infty$ by a matrix with unit determinant after
scaling. We have deleted their reductions. Thus this is ordinary
Coleman pullback, including the expansions on the corresponding
annuli. If two of the reductions coincide, scale the matrix to be
integral with a unit entry. Its reduction has rank one. Away from
the kernel point its reduction is constant, and the kernel point
is among the deleted reductions. For constant reduction different
from $0,1,\infty$ we use the convergent power series on that
residue disk. For reduction $0$ use the power series at zero and
for $\infty$ use inversion. For reduction $1$ the expansions at
one just described are convergent on $0<|1-z|_p<1$, by integrating
the differential recursion termwise with only polynomial losses
in the coefficients. In these cases the series coefficients after
composition are overconvergent on the underlying affinoid. Indeed
the small parameter has absolute value bounded strictly below one
there, and still does on a sufficiently small strict neighbourhood.
The logarithms of rational units are sums of scalar logarithms
and logarithms of linear factors, all Coleman functions. For a
linear factor one can translate by an integral pole, or use a
constant times a principal unit if the pole is outside the
integral disk.

At each endpoint used below its residue disk contains no pole
other than possibly the endpoint itself. Hence in that disk each
of $z,1-z$ has the form of a constant times a power of the local
coordinate times a principal unit analytic on the disk, by
factorization into linear factors. A preimage there of $0,1$ or
$\infty$ is either absent or at the centre. In the latter case
the whole punctured disk maps to the corresponding punctured disk.
For example, for a zero, a larger leading norm would force a
preimage of $1$ in the same disk, by the fractional linear inverse.
If all three preimages are absent, $z$ stays in one residue disk.
Thus the annular expansions above continue up to the endpoint
in powers and logarithms, with the stated constant terms.
In particular no hypothesis on separation of the other pole
reductions is needed.

These observations also apply to the two good-reduction maps
$u\mapsto u^p$ and $u\mapsto u^p/(u^p-(u-1)^p)$, with the
target coefficients conjugated. Their reductions are the power
map. At the angular endpoints the displacements from
$0$ and $1$ are respectively $u^p$ and $(u-1)^p$, each divided by
$u^p-(u-1)^p$, a unit with value one at both endpoints. At the
conic cusp the target is $u^p$. In all three cases substitution
preserves the constant term, since the logarithm of the
displacement has zero constant term. At the remaining junctions
the primitives are regular, so ordinary evaluation suffices. In
particular $u^p-1$ has a simple zero at $1$ in characteristic zero.
A regular primitive provided by Lemma~\ref{lem:ratopen} is overconvergent
by its coefficient estimates. On the smaller open it agrees with
a Coleman primitive of the same differential as soon as their
constant terms agree at one endpoint. This follows from constancy
and the annular expansion, and applies recursively when earlier
coefficients have already been identified.

\subsection{Separating the two transports}

On a segment with coordinate $u$ and start $0$ define matrix and
row polynomials, truncated after the indicated degree, by
\begin{align*}
 &Y(X,u)=\sum_{i=0}^3Y_i(u)X^i,\qquad Y_0=I,\qquad
 dY_i=\Omega Y_{i-1},\quad \operatorname{ct}_0Y_i=0\quad(i>0),\\
 &Z_C(X,u)=\sum_{i=0}^2 Z_{C,i}(u)X^i,\qquad
 dZ_{C,i}=\lambda_C Y_i,\quad \operatorname{ct}_0Z_{C,i}=0 .
\end{align*}
On the angular line only $Y$ is used. These are prescriptions by
the scalar rules just given, including subtraction of the initial
constant at every step. In particular $Y_i$ has weight at most $i$
and $Z_{C,i}$ weight at most $i+1$, where the weight of a variable
logarithm or polylogarithm is assigned as for its values.
Use a superscript $*$ on $Y,Z_C$ for the same constructions with
conjugate data, followed by substitution of the target parameter.
In particular the conjugation acts on the algebraic arguments
before evaluation. At each regular junction take the target
coordinate $u^p$. On the angular line with $u=y/(y-1)$ the
target is $u^p/(u^p-(u-1)^p)$.

Write $\mathcal T(X,u)$ for the transfer on the segment and
$\mathcal R_C(X,u)$ for its row, when present. With subscript
$\mathrm{in}$ indicating the regular value at the start, one has
\begin{align}
 \mathcal T(X,u)&=Y(pX,u)\mathcal T_{\rm in}(X)Y^*(X,u)^{-1}
                      \pmod {X^4},\label{eq:classictransfer}\\
 \mathcal R_C(X,u)Y^*(X,u)&=\mathcal R_{C,{\rm in}}(X)
       +Z_C(pX,u)\mathcal T_{\rm in}(X)-p^{-1}Z_C^*(X,u)
                      \pmod {X^3}.\label{eq:classicrow}
\end{align}
Indeed $dY=X\Omega Y$ to the required precision. Differentiating
$Y(pX,u)^{-1}\mathcal T(X,u)Y^*(X,u)$ gives zero by the transfer
equation of Section~\ref{sec:allperiods}. Its constant term at
the start is $\mathcal T_{\rm in}$. In the row equation
\[
 d(\mathcal R_CY^*)=
     \lambda_C Y(pX,u)\mathcal T_{\rm in}-p^{-1}\lambda_C^*Y^*,
\]
the two terms involving $\Omega^*$ have cancelled. This gives
\eqref{eq:classicrow} with the indicated initial value. These
comparisons involve the actual regular solutions from
Theorem~\ref{thm:allperiods}, restricted to the smaller open
when necessary. The same argument on an ordinary segment of the
surface uses \eqref{eq:fLd}, with the allowed variation of the
target proved in Section~\ref{sec:line-locus}. The coefficient
bounds needed for overconvergence follow on that segment by
Lemma~\ref{lem:ratopen}, applied inductively to the regular
solutions. Thus the factorizations do not assume that a product
of two separately singular solutions has a removable singularity.

\paragraph{Initial constants.}
The angular transfer is $F$ of Section~\ref{sec:allperiods}.
Write $W(X)=F(X,0)$ in the $u$-coordinate. Start with $W_0=I$.
In order $i=1,2,3$, compute
\[
 d_i=[X^i]\left((\operatorname{ct}_1Y(pX,u))
          \left(\sum_{l<i}W_l X^l\right)
                      (\operatorname{ct}_1Y^*(X,u))^{-1}\right).
\]
By \eqref{eq:classictransfer} this is the difference of the two
endpoint coefficients. Indeed insertion of $W_iX^i$ adds $W_i$
at the final endpoint. With $A_i$ given by the two-by-two formula
in Section~\ref{sec:allperiods}, set $W_i=A_i-d_i$. Use
\eqref{eq:classictransfer} at the two angular arguments in
\eqref{eq:cuspall}. Their $y$-coordinates are roots of unity in
$\Q(\zeta_{24})$, so the power targets are their Frobenius
conjugates. The only additional logarithm in \eqref{eq:cuspall}
can be taken as $p\log_p g_1-\log_p\sigma(g_1)$. In this way
$C_i$ is computed to degree three with weight at most $i$.

On the conic start with $\mathcal T_{\rm in}=C(X)$ and
$\mathcal R_{C,{\rm in}}=c_C(C(X)-I)/(pX)$ for $C=A,B$,
using the $C(X)$ of \eqref{eq:cuspall}. Use the two formulas at
$u=1$. The resulting transfer supplies the initial transfer for
the surface. For the latter we allow a succession of ordinary
segments. At each junction take the previous final transfer as
the next initial transfer. Begin the row with an unknown $R$ and
use \eqref{eq:classicrow} successively. Denote by $R P+Q$ its
result at the last endpoint, so $P(0)=I$ and $Q$ is computed by
starting with zero. The simultaneous sign change gives
$R P+Q=-R$ by \eqref{eq:ratconstant} and the sign symmetry in
Section~\ref{sec:line-locus}. Hence
\begin{equation}\label{eq:classicconstant}
              R=-Q(P+I)^{-1}\pmod {X^3}.
\end{equation}
The prescriptions are independent of any choice among admissible
segments because along each the same regular transfer and row have
been identified, with the same target at a junction. In particular
the sign in \eqref{eq:classicconstant} relates the two ends of
the whole route. All inverses of power series here have invertible
constant term. The coefficient of degree $i$ in a product of series
with weights bounded by their degrees again has weight at most $i$,
by convolution. The same holds for inversion by solving coefficients
in succession. For the rows the corresponding bound is $i+1$
since each product contains just one row.

\subsection{A finite list of possible poles}

We now give the route and prove that the input alphabet is bounded
independently of $p$. Affine changes moving the ends of a segment
to $0,1$ are understood. A constant segment can be omitted.
On the angular line the letters in $u$ are among $0,1,1/2$ by
Appendix~\ref{angular}. On the conic they are among the affine
transforms of the list $\mathcal R$ in Section~\ref{cusp}, by
its two residue tables. That section checks that $k_m$ avoids
these classes and that $k_c$ meets only its own. In both cases
all letters and evaluation points are in $\Q(\zeta_{24})$.

On the surface write $v_0=s/5$, $t_0=v_0^2=-3/25$ and let
$k_+,k_-$ be the starting and final values of $k$ in
Section~\ref{sec:allperiods}. For $\gamma$ in the ordered list
$1,2$ consider the following sequence of points in $(v,k)$,
using straight segments between consecutive points.
\[
 (v_0,k_+),\qquad(v_0,\gamma v_0),\qquad
          (-v_0,-\gamma v_0),\qquad (-v_0,k_-).
\]
We give an integer test to choose the first permissible $\gamma$.
At the two intermediate points put
\[
 K=1+(\gamma^2-1)t_0,\qquad
 A=\frac{(\gamma-1)^2t_0-2\gamma-1}{K},\qquad
 B=1+t_0+\gamma t_0(A-1).
\]
Thus $a=Av$, $b=B$. Form the list
\[
 \gamma,\ K,\ A,\ B,\ A^2t_0-1,\ A^2-1 .
\]
Take $N_\gamma$ to be the product of the absolute numerators
and denominators of all entries in lowest terms, with powers
of $2,3,5,7$ removed. For $\gamma=1,2$ the pairs $(A,B)$ are
$(-3,34/25),\,(-8,76/25)$, respectively. We obtain
\[
 N_1=221=13\cdot17,\qquad N_2=589=19\cdot31 .
\]
Thus at least one choice satisfies $p\nmid N_\gamma$.

This is sufficient for ordinarity at both junctions. The
six tests give the units in the chart, scales and discriminants.
Even if the chart denominators on all sign translates are
included, the same test suffices. Indeed the four possible
values of $k^2+1-t_0$ are
\[
 \frac{(\pm B-1-t_0)^2}{(A\pm1)^2t_0}+1-t_0.
\]
Their numerators in lowest terms have prime factors only
among $2,3,5,7$, as follows on inserting the two pairs above.
Their denominators are units by the six tests.
For the logarithmic arguments use
\[
 \begin{aligned}
 b^2-(1+t)^2&=(1-t)(t-r),&
 a^2b^2-t(r+1)^2&=(1-r)(r-t),\\
 b^2-4t&=(1-r)(1-t).
 \end{aligned}
\]
The leading shift imposes no further restriction. Indeed its
single-factor matrices have rows $(2b_i,-D_i),(D_i,0)$, so their
eigenvalues are $b_i\pm 2\sqrt{c_i}$. The first gives $r,t$,
the second $1\pm\sqrt{b^2-4t}/b$. Taking the symmetric square
of the second, multiplying by the first and by $z=b^2/(4t)$
gives, for $x=r/t,1$, the three eigenvalues
\[
        \frac x4\big(b\pm\sqrt{b^2-4t}\big)^2,\qquad xt .
\]
The two signed entries, after subtracting one from each,
have product $(1+xt)^2-xb^2$. By the identities above this
is $(1-r)(t-r)/t$ for $x=r/t$ and $(1-t)(r-t)$ for $x=1$.
Consequently on the surface one has
\[
 \det(S(\infty)-I)
       =-\frac{(1-r)^2(1-t)^2(r-t)^2}{t}.
\]
At the junctions $t=t_0$ and $r=A^2t_0$, so this is a unit.
The original two marked endpoints
are ordinary by Section~\ref{sec:line-locus}. Removing other bad
residue classes on each segment gives the required rational opens.
At a junction both target lifts give the conjugate coordinates,
so the regular solutions match there.

To see the pole set explicitly, put $t=v^2$. Substitution of the
inverse chart of Section~\ref{sec:line-locus} into the five
logarithmic arguments for the matrix and the four for the row
gives numerators and denominators supported on the following
polynomials, up to constants.
\begin{equation}\label{eq:classicalpoles}
\begin{gathered}
 v,\quad v\pm1,\quad k,\quad k^2+1-t,\quad 1+t-kv,\quad
                 (t-1)v-k(1+t),\\
 k^2 v-2k(1+t)+(t-1)v,\quad k-v\pm1,\quad
                       t+1-kv\pm(2v+k).
\end{gathered}
\end{equation}
For instance $a-v=2((t-1)v-k(1+t))/(k^2+1-t)$ and
$a+v=-2k(1+t-kv)/(k^2+1-t)$. Clearing the same denominator
in the other expressions and using the three factorizations
above gives the list. These factors are units at the endpoints
because $v,k^2+1-t,a,a\pm v,a\pm1,1\pm v$ are units there.
On a fixed-$v$ segment the only quadratic polynomials in $k$
have roots
\[
       \pm 2\sqrt{-7}/5,\qquad (1+t_0\pm4/5)/v .
\]
Indeed $1+3t_0=16/25$. On the segment $k=\gamma v$, after
removing linear factors we need only
\[
 \begin{gathered}
 1+(\gamma^2-1)t,\quad 1+(1-\gamma)t,\quad
 (1-\gamma)t-(1+\gamma),\quad
 (\gamma-1)^2t-(2\gamma+1),\\
 (1-\gamma)t\pm(2+\gamma)v+1 .
 \end{gathered}
\]
For $\gamma=2$ the last two sign choices have discriminant $20$.
For $\gamma=1$ they are linear. Substituting $1,2$ shows
that all roots are in
$F_{\rm arg}$. No poles of degree growing with $p$ enter this
calculation. At $11$ the factor $1+t_0$ need not be a unit.
Only reductions of poles away from the endpoints can coalesce,
as allowed in the scalar rules.

\subsection{The observable correction at 23}

\paragraph{One angular word.}
To illustrate both the normalization and the Frobenius signs,
take $p=23$, $y_1=(1+s)/2$ and $u_\pm=(1\pm s)/2$.
The source coordinate is $u_-$ and the target is $u_+$,
since $y_1/(y_1-1)=u_-$ and $23\equiv-1\bmod 6$.
In the angular coordinate the residue matrices at $0,1/2$ are
\[
 R_0=\begin{pmatrix}0&1\\-1&-2\end{pmatrix},\qquad
 R_{1/2}=\begin{pmatrix}0&0\\0&2\end{pmatrix}.
\]
Indeed $d\log y=d\log u-d\log(u-1)$ and
$d\log(y-y^{-1})=d\log(u-1/2)-d\log u-d\log(u-1)$.
Take the two innermost letters equal to $0$ and the outer
letter equal to $1/2$. Since $(R_{1/2}R_0^2)_{21}=4$, the term
in $(Y_3)_{21}$ is $2\mathcal J_2(u,1/2)$ with zero constant
at $0$. At $u_\pm$ it is $-4\operatorname{Li}_3(1\pm s)$,
as $\log_{23}u_\pm=0$. At $1$ it is $-4\operatorname{Li}_3(2)$.
Consequently the contribution of this word from
$23^3Y_3-Y_3^*$, including its correction in $(W_3)_{21}$
which is $-(d_3)_{21}/2$, to $(F_3(u_-))_{21}$ is
\[
 -4\cdot23^3\operatorname{Li}_3(1-s)
 +4\operatorname{Li}_3(1+s)
 +2(23^3-1)\operatorname{Li}_3(2).
\]
The remaining words and the products of lower degrees are
specified by \eqref{eq:classictransfer}. This example is before
any simplification by functional equations.

\paragraph{The change of basis.}
We include the change of basis itself in the reduction. In
Lemma~\ref{move} take $b=2$, $c=49$, $c'=49/24$. Set
$\xi^2=b^2-4c$ and $(\xi')^2=b^2-4c'$, choosing
$\xi=8s$ and $\xi'=\pm5hs/6$ with $\xi'/\xi\equiv1\bmod23$.
Along this disk write $c(\xi)=(b^2-\xi^2)/4$. For the column
$\diag(1,\xi)V_n(c(\xi))$ the differential equation is
$dW=n\Omega_b W$, where
\[
 \Omega_b=\frac{dc}{2c}
       \begin{pmatrix}1&-b/\xi\\ b/\xi&1-2b^2/\xi^2\end{pmatrix}.
\]
Indeed the derivative of the diagonal scaling cancels the constant
$2/(b^2-4c)$ of the lower-right entry in Lemma~\ref{move}.
The entries have only simple poles among $0,b,-b,\infty$
in the variable $\xi$, since $dc/(2c)=-\xi\,d\xi/(b^2-\xi^2)$.
Neither endpoint meets these classes. If $Y_b$ denotes transport
from $\xi$ to $\xi'$ by the $Y$ prescription above, then
\[
       P(X)=\diag(1,1/\xi')\,Y_b(X)\,\diag(1,\xi)
                        \pmod {X^3}.
\]
This follows by the Taylor equation in the disk of $\xi$.
Thus $[X^i]B$ has weight at most $i$ for $i\le2$ by the
polynomial substitution defining $B$.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:classicalthree}]
Here are finite instructions for $\mathcal E$. Use the poles and
endpoints of each of the parameters just listed, in its chosen
coordinate, over both routes. Include the angular evaluation
points $y_i/(y_i-1)$ and the endpoints of the last change of basis.
Use all their conjugates. For the logarithms take the nonzero
differences of finite points, the leading coefficients of the
linear fractions used in the scalar rules and of their complements
at these endpoints, and $g_1$ from \eqref{eq:cuspall}. For the
classical polylogarithms take $-1$ and the finite values other
than $0,1$ of the fractional linear maps sending any three
distinct marked points to $0,\infty,1$, evaluated at the
marked points in the same coordinate. This suffices because
$x/x(c)$ and $x/x(\infty)$ in \eqref{eq:Jprimitive}, when used
with nonzero finite denominator, have precisely this form.
Constant logarithms of products and quotients split additively.
Equivalently one may include every nonzero logarithm argument
produced by the displayed finite rules before simplification,
taking $p\log_p g_1-\log_p\sigma(g_1)$ for the scalar at the cusp.
All lie in $F_{\rm arg}$.

Apply \eqref{eq:allsummed}. Its averaging includes the conjugates
already allowed, with the new auxiliary square roots chosen in
the same field. Any extension of an embedding to these roots
gives the same transport by the proved identities.
The recursions for $U_i,V_i$ in Theorem~\ref{thm:allperiods}
preserve their bounds $i+1,i$ by induction, since the inverses
there act over the algebraic coefficient field.
At $23$ use $HB$ and a constant left inverse of $B_0$ in
$SB=B_0S_4$ to get the same bounds. Substitution into
\eqref{eq:Htwo} proves the assertion. After fixing the indicated
finite choices all occurrences of $p$ outside function evaluations
are in rational operations. The argument sets remain fixed because
the target substitutions at the ends are conjugation or have
leading coefficient one in the tangential coordinates.
\end{proof}

\section{Scope and open questions}
The principal logical distinction is between an identity for
formal rows and an assertion about their observable components.
For $p=23$ a calculation of two scalar residues, or even all scalar
values, cannot by itself give six independent functions. The upper
endpoints in Appendix~\ref{app:n} are retained as rows before taking
their values on columns. The complementary two coordinates contribute just one obstruction,
whose Frobenius multiplier is computed in Section~\ref{sec:collisionlift}.
The separate verification in
Section~\ref{sec:line-locus} tests this stronger intermediate
calculation. The passage back to observations uses the differentiated
change of basis in \eqref{eq:projectedColeman}.

The original endpoint estimates of \cite{boundary} are inputs.
The first two normalized coefficients use the algebraic decomposition
of the N16 weight, two explicit conic primitives and the five-term
certificate. The retained-row identity~\eqref{eq:retainedrows} and
Theorem~\ref{thm:collisionlift} account for the formal calculation at
\(23\) used in this comparison.

\paragraph{How small can the set of arguments be?}
Theorem~\ref{thm:classicalthree} gives a classical reduction of
the next coefficient for all $p>7$. Its finite set is an upper
bound. Can one descend to $\Q(\zeta_{24})$ using functional
equations, or give an explicit smaller set for the four
observable coordinates at $23$? The two extra quadratic
extensions arise in factoring the surface polynomials in
\eqref{eq:classicalpoles}. The calculation does not prove that
either is essential. A separate question is whether the next
weight admits a purely classical expression or requires
polylogarithms of greater depth.

\paragraph{Other trinomial sums.}
Which weights on other trinomial families admit an explicit
comparison of their first two endpoint coefficients with logarithms
and Coleman dilogarithms? The division in Theorem~\ref{thm:rowdivision}
isolates the obstruction on formal rows. It remains to characterize
the weights for which the resulting primitives and their constants
can be evaluated. A geometric isogeny between the two families
would be a separate question.

\section*{Code and reproducibility}
The program \texttt{trilog6.py} in \texttt{verification}
checks the junction tests, leading determinant, factor support,
primitive rules, angular word and the change of basis at $23$.
It does not evaluate the Coleman periods numerically.

The new arithmetic scripts are in \texttt{verification}, and original
checks of the mixed and nine-moment calculations in \texttt{checks}.
Use Python 3 with assertions enabled, SymPy and python-flint.
The real regulator bound uses Arb interval arithmetic \cite{arb}. The accompanying instructions list the
commands. The modular recurrences use guard digits as described in
Section~\ref{sec:coleman}. As an independent numerical check on the
finite side, the supplied CUDA kernel uses 128 residue classes of
exponents, modular powering and tree reduction for each argument.
All coordinates are reduced to $[0,p-1]$. Its four coordinates per
entry agree by a checksum over 425072 integers with the CPU Horner
calculation. Products of coordinates use signed 64-bit arithmetic,
with absolute sums at most $12\cdot32000^2$. Products in the scalar
powering loop are below $32000^2<2^{31}$. The GPU run is
optional for reproduction. It is independent of the rational symbol
and Smith factor proofs.

For the extended check, \texttt{extended.py} uses a compiled
two-factor recurrence through $13p$ for $17\le p\le32000$,
with a separate direct calculation at $23$. The powers in
\texttt{fast.cpp} are bounded by $p^5$ for the trinomials and $p^4$
for the sums. To multiply by a unit inverse modulo $p^5$,
split both operands as $a_0+p^4 a_1$ and $b_0+p^4 b_1$. Use
$a_0b_0+p^4(a_0 b_1+a_1 b_0)$ with the cross term reduced
modulo $p$. Thus the largest unreduced product is bounded by
$p^8<2^{128}$. Division by $p$ is carried out before this unit
division. The single guard digit suffices by the differential
recurrence error estimate in Section~\ref{sec:coleman}.

In addition to the cyclotomic verification of Proposition~\ref{join:certificate},
\texttt{orbits.py} uses the basis of products of $\sqrt2,\sqrt3,\mathrm i$
and the substitution
$\zeta_{24}=(\sqrt6+\sqrt2+\mathrm i(\sqrt6-\sqrt2))/4$.
It reduces each symbol to a signed representative of its orbit under
the six fractional linear transformations and the eight field automorphisms.
A sign conflict kills the orbit over $\Q$. Inverses are obtained by
successively multiplying by quadratic conjugates. With the same six
input discrepancies these rational checks give zero and detect a
unit perturbation separately in every coordinate.

The script \texttt{angular\_period.py} checks the angular integrals
through degree three in 160 scalar comparisons. The independent
program \texttt{quadratic\_endpoint.py} checks 768 prefixes and the
quadratic normalization. In the observable order of Theorem~\ref{B}
at 23 it gives, modulo $529$,
\[
 \frac{[X^2](fB)}{23^2}=(225,321,223,66),\qquad
 \frac{[X^2](HB S_4^{-1/2})}{23^2}=(488,273,40,142).
\]
These comparisons test the angular initial values, projection and
normalization. The proof of the two remaining integrations is the
argument in Section~\ref{sec:allperiods}.

\section*{Provenance statement}
ChatGPT and Codex assisted with derivations, computation, verification
and writing.  The computational
certificates verify the stated finite identities. No proof assistant
verification is claimed.

\appendix
\section{The derivative used in the comparison}\label{angular}
We prove the angular derivative formula used in the main text. We determine the constant matrix by
a residue at zero. This also avoids any choice of a branch for
a logarithm in the varying parameter.

Let $p>7$, $b,c\in\Z_p$, $\Delta=b^2-4c$ and suppose $c\Delta$ is a unit.
For $n\ge1$ put $V_n(c)=(T_n(b,c),T_{n-1}(b,c))^t$.
In an unramified extension
take $d^2=\Delta$, $\epsilon=(\frac\Delta p)$, $J_\epsilon=\diag(1,\epsilon)$,
$q(a)=p^{-1}\log_p(a^{p-1})$ on $\Z_p^\times$ and
$u=(b+d)/(b-d)$. We prove that the adjacent transfer $M$ of the
unscaled pair has
\[
 \frac{J_\epsilon M'(0)}{p}=
 \begin{pmatrix}q(c)/2&\Delta l\\-l&q(\Delta)-q(c)/2\end{pmatrix},
 \qquad l=\frac{\log_p(u^{p-\epsilon})}{2\epsilon p d}.
\]
More precisely, $M$ is the unique restricted matrix with
$V_{pn}(c)=M(n)V_n(c)$, and
\[
 M(0)=J_\epsilon,\qquad
 \det M(X)=\epsilon(\Delta^{p-1})^X,\qquad
 v_p([X^j]M)\ge\omega(j).
\]
Thus if $L=J_\epsilon M'(0)/p$ then
$J_\epsilon V_{pn}(c)\equiv(I+pnL)V_n(c)\bmod p^2n^2$.
The ratio $u$ has Frobenius image $u^\epsilon$, which explains
the integrality and sign independence of $l$.

\subsection{Projection and determination of the constant}
Work in the $p$-adic completion of $\Z_p[x,x^{-1},(x^2-1)^{-1}]$.
Write $h=x+x^{-1}$, $D=x-x^{-1}$, $Q_h(z)=z+h+z^{-1}$,
and denote substitution $x\mapsto x^p$ by a star. Here $h$ is
a local variable. Put $w_n=(T_n(h,1),DT_{n-1}(h,1))^t$.
We first construct $w_{pn}=F(n,x)w_{n,*}$ with coefficient
valuation at least $\omega(i)$ in degree $i$.

Project $z^{pi}$ to $Z^i$ and kill the other powers. For
$A=0,p-1$ the projection of
$Q_h^A(Q_h^p-Q_{h_*}(z^p))^k$ is
$\sum_{l=0}^k b_{Akl} Q_{h_*}(Z)^l$.
Indeed the difference has exponents in $[1-p,p-1]$, is divisible
by $p$ and is invariant under inversion. Thus $p^k\mid b_{Akl}$
and $b_{0kk}=0$ for $k>0$. With falling factorials denoted
by $X^{\underline l}$ define
\begin{align*}
 R_0&=(0,1),\quad D_*^2R_1=(-X,(2X-1)h_*),\\
 D_*^2R_j&=(2X-2j+1)h_*R_{j-1}-(X-j+1)^2R_{j-2}\quad(j\ge2).
\end{align*}
By \eqref{tri}, $R_j(n)$ acting on the unscaled pair at $h_*$
gives $(n-1)^{\underline j}T_{n-1-j}(h_*,1)$ for $j<n$ and zero
for $j\ge n$. For the latter range use $T_1=h_*T_0$ at $j=n$
and the vanishing second coefficient at $j=n+1$.
In the two rows sum $b_{Akl}/k!$ times the following polynomials,
where $j=k-l$:
\[
\begin{array}{ll}
 (1,0)& A=0,\ k=0,\\
 X(X-j)^{\underline l}R_{j-1}& A=0,\ k>0,\ j>0,\\
 (X-1-j)^{\underline l}R_j& A=p-1 .
\end{array}
\]
These are exactly the constant terms after binomial expansion of
$Q_h^{pn}$ and $Q_h^{p-1}(Q_h^p)^{n-1}$, since the falling
factorials restore $n^{\underline k}$ and $(n-1)^{\underline k}$.
The same vanishing rules remove terms beyond the integer ranges.
The polynomial degrees are at most $k$. Multiplying on the left by
$\diag(1,D)$ and on the right by $\diag(1,D_*^{-1})$ yields $F$ with
the stated bounds. As each first coordinate of $R_j$ is divisible
by $X$, $F(0,x)=\diag(1,C(x))$ and $[X]F_{11}=0$.

Any restricted row annihilating $w_{n,*}$ for every $n\ge1$ is zero.
Indeed divide out its lowest $X$-power and use $n=p^m,2p^m$.
These two columns form a basis modulo $p$ by the transition itself,
since $F$ is the identity modulo $p$ (the second constant entry is
$D D_*^{-1} [z^0]Q_h^{p-1}\equiv D D_*^{-1}D^{p-1}=1$).
The coefficient congruence follows from
$Q_h^{p-1}\equiv Q_{h_*}(z^p)/Q_h$ and the coefficient of $z^p$
in $1/Q_h$ at zero, which is $(x^p-x^{-p})/D$.
The initial determinant is $-2D$ at the starred argument.
The row constant is therefore divisible by every $p^m$, as required.

\subsection{The residue and the change of parameters}
Differentiation using $\partial_h T_n=nT_{n-1}$ gives
\[
 dw_n=n\Omega w_n,\quad
 \Omega=\begin{pmatrix}0&d\log x\\-d\log x&2d\log D\end{pmatrix},
 \qquad dF=X(p\Omega F-F\Omega_*).
\]
The last identity follows by uniqueness, with pullback on forms.
The constant term gives $dC=0$. Laurent expansion at zero embeds
the completed ring into the inverse limit of the Laurent series
rings modulo $p^m$, since clearing denominators at each level proves
injectivity. Derivatives have zero residue and constants are the
only elements with zero derivative, coefficient by coefficient
over $\Z_p$. The upper right entry gives
$d[X]F_{12}=p(C-1)\,dx/x$. Its residue forces $C=1$.
Now both linear off-diagonal entries are constant and vanish because
inversion of $x$ conjugates the matrix by $\diag(1,-1)$.

The one-step recurrence of $w_n$ has matrix $A_n$ with first row
$((2n+1)h,-nD)/(n+1)$ and second row $(D,0)$. Comparing $p$ shifts
with one, clearing denominators and using uniqueness gives
\[
 F(X+1,x)A_{X,*}=A_{pX+p-1}\cdots A_{pX} F(X,x).
\]
Taking determinants cancels $X/(X+1)$ and gives the ratio
$D^{2p}/D_*^2$ between consecutive determinants. Starting from
one, continuity and evaluation at powers of $p$ give
$\det F=(D^{2p}/D_*^2)^X$. Indeed the two series agree at all
nonnegative integers and a nonzero difference would have a first
nonzero coefficient. Thus $[X]F_{22}=\log_p(D^{2p}/D_*^2)$.

Choose $a^2=c$ in an unramified extension, $x=(b+d)/(2a)$ and let
$\sigma$ be arithmetic Frobenius. Then $D=d/a$, $x^2=u$.
Taking $P$ to be transport for $dw=X\Omega w$ from $\sigma x$ to
$x^p$ gives
\[
 \diag(1,d) M(X)=(a^p/\sigma a)^X F(X,x)P(X)\diag(1,\epsilon d).
\]
This follows by evaluating at integers and using
$w_n(x)=a^{-n}\diag(1,d)V_n(c)$.
The endpoints lie in one residue disk, with $D$ a unit.
In each iterated integral of degree $j$ in $X$, a term of spatial
degree $k\ge j$ has denominator a product of distinct partial sums
in $1,\ldots,k$ and numerator divisible by $p^k$. This proves the
same coefficient bounds and justifies $[X]P=\int\Omega$.
In particular the upper right entry is $\log_p(x^p/\sigma x)$,
the lower left its negative and the lower diagonal
$2\log_p(D_*/\sigma D)$. Using
$2\log_p(x^p/\sigma x)=\log_p(u^{p-\epsilon})$ and
$2\log_p(a^p/\sigma a)=pq(c)$ gives the displayed derivative.
Uniqueness follows as above from the determinant $-2c$ of the
first two unscaled columns. It also gives descent to $\Z_p$.

To see explicitly the determinant of the final matrix, the
translation $P$ has determinant $(D_*/\sigma D)^{2X}$ by integrating
the trace of the angular connection. Together with the computed
determinant of $F$ and the scale factor, this gives
\[
 \det M(X)=\epsilon
 \big((a^p/\sigma a)^2(D^p/\sigma D)^2\big)^X
 =\epsilon(\Delta^{p-1})^X.
\]
The estimates for $\omega$ give the asserted congruence since
$\omega(j)\ge2$ for $j\ge2$.

Finally the two ratios $u$ are
$((2+s)/(2-s))^2$ and $-((1+hs)/(1-hs))^2$. Applying
$\mathcal Q$ and dividing by $2d$ yields $l_1,l_2$ in Section~\ref{finite}.
Tensoring and including $\lambda$ proves $K=K^{\rm log}$.

In particular the two N16 congruences take the following form for
every positive $N$.
\[
 w(pN)\equiv J(I+pNK)w(N)\pmod{p^2N^2},\qquad
 w(p^2N)\equiv (I+pNK)w(N)\pmod{p^2N}.
\]
For the first congruence expand $(\lambda^{p-1})^N$ through its
linear term and tensor the two matrices. For the second apply the
first congruence once more at $pN$ and use $J^2=I$. Appendix~\ref{sec:u-logs}
recovers the two off-diagonal logarithms from one silver-ratio argument.

\clearpage
\section{The table of projected arguments}\label{table}
Each line specifies $y_\nu=(A+Bh+Cs+Dhs)/H$, the projection $j$
and the six entries of $c_\nu$. The divisor 63 is common to all rows.
Repeated arguments with distinct projections are retained.
The index in the first column fixes the order in every certificate.
\begin{center}
\scriptsize\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.2}
\begin{tabular}{rrrrrrr|rrrrrr}
\toprule
$\nu$&$A$&$B$&$C$&$D$&$H$&$j$&$c_0$&$c_1$&$c_2$&$c_3$&$c_4$&$c_5$\\\midrule
1&1&0&1&0&2&2&131250&0&58050000&0&0&0\\
2&-2&0&0&0&1&0&0&0&0&-448800&0&-220800000\\
3&-3&0&0&0&2&0&0&0&0&388800&0&0\\
4&-4&0&0&0&1&0&0&0&0&310800&0&82800000\\
5&-4&0&0&0&3&0&0&0&0&-86400&0&-110400000\\
6&-5&0&0&0&2&0&0&0&0&93600&0&-165600000\\
7&-6&0&0&0&1&0&0&0&0&-276000&0&-110400000\\
8&0&0&0&1&1&3&0&0&0&0&-89856000&0\\
9&0&1&0&0&1&1&0&-312000&0&0&0&0\\
10&-1&0&0&1&1&0&0&0&0&-1104000&0&-662400000\\
11&-1&0&0&1&1&3&0&0&0&0&-77472000&0\\
12&-1&0&1&0&1&2&-153600&0&-50760000&0&0&0\\
13&0&0&0&1&2&3&0&0&0&0&19584000&0\\
14&0&0&0&2&1&3&0&0&0&0&-44064000&0\\
15&0&0&1&0&2&2&-63900&0&-9180000&0&0&0\\
16&0&2&0&0&1&1&0&-1436000&0&0&0&0\\
17&-2&0&0&1&1&3&0&0&0&0&66240000&0\\
18&-2&1&0&0&1&1&0&-516000&0&0&0&0\\
19&-1&0&0&1&2&3&0&0&0&0&22176000&0\\
20&-1&0&0&2&1&3&0&0&0&0&10512000&0\\
21&1&0&0&1&2&3&0&0&0&0&54144000&0\\
22&1&2&0&0&2&1&0&-924000&0&0&0&0\\
23&-3&0&2&0&1&2&-23100&0&-13860000&0&0&0\\
24&0&5&0&0&1&1&0&-1896000&0&0&0&0\\
25&1&1&0&0&5&1&0&564000&0&0&0&0\\
26&0&0&1&1&1&2&76800&0&46080000&0&0&0\\
27&0&0&1&1&1&3&0&0&0&0&7488000&0\\
28&0&1&1&0&1&1&0&5520000&0&0&0&0\\
29&-1&1&1&0&1&3&0&0&0&0&44352000&0\\
30&0&1&1&1&1&2&-92400&0&-55440000&0&0&0\\
31&-3&0&0&3&1&3&0&0&0&0&-12384000&0\\
\bottomrule
\end{tabular}
\end{center}
\section{The silver ratio in the two trinomial factors}\label{sec:u-logs}
In this appendix
$U,E,K$ are integral endomorphisms and $I$ is the identity.
For the genus-two curve $C_{t_*}:v^2=u^5-5u^3+5u-2t_*$
at $t_*=\sqrt3/2$, use the ordered homology basis of \cite{periods}.
We shall use the integral operators $U$ and $\Theta$ below,
together with $E=I+\Theta$, $C=UE$ and $K=2C-I$.
In the cycle order $(\alpha_1,\alpha_2,\beta_1,\beta_2)$ the
two integral matrices are
\begin{equation}\label{eq:UEexplicit}
 U=\begin{pmatrix}
 0&-1&0&0\\-1&1&0&0\\0&0&1&-1\\0&0&-1&0
 \end{pmatrix},
 \qquad
 E=\begin{pmatrix}
 1&0&0&2\\0&1&-2&-2\\-1&-1&1&0\\1&0&0&1
 \end{pmatrix}.
\end{equation}
These matrices are taken in the marked integral cut-cycle basis,
not asserted to be new abstract representations.
 The matrices already determined give
\begin{equation}\label{eq:u-rules}
 U^2=U+I,\qquad \Theta^2=2I,\qquad
 \Theta U=(I-U)\Theta,\qquad E^2=2E+I.
\end{equation}
Thus $U,E$ are integral units with positive eigenvalues
$\varphi=(1+\sqrt5)/2$ and $\varepsilon=1+\sqrt2$, respectively.
By $U\Theta U=-\Theta$ one has
\[
 C^2=C-I,\qquad C^3=-I,\qquad K^2=-3I.
\]
Set $A=2U-I$. Then $A^2=5I$ and $A\Theta=-\Theta A$.
The four elements $I,U,\Theta,U\Theta$ form a basis of the order
$\mathcal O=\mathbb Z[U,\Theta]$. They span by \eqref{eq:u-rules}
and are independent since the matrix of their first columns is
\begin{equation}\label{eq:u-basis}
 \begin{pmatrix}
 1&0&0&0\\0&-1&0&0\\0&0&-1&-2\\0&0&1&1
 \end{pmatrix},
 \qquad \det=-1.
\end{equation}
The elements $\Theta,K$ above have squares $2I,-3I$. The same
radicands enter the two discriminants of N16. The following
construction makes precise how to use the commuting square roots
in calculations on the homology lattice.

\subsection{Two sign actions}

\begin{proposition}\label{prop:u-signs}
Let $\tau,\chi\in\{1,-1\}$. In the quaternion algebra generated by
$U,\Theta$ an algebra automorphism taking
$(\Theta,K)$ to $(\tau\Theta,\chi K)$ exists exactly when $\tau\chi=1$.
The same assertion holds on $\mathcal O\otimes\mathbb Z_p$ and on its
reduction for $p>7$. On the underlying module, multiplication by
$\Theta$ on the left and $K$ on the right gives two commuting
operators admitting all four sign changes over $\mathbb Z[1/2]$.
\end{proposition}

\begin{proof}
By \eqref{eq:u-rules},
\[
 K\Theta+\Theta K=4I,\qquad (K\Theta-\Theta K)^2=40I.
\]
The first relation forces the condition. Simultaneous negation
is conjugation by $K\Theta-\Theta K$, which anticommutes with both
generators and is invertible in all the stated quaternion algebras.

For the commuting action take $H(X)=\Theta X$ and $S(X)=XK$
on $\mathcal O$. Then $H^2=2I$, $S^2=-3I$, $HS=SH$.
By \eqref{eq:u-basis}, $X\mapsto X\alpha_1$ identifies $\mathcal O$
integrally with $H_1(C_{t_*},\mathbb Z)$. On the order, evaluation
of the four operators $I,H,S,HS$ at $I$ gives the columns
$I,\Theta,K,\Theta K$ with coordinate matrix
\[
 P_0=\begin{pmatrix}
 1&0&-1&4\\
 0&0&2&-4\\
 0&1&0&1\\
 0&0&2&-2
 \end{pmatrix},
 \qquad \det P_0=-4 .
\]
Hence if $h^2=2$, $s^2=-3$, the map
\[
 f(h,s)\longmapsto f(H,S)I
\]
is an isomorphism of modules from $\mathbb Z[1/2,h,s]$ onto
$\mathcal O[1/2]$ intertwining multiplication by $h,s$ with $H,S$.
In particular $P_0\operatorname{diag}(1,\tau,\chi,\tau\chi)P_0^{-1}$
implements the two signs.
\end{proof}

Evaluation at $I$ does not preserve the quaternion multiplication.
In particular the right action above is used on a module. No assertion
that it preserves the Hodge structure or represents geometric Frobenius
is needed.

\subsection{The two logarithmic arguments}

Take $h=\sqrt2$, $s=\sqrt{-3}$ and $\varepsilon=1+h$. For the
trinomial pairs
\[
 (b_1,c_1)=(2,49),\qquad (b_2,c_2)=(24,294)
\]
put $d_1=8s$, $d_2=10sh$, so $d_i^2=b_i^2-4c_i$.
The quotients of the two roots of $X^2-b_i X+c_i$ are
\[
 u_i=\frac{b_i+d_i}{b_i-d_i}.
\]
For $j=\pm1$ set
\[
 z_j=\frac{1-(s/h)\varepsilon^j}{1+(s/h)\varepsilon^j}.
\]
The symbols $z_j$ here denote logarithmic arguments, distinct
from the two hypergeometric arguments $z_0,z_*$.

\begin{proposition}\label{prop:u-log}
We have
\begin{equation}\label{eq:u-silver}
 u_1u_2^j=-z_j^2,\qquad
 \sigma_p(z_j)=z_{\tau j}^{\,\chi},
 \qquad \tau=\left(\frac2p\right),\quad
 \chi=\left(\frac{-3}p\right)
\end{equation}
for every prime $p>7$, where $\sigma_p$ is arithmetic Frobenius
on $\mathbb Q(h,s)$. For a unit of the finite \'etale
$\mathbb Z_p$-algebra $\mathcal R_p=\mathbb Z[h,s]\otimes_{\mathbb Z}\mathbb Z_p$ of rank four,
define
\[
 \mathcal Q_p(w)=p^{-1}\log_p((\sigma_p w)^p/w),\quad
 \eta_i=\left(\frac{d_i^2}{p}\right),\qquad
 \ell_i=\frac{\log_p(u_i^{p-\eta_i})}{2\eta_i p d_i}.
\]
Here the algebra retains both formal quadratic generators even
when one of the polynomials splits locally. Then $\ell_i\in\mathbb Z_p$
and
\begin{equation}\label{eq:u-Q}
 \mathcal Q_p(z_j)=8s\ell_1+10jsh\ell_2,\qquad
 \ell_1=\frac{[s]\mathcal Q_p(2+s)}4,\qquad
 \ell_2=\frac{[sh]\mathcal Q_p(1+sh)}5 .
\end{equation}
Brackets extract coordinates in the basis $1,h,s,sh$.
\end{proposition}

\begin{proof}
Reduction by $h^2=2$, $s^2=-3$ gives
\[
 u_1=\left(\frac{2+s}{2-s}\right)^2,\qquad
 u_2=-\left(\frac{1+sh}{1-sh}\right)^2,\qquad
 (2+s)(1+jsh)=(1+2jh)(-h\varepsilon^{-j}+s).
\]
Divide the last equality by its conjugate under $s\mapsto-s$ and
square to obtain the first identity of \eqref{eq:u-silver}.
The factors $2+s$, $1+sh$ have quadratic norm seven, and
$1+2jh$ has norm $-7$, so all ratios are units for the primes under
consideration. Frobenius sends $(h,s)$ to $(\tau h,\chi s)$ and
$\varepsilon$ to $\tau\varepsilon^\tau$, proving the second identity.

The argument of the logarithm in $\mathcal Q_p$ belongs to
$1+p\mathcal R_p$ since $\sigma_p^2=1$ and
$w^p\equiv\sigma_p(w)\pmod p$. Thus $\mathcal Q_p$ is integral,
is additive on products and kills $-1$. Since
$\sigma_p(u_i)=u_i^{\eta_i}$, we have
$\mathcal Q_p(u_i)=2d_i\ell_i$. The two square expressions give
\[
 \mathcal Q_p(u_1)=4s[s]\mathcal Q_p(2+s),\qquad
 \mathcal Q_p(u_2)=4sh[sh]\mathcal Q_p(1+sh)
\]
by equivariance under conjugation. This proves integrality and
the two coefficient formulas. Applying $\mathcal Q_p$ to
$u_1u_2^j=-z_j^2$ proves the remaining formula.
\end{proof}

In particular the two coordinates of $\mathcal Q_p(z_1)$ recover
both $\ell_i$. Their reductions can be computed without a logarithmic
series, since
$\mathcal Q_p(w)\equiv ((\sigma_p w)^p/w-1)/p\pmod p$.
By Proposition~\ref{prop:u-signs} all the identities in
\eqref{eq:u-silver} also hold on replacing $h,s$ by $H,S$.
These identities specify two local inputs. A formula for the
error of a truncated sum must also account for the upper endpoint.

\subsection{A Lucas test}
Return to the notation of Appendix~\ref{angular}. Write
$\ell=l$, $\eta=\epsilon$, $T_n=T_n(b,c)$ and let $\mathcal O$
be the ring of integers of an unramified splitting field.
\begin{corollary}\label{cor:d-lucas}
Let $U_0=0$, $U_1=1$, $U_{j+2}=bU_{j+1}-cU_j$.
For $m=p-\eta$ one has
\[
 \ell\equiv\frac{U_m}{2p\eta\, c^{(1-\eta)/2}}\pmod p,\qquad
 v_p(\ell)=v_p(U_m)-1 .
\]
In particular for $c=-1$ and $b=1,2$ the two sequences are the
Fibonacci and Pell numbers. With $\kappa=v_p(U_m)-1$ one has
$v_p(T_{p^r}-T_{p^{r-1}})=r+\kappa$ in these two cases whenever $r>\kappa$.
\end{corollary}
\begin{proof}
For $r_\pm=(b\pm d)/2$, Binet's formula gives
$u^m-1=dU_m/r_-^m$, with $r_-^m\equiv c^{(1-\eta)/2}\bmod p$
by Frobenius. On $1+p\mathcal O$ the logarithm preserves the
valuation of the difference from one, with $v_p(0)=+\infty$.
For $c=-1$, $q(c)=0$ and $T_{p^{r-1}-1}\equiv\eta^{r-1}\bmod p$.
The first row of the derivative formula of Appendix~\ref{angular} gives the assertion since $r+\kappa<2r$.
\end{proof}

\section{The two-step trinomial boundary}\label{app:n}
\begingroup
We include the full moment argument for
the precision used in the mixed congruences. This part overlaps
\cite[\S\S3--4 and 6--8]{boundary}, which gives stronger estimates.
Throughout this appendix the signs are local. In particular the
symbol $\eta$ used below means $(2/p)$.

\def\Zp{\mathbb Z_p}\def\Qp{\mathbb Q_p}\def\QQ{\mathbb Q}
\def\diag{\operatorname{diag}}\def\Sym{\operatorname{Sym}}
\def\mD{\mathcal D}\def\la{\lambda}\def\mf{\mathcal F}
We prove Theorem~\ref{thm:n16} for a prime $p>7$ and an integer $m\ge1$.
Write $\chi=\leg{-3}$, $\eta=\leg{2}=\tau$ and $\kappa=\leg{-2}$. Put
\[
 a_n=\frac{T_n(2,49)T_n(24,294)^2}{(-60000)^n},\qquad
 W_r=\sum_{0\le n<mp^r}(140n+39)a_n,\qquad
 d_r=W_r-p\chi W_{r-1}.
\]
The sums start at height zero and the differences at height one.
The aim is to prove $d_r\in p^{2r}\Zp$ and
$(d_{r+2}-p^4d_r)/p^{3r+4}\in\Zp$ for every $r\ge1$.
We construct the nine moments of the level-six family of \cite{lev6}
and retain the upper endpoint through one further order.
Part numbers 1--10 and A--A.2, and the symbols $V$, $Z_i$, $D$,
$\rho$, $\lambda$, $T$ are local to this appendix. In particular $Z_i$
here differentiates a factor. The finite algebra certificates are in
\texttt{checks/n16}.

\paragraph{Where integrality is needed.}
For clarity the coefficient ring below is the $p$-adic completion
of $S^{-1}\Zp[x]$, where $S$ consists of polynomials with unit
values at both $0$ and $9/7$. It is $p$-torsion free by flatness of
completion for this Noetherian ring. Its reduction embeds in
$\mathbb F_p[[x]]$ by expansion at zero. Induction after division
by $p$ gives injectivity modulo $p^j$. The proof of (N12) uses a
fraction field only to cancel formal solution matrices. The entries
of the matrix used in (N11) have already been constructed integrally
before that cancellation. The analogous injection on the auxiliary
curve is justified in part~9.

\subsubsection*{Why two steps occur}
After the main term is removed, four further sums remain. We construct a vector $Q_r^{\rm sum}$ of these sums and one fixed row $c_p$ over $\Zp$ such that
\[
 \begin{gathered}
 Q_r^{\rm sum}\equiv p^2 J_p Q_{r-1}^{\rm sum},\qquad
 d_r\equiv p^2 c_p Q_{r-1}^{\rm sum}\pmod{p^{3r}},\\
 J_p=\diag(1,\chi,\chi\eta,\eta).
 \end{gathered}
 \tag{N1}
\]
The two-step result follows from $J_p^2=I$. The main work is the uniform precision $p^{3r}$ in both assertions. It comes from reduction of moments of degree at least three, with the upper endpoint retained.

\subsection*{1. The nine moments}
Write $\Theta=x\,d/dx$ and put
\[
 x_0=9/7,\quad B=(3-x)(9+x),\quad z=\frac{x}{B(x+3)^4},
\]
\[
 (b_1,c_1)=(1-x,1),\quad (b_i,c_i)=(B,9B)\quad(i=2,3).
\]
Define $\Delta_i=b_i^2-4c_i$, $\lambda_i=\Theta c_i/(2c_i)$, $e_i=\Theta b_i-b_i\lambda_i$, and $g=\Theta z/z+\sum_i\lambda_i$. The basic term is
\[
 A_n=z^n\prod_i T_n(b_i,c_i)
    =s^n\prod_i T_n(h_i,1),\qquad
 h_i=b_i/\sqrt{c_i},\quad s=\frac{9x}{(x+3)^4}.
\]
Take equal square roots for the last two factors. At $x_0$ the scale factors taking $(2,49)$ and $(24,294)$ to the respective pairs are $-1/7$ and $36/49$. Thus $A_n(x_0)=a_n$.

Let $N$ multiply by $n$, and $Z_i$ differentiate just the $i$th factor in $b_i$ at fixed $c_i$. Use the following nine entries in the stated order, applied to $A_n$.
\[
 1,\ N,\ Z_1,\ Z_2,\ N^2,\ NZ_1,\ NZ_2,\ Z_1Z_2,\ Z_2Z_3 .\tag{N2}
\]
Interchanging 2 and 3 has no effect after specialization. One can equivalently use the average over the two permutations. Denote the vector of their sums over $n<L$ by $Y(L,x)$. Expressions such as $F,N,Z_1$ below also denote the corresponding coordinate rows, with $F$ the first row.
\subsubsection*{Reduction at a single index}
Subscripts $I$ denote products over distinct indices. The trinomials satisfy
\[
 Z_iT_n=nT_{n-1},\qquad
 \Delta_i Z_i^2=(2N-1)b_i Z_i-N^2
 \tag{N3}
\]
on the corresponding factor. The three-term recurrence is
$(n+1)T_{n+1}=(2n+1)b_i T_n-n\Delta_i T_{n-1}$. These identities follow from the generating function $(1-2b_i t+\Delta_i t^2)^{-1/2}$.
For a row $N^a Z_I$ along the curve the derivative before summation is given by
\[
 N^a\left[\left(gN-\sum_{i\in I}\lambda_i\right)Z_I+
             \sum_i e_iZ_iZ_I\right],
\]
where (N3) removes a repeated index. This follows by homogeneity. Derivatives of scalar row coefficients are added by the product rule.

\subsection*{2. The endpoint in moment reduction}
For $d\ge3$ let $V_{d,I}(n)=n^{d-|I|}Z_I A_n$. The six representatives for $I$ are $\emptyset,1,2,12,23,123$, with a string denoting the subset of its digits. Multiplication of the three single-factor recurrences gives
\[
 V_{d,I}(n+1)=
 z(n+1)^{d-3}\prod_{i\in I}(n+1)
 \prod_{i\notin I}\big((2n+1)b_i-\Delta_i Z_i\big)A_n .
 \tag{N4}
\]
In each product over $i\in I$ the factor is the scalar $n+1$. The degree-$d$ part on the right is a matrix $C_3$ times $V_d(n)$, independent of $d$. Its entries are obtained by replacing $n+1$ by $n$ and $2n+1$ by $2n$. Direct expansion gives
\[
 \det(I-C_3)=
 \frac{81(x+1)(5x+9)(5x-3)^2(13x+9)^2}{(x+3)^{12}} .
\]
This is a unit at both 0 and $x_0$ for $p>7$.

\par\noindent{\textbf{Endpoint lemma.} Summation of a reduced monomial of degree at least three can be replaced by a linear combination of (N2) with an error in $L^3\Zp$ at $x_0$. All reduction coefficients are integral there and at the cusp.}
Indeed $V_d(0)=0$ and $V_d(L)$ is divisible by $L^d$ by (N3), since each differentiated factor contributes $L$. Summing (N4) gives the lower-degree terms minus $V_d(L)$ on the right of the system with matrix $I-C_3$. Invert and descend in degree. No step divides by an index. The estimate persists for restricted sums of monomials, meaning that the coefficients tend to zero $p$-adically with degree.

More explicitly the summed left side at degree $d$ is
$\sum_{n<L}V_d(n)+V_d(L)-V_d(0)$. Hence the term on the right
after moving the leading block is $-V_d(L)$, acted on by
$(I-C_3)^{-1}$. Its adjugate is integral, and the same inverse
works at every degree. The shifted product formula
$V_{d,I}(L)=L^d z^L\prod_i T_{L-\mathbf1_{i\in I}}(b_i,c_i)$
accounts for exactly $d$ explicit powers, regardless of repeated
descent. Symmetrizing the last two indices costs only a factor $1/2$.

\subsubsection*{The connection matrix}
Discard the upper endpoint in (N4) only when forming the reduced matrix. Applying part~1 and then the $d=3$ reduction gives a rational matrix $\mathcal M$ of size nine. For rows put
\[
 \nabla v=\Theta v+v\mathcal M.
\]
At the cusp this is exact on the infinite series. For the other solutions
in part~6a the lower endpoint vanishes by a degree-three nilpotence
condition. For finite sums the endpoint lemma is used with the additional
factor $p^3$ obtained in part~5b.

\subsection*{3. Isolating four scalar equations}
We construct the change of basis from four scalar equations. Use
\[
\begin{gathered}
 C=27(x+3)(5x-3)(13x+9),\quad h=(x+3)^3/C,\\
 C\alpha=-x^2(5x^3-3x^2+531x+891),\\
 C\beta=(x-3)(x+9)(5x^2+36x+27)(x+3),\\
 Ca=x(5x^3+57x^2+675x-729),\quad Cb=-x(x+3)(x+9)(5x+81).
\end{gathered}
\]
Define the two first-moment correction rows $R_A,R_B$ by
\[
 \binom{N-\alpha F-\beta\nabla F}{Z_1-aF-b\nabla F}=
 h\begin{pmatrix}
 4x(2x+3)&x(5x-3)/(x+1)\\
 -(8x-9)&-(x+9)(5x-3)/((x-3)(x+1))
 \end{pmatrix}
 \binom{R_A}{R_B}.
\]
Take the rational rows after cancellation at zero. Put
\[
 D=\left(1,\frac{(3-x)(x+1)}3,\frac{B}{27},\frac{(x+9)(x+1)}9\right),
 \quad L_j=\frac{\Theta D_j}{2D_j},
\]
\[
 V=(x,(x-1)(x+3),(x-3)^2,x(x+1)).
\]
Number these four entries from 1. Set $k=\nabla R_B-L_2 R_B$. To obtain $Q_1,\ldots,Q_4$, solve the four row equations
\[
 \nabla^i k=\sum_{j=1}^4 ((\Theta-L_j)^iV_j)\,Q_j,\qquad i=0,1,2,3.
\]
The system is inverted over $\QQ(x)$ and the results simplified. The reason for the choice of $D,V$ is that the scalar equation generated by $k$ has solutions $V_j/\sqrt{D_j}$. To check the result it suffices to substitute the rows.
\[
 \nabla Q_j=-L_jQ_j,\qquad
 \nabla R_A=6Q_2+9Q_3+\frac{12x}{x+3}Q_4,\qquad
 \nabla R_B=L_2R_B+\sum_jV_jQ_j .
 \tag{N5}
\]
Here $Q_j$ is a row in the nine coordinates. Throughout the proof write
\[
 Q_r^{\rm sum}=\big(Q_j(x_0)Y(mp^r,x_0)\big)_{1\le j\le4}
\]
as a column. This is the four-vector in (N1).

\subsection*{4. The quotient and its cusp frame}
Let $\mathcal A$ have rows
\[
 F,\ \nabla F,\ \nabla^2 F,\ R_A,\ R_B,\ Q_1,\ Q_2,\ Q_3,\ Q_4.
\]
Expansion and simplification give
\[
 \det\mathcal A=\frac{157464(x+1)(x-3)^2(5x-3)^3(13x+9)^3}{(x+3)^7}.
\]
Both $\mathcal A$ and its inverse are integral at 0 and $x_0$. The rows at zero are, in order,
\[
 \begin{gathered}
 F,\ N,\ N^2,\ -6Z_1-54Z_2,\ 3Z_1-54Z_2,\\
 243Z_2Z_3,\ -NZ_1,\ -6NZ_2,\ 18Z_1Z_2 .
 \end{gathered}\tag{N6}
\]
The connection $(\Theta\mathcal A+\mathcal A\mathcal M)\mathcal A^{-1}$ in this frame has diagonal block sizes $3,2,4$, is block upper triangular, and has zero block from columns 4--5 into the first three rows. Its residue at zero is nilpotent. Indeed $\nabla^3 F$ has zero row at zero, and (N5) gives the other rows. Here and below a residue refers to the matrix for the Euler derivative at zero.
\subsubsection*{The rank-three block}
Set
\[
 X=\frac{x^2}{(x+9)(5x+9)},\quad
 \rho=\frac{(x+3)^2}{\sqrt{(x+9)(5x+9)}},\quad
 G=(1+4X)(1-32X),\quad H=8X+96X^2.
\]
Use the square root giving $\rho(0)=1$. Modulo the four $Q$ rows, the equation for $F/\rho$ is
\[
 \left[G D_X^3+\tfrac32(D_X G)D_X^2+
 \left(\tfrac12 D_X^2G-H\right)D_X-\tfrac12D_XH\right](F/\rho)=0,
 \qquad D_X=X\partial_X.\tag{N7}
\]
In this formula the last coefficient is $-(D_XH)/2$.

For an exact check start with $F$ and iterate $v\mapsto (X/\Theta X)(\nabla v-(\Theta\log\rho)v)$ three times. Combine these rows with the four coefficients of (N7) and right multiply by $\mathcal A^{-1}$. The first five entries vanish. The files \texttt{conn.py}, \texttt{frame.py} and \texttt{certificate.py} perform precisely these operations and verify (N5), (N6), the determinants and denominators. The following explicit endpoint description is also useful. At $x_0$
put $t_{i,n}=T_n(b_i,c_i)$ with $t_{i,-1}=0$, and let
\[
 L_I(n)=n^2 z^n\prod_{i=1}^3 t_{i,n-\mathbf 1_{i\in I}},
 \qquad \mathbf L(n)=(L_2(n),L_{23}(n),L_1(n),L_{12}(n))^{\mathsf T}.
\]
In this formula only, $L_I$ denotes a shifted product. Then
\[
 Q_r^{\rm sum}=
 \begin{pmatrix}
 0&-777600/2401&0&0\\0&0&1&0\\60/7&0&0&0\\0&0&0&-720/49
 \end{pmatrix}\mathbf L(mp^r).
 \tag{N6a}
\]
Indeed, expand $\mathbf L(n+1)-\mathbf L(n)$ by the three-term recurrence.
Each product at $n+1$ has a shifted factor, so its remaining denominators
divide $(n+1)^2$. After cancellation the four rows lie in (N2).
Comparison of the nine coefficients gives the displayed matrix, as in
\texttt{span.py}. Summation uses $\mathbf L(0)=0$.

\subsection*{5. One digit with three orders of precision}
Use the completed localization specified at the beginning of this appendix. A restricted series in additional variables has coefficients tending to zero in this completion. We temporarily adjoin the square roots needed for the angular variables. Let
\[
 x'=x^p x_0^{1-p},\qquad h_i=\alpha_i+\alpha_i^{-1},\quad
 \delta_i=\alpha_i-\alpha_i^{-1},\quad D_{\alpha_i}=\alpha_i\partial_{\alpha_i}.
\]
Then $D_{\alpha_i}=\sqrt{c_i}\delta_i Z_i$ on one factor. The square roots and differences are units at both ends. The target $\alpha_i'$ over $x'$ is the root reducing to $\alpha_i^p$. It exists by Hensel lifting, taking the square roots of $c_i'$ compatibly. Primes on variables denote the target, not derivatives.

\subsubsection*{The factorial block}
For integers $n\ge0$, $0\le l\le n$, consider the binomial square with indices $pn+k,pl+j$ where $0\le k,j<p$. Normalize the unit factorial by putting
\[
 U_i(z_1)=\prod_{a=1}^i(pz_1+a),\qquad
 L(z_1)=\sum_{b\ge1}\frac{(-1)^{b-1}p^b}{b}
 \left(\sum_{a=1}^{p-1}a^{-b}\right)P_b(z_1),
 \quad P_b(n)=\sum_{a=0}^{n-1}a^b .
\]
Thus $\exp L(n)$ is the product of the units among $1,\ldots,pn$ divided by $((p-1)!)^n$. The denominators in $P_b$ cost at most $\lfloor\log_p(b+1)\rfloor$ powers of $p$ by falling factorial summation. The series is restricted. To check oddness, observe that the increment $L(z_1+1)-L(z_1)$ is invariant under $z_1\mapsto-1-z_1$ by $a\mapsto p-a$. The increment identity and $L(0)=0$ prove oddness by density of integers.
 
Write $v=n-l$. The following symbol is the ratio of the two binomial squares, including the case of a zero numerator.
\[
 R_{kj}(n,l)=
 e^{2(L(n)-L(l)-L(v))}
 \left(\frac{U_k(n)}{U_j(l)}
 \begin{cases}
  1/U_{k-j}(v),&j\le k,\\
  pv\prod_{a=1}^{j-k-1}(pv-a),&j>k .
 \end{cases}\right)^2 .\tag{N8}
\]
This follows by cancelling all multiples of $p$ in the factorials. In particular the carry term vanishes to order two at $v=0$.

\subsection*{5a. The two independent angular solutions}
For a single factor write $a=\alpha_i$, $D=a\partial_a$, $\delta=a-a^{-1}$ and $h=a+a^{-1}$. Put $B_{nl}=\binom nl^2$. Two independent solutions of the angular equation are
\[
 T_n=\sum_{l=0}^n B_{nl} a^{2l-n},\qquad
 W_n^{\rm ang}=\sum_{l=0}^n B_{nl} a^{2l-n}
       \big(\log a+H_{n-l}-H_l\big),
\]
with $H_i$ harmonic numbers and $H_0=0$. For either solution $y_n$,
\[
 D^2y_n=2n(h/\delta)D y_n-n^2y_n,\qquad
 \binom{y_{n+1}}{D y_{n+1}}=
 \begin{pmatrix}(2n+1)h/(n+1)&-\delta/(n+1)\\(n+1)\delta&0\end{pmatrix}
 \binom{y_n}{D y_n}.\tag{N9}
\]
Indeed start with $1,\log a$ at $n=0$. Substitution of the two finite sums into the first shift row uses $\binom{n+1}l=\binom nl+\binom n{l-1}$ and $H_j-H_{j-1}=1/j$. Differentiation gives the second row using the angular equation, and a second differentiation gives that equation at $n+1$. The determinant of the shift is $\delta^2$, hence the Wronskian is $\delta^{2n}$.

For detail on the logarithmic shift, set $m=n+1$ and fix $0\le l\le m$.
After multiplying the first row by $m$, the contributions from old
indices $l-1,l$ have multipliers $3m-2l,m+2l$, respectively.
Their old binomial squares relative to $\binom ml^2$ are
$l^2/m^2,(m-l)^2/m^2$. The weighted sum is $m$.
Relative to $H_{m-l}-H_l$, the two harmonic shifts are $1/l$
and $-1/(m-l)$ when present. The additional derivative of the logarithm
contributes $-1,+1$ with the respective old squares. The total correction
after multiplication by $m^2$ is
\[
 (3m-2l)l-l^2-(m+2l)(m-l)+(m-l)^2=0 .
\]
This polynomial formula includes $l=0,m$ by omitting the absent term.

\subsubsection*{A matrix identity for the whole solution space}
First take $a'=a^p$, $D'=a'\partial_{a'}$. On target solutions use the symbol
\[
 \sum_{j=0}^{p-1}a^{2j-k} R_{kj}\big(n,(n+D')/2\big).\tag{N10}
\]
It sends $T_n(a')$ to $T_{pn+k}(a)$ and $W_n^{\rm ang}(a')$ to $pW_{pn+k}^{\rm ang}(a)$. For the log term, differentiating the symbol in $D'$ contributes $\tfrac12\partial_l R_{kj}$. The identity needed away from a zero numerator is
\[
 \tfrac12\partial_l\log R_{kj}
 =p(H_{pn+k-pl-j}-H_{pl+j})-(H_{n-l}-H_l).
\]
To see this, $P_b'(z_1)=bP_{b-1}(z_1)+\mathrm{constant}$ by finite differences. Hence $L'(n)-L'(0)=p\sum_{1\le i\le pn,\ p\nmid i}1/i$. The remaining factors in (N8) account for the two incomplete blocks. At a carry with $v=0$ both the symbol and its derivative vanish. For $j>k$ and $v>0$ the term $-1/v$ in the derivative of the carry factor removes the last multiple of $p$ in the incomplete block. These calculations use only the formal rule $\log(a^p)=p\log a$.

\subsection*{5b. The finite transport matrix}
For the actual target, right multiply (N10) by $\exp(\log(a^p/a')D')$. This is Taylor translation in the angular variable with all coefficients held fixed. For the output $D y_{pn+k}$ insert $2j-k+pD'$ in each summand before translating. For the three factors take products with the same $k$, include
\[
 s^k\exp\big(n\log(s^p/s')\big),
\]
and sum over $k$. The powers of $x$ cancel in $s^p/s'$. A source $N$ contributes $pn+k$ and each $Z_i$ uses the differentiated output divided by $\sqrt{c_i}\delta_i$. All target derivatives act on the target factors alone. Reduce powers of $D'$ using (N9) with the product rule, then use $D_i'=\sqrt{c_i'}\delta_i' Z_i'$ for the remaining single derivatives.

\subsubsection*{Divisibility before reduction}
The degree-$d$ coefficients of the symbol in $n,D'_i$ are divisible by
$p^{\min(d,4)}$. The fourth power will also be useful for the next
residual digit. In (N8) the finite factors are series in $pn,pl$,
including the explicit carry factor. In the definition of $L$, for
$b=1,2,3$ the sum of inverse $b$th powers over $\mathbb F_p^\times$
vanishes, so the summand of degree at most $b+1$ is divisible by $p^{b+1}$.
For $b\ge4$ the valuation is at least
$b-v_p(b)-\lfloor\log_p(b+1)\rfloor\ge4$ for $p>7$.
Exponentiating preserves the bound. Indeed each exponent has zero constant
term and is divisible by $p$. Up to the third power the factorial is a unit.
For $j\ge4$ one has $j-v_p(j!)\ge4$.
The translation logarithms are divisible by $p$, and the derivative
output factor $2j-k+pD'$ also preserves the estimate.

For the later fourth-order estimate it is useful to record the
filtration explicitly. If a coefficient of degree $d$ costs at
least $\min(d,4)$ powers of $p$, multiplication preserves the bound
since $\min(i,4)+\min(j,4)\ge\min(i+j,4)$. Each term in the exponent
is in $p$ times the ring and has zero constant in the symbol variables.
In order $j\ge4$ even the cruder estimate
$j-v_p(j!)\ge j-j/(p-1)$ rounds up to at least four. These estimates
are applied to the exponentials, before any angular reduction.
The finite carry polynomial has a visible $p^2v^2$ and all
reciprocal finite factors have unit constant term.
Angular reduction never raises total degree or loses integrality, since
derivatives of $h'/\delta'$ have only unit denominators. A term which
drops in degree therefore retains at least the required divisibility.

Reduce terms of degree at least three by part~2 at the target, obtaining a restricted coefficient matrix $\mathcal B(x)$ on the nine coordinates. Set $L=mp^{r-1}$. Every discarded upper endpoint costs a multiple of $p^3 L^3$. Thus
\[
 Y(mp^r,x_0)\equiv\mathcal B(x_0)Y(mp^{r-1},x_0)\pmod{p^{3r}} .
 \tag{N11}
\]
In the original columns of degree two, the entries of $\mathcal B$ are divisible by $p^2$. The reductions use integral matrices in every degree, so the infinite sums converge uniformly in the completed ring.

More explicitly, a degree $d\ge3$ term after angular reduction has
coefficient in $p^3\Zp$. Descending from $d$ to degree two, its boundary
is a sum of integral multiples of $p^3 V_{e,I}(L)$ with $3\le e\le d$.
Each has valuation at least $3+e(r-1+v_p(m))\ge3r+3v_p(m)$.
The reduction map on each finite polynomial has norm at most one by
the ultrametric inequality, independently of $d$. Consequently the
tails tend to zero and the closed endpoint ideal survives passage to
the limit. This includes $r=1$ without assuming $p\mid L$.

\subsection*{6. Why the matrix is horizontal}
To establish the matrix identity we need a full set of solutions. Here are details proving
\[
 \Theta\mathcal B=\mathcal M\mathcal B-p\mathcal B\mathcal M(x').\tag{N12}
\]
First reduce the two-output version of (N10) by (N9) to a $2\times2$ matrix $P_k(n)$ in the angular frame. Its entries are restricted in $n$. On integer $n\ge0$ it intertwines angular differentiation by part~5a, since the two input columns are invertible, and it intertwines the shifts in (N9). For $k=p-1$ the shift on the target also advances $n$ by one. More explicitly, writing $S_n$ for the matrix of (N9), the shift equation is
\[
 S_{pn+k}P_k(n)=
 \begin{cases}
 P_{k+1}(n),& k<p-1,\\
 P_0(n+1)S_n',& k=p-1.
 \end{cases}
\]
Here the prime denotes target parameters. More precisely, for
$K_n(a)=\left(\begin{smallmatrix}0&1\\-n^2&2nh/\delta\end{smallmatrix}\right)$
the angular differential identity is
\[
 \Theta P_k(n)=(\Theta\log a)K_{pn+k}(a)P_k(n)
       -(\Theta\log a')P_k(n)K_n(a').
\]
To see this, write the two solution columns of (N9) as a matrix $U_n$.
Taylor translation in part 5b gives
$P_k(n)U_n(a')=U_{pn+k}(a)\diag(1,p)$.
Differentiate and use $D U_n=K_n U_n$ and the nonzero Wronskian.
The same constant multiplier on the right at every index gives the shift identity.

In the last digit the new target index is $n+1$ and the shift
denominator on the source is $p(n+1)$. Clear it before interpolating.
The equality for nilpotent indices below is an equality in
characteristic zero. No inversion of $p(n+1)$ enters the digit
estimate. Likewise a logarithmic column is used to establish a
matrix identity, never to estimate a finite rational sum.
 
After clearing scalar shift denominators all entries are restricted power series in $n$. Both identities extend from nonnegative integers by uniqueness. A first nonzero coefficient of a difference would dominate at $n=p^j$ for large $j$. The rings in use are $p$-torsion free and separated. In particular they hold at $n+u$ for a nilpotent index shift $u$. The shifts used below always have positive integer denominator at $u=0$ and are defined over the fraction field.

\subsubsection*{Descent of coefficients}
The matrices in the original coordinates belong to the completed rational ring. The basic radicals are $\sqrt{c_2}$ and $\sqrt{\Delta_i}$, with $\alpha_i=(b_i+\sqrt{\Delta_i})/(2\sqrt{c_i})$. To see the descent, in the angular formula invert $a,a'$ together. The column $T$ is unchanged and $W^{\rm ang}$ changes sign, with $D$ also changing sign as an operator. After conversion to $Z$ the resulting map is unchanged. For the simultaneous sign change of $a,a'$ induced by a change in $\sqrt{c_i}$, the map contributes $(-1)^k$ because the two solutions at index $n$ acquire $(-1)^n$ and $\log(-1)=0$. This sign cancels between factors 2 and 3. These checks on the two independent columns extend in $n$ as above. The adjoined roots are given by square roots of units. Averaging over the simultaneous sign choices, with the target roots always Hensel lifted from the source, gives expressions over the base ring. Equivalently one can work in the finite free algebra of all such choices before taking invariants.

\subsection*{6a. Nine independent columns}
Consider $u,v_1,v_2,v_3$ with all monomials of degree three zero, and $v_i^2=0$. Work in characteristic zero at the cusp. At the target take the angular solutions of (N9) at index $u$ with value 1 and angular derivative $v_i$ at the initial root $\alpha_i'(0)$. The nilpotent index is independent of the three initial derivatives. These local formal solutions exist because $\delta_i'(0)$ is a unit. Construct the higher indices $n+u$ by the shift (N9). Its compatibility with the angular equation is a direct identity in the index. Form the nine sums using $(s')^{n+u}$ and $N=n+u$, and average over the last two factors for the symmetric rows.
 
The lower endpoint $V_{d,I}(0)$ in (N4) vanishes because $u^{d-|I|}$ is multiplied by $|I|$ differentiated factors in the ideal $(u,v_1,v_2,v_3)$. Indeed at zero deformation each index-zero solution is constant. The same holds for the transported source solutions, since the zeroth digit at $n=0$ carries the ordinary constant solution to itself. For the deformed rows use $Z_i y=(\sqrt{c_i}\delta_i)^{-1}D_{\alpha_i}y$. Then (N9) gives exactly (N3) and (N4) at the shifted index, with the factor $s^{n+u}$ supplying the scale. For the source one uses $(s)^{pn+k+pu}$, as prescribed by the scalar translation. The upper endpoint disappears in the formal infinite sum. Consequently both vectors satisfy their respective connection equations by the product rule and (N4).
 
The independent coefficient columns can be read from
\[
 1,\ u,\ v_1,\ v_2+v_3,\ u^2,\ uv_1,\ u(v_2+v_3),\
 v_1(v_2+v_3),\ v_2v_3.
\]
At the target cusp, after removing the common factor $(s')^u$, their initial matrix is invertible since each row in (N2) gives the corresponding monomial times a nonzero constant, including the factors $1/2$ from averaging. The removal is an invertible triangular change over the formal logarithm ring.

For the lower endpoint, the source index after the first digit
is $pu$ at $n=k=0$. Each differentiated factor is zero modulo
the deformation ideal there because the undeformed angular solution
is constant. Thus a degree-$d$ endpoint lies in the $d$th power
of that ideal on both sides, even in the term with three distinct
derivatives and no explicit index factor. This is why truncation
through degree two is sufficient.

In particular the symmetric coefficient space has dimension
$1+3+5=9$. For the two sums of paired monomials one may extract the
coefficient of either representative. Invertibility is in characteristic
zero only. No inverse of this fundamental solution matrix enters the
integral endpoint estimate (N11).

The intertwiners of part~6 send the target vector to the source vector by $\mathcal B$. In particular the scalar factors match by
\[
 s^k\exp\big((n+u)\log(s^p/s')\big)(s')^{n+u}
       =s^{pn+k+pu}.
\]
Here logarithmic powers are expanded through degree two in $u$, with
$\log s'=p\log s-\log(s^p/s')$. At each fixed power of $x$ only finitely many indices occur. Restricted substitutions remain convergent for the finitely many nilpotent coefficients in question. Differentiating this identity and cancelling the invertible target matrix proves (N12).
\subsubsection*{Uniqueness}
For a matrix between two such connections with nilpotent residues, its power series is uniquely determined by its constant term. At positive degree $j$ the coefficient equation has operator $jI$ minus a nilpotent left-minus-right action, invertible over the fraction field.

\subsection*{7. The value at the cusp}
In the frame of part~4 put $\mf=\mathcal A(x)\mathcal B(x)\mathcal A(x')^{-1}$ and
$\ell=\log(s^p/s')(0)=(p-1)\log(x_0/9)$, with the $p$-adic logarithm killing roots of unity. Only $k=0$ survives at zero. Moment reduction by (N4) makes every degree at least three vanish there, since $z(0)=0$.
 
In (N8), $R_{00}=1+$ terms of degree at least three, by oddness of $L$ and cancellation of the linear part. Every $R_{0j}$ with $j>0$ has the right factor $(n-l)^2$. Substituting $l=(n+D')/2$ gives on angular solutions
\[
 (n-l)^2=\tfrac14(n-D')^2
  =\tfrac12(h'/\delta'-1)nD'.
\]
All further $D'$ derivatives preserve the span of $nD'$ and terms of degree at least three, by (N9). For clarity, reduction of a high angular derivative can lower its degree.
For $j\ge2$ write $(D')^j y=A_j y+B_jD'y$. Equation (N9) gives
$A_2=-n^2$ and $B_2=2nh'/\delta'$, followed by
\[
 A_{j+1}=D'A_j-n^2 B_j,\qquad
 B_{j+1}=A_j+D'B_j+2n(h'/\delta')B_j.
\]
Thus $A_j$ is divisible by $n^3$ for $j\ge3$ and $B_j$ by $n$ for $j\ge2$.
In particular the higher-degree terms of $R_{00}$ can contribute $nD'$
but no scalar of degree two. At zero the angular translation vanishes because the roots at the cusp are roots of unity of order prime to $p$. In the undifferentiated output the only angular changes through degree two are therefore multiples of $nD'$. In the differentiated output the leading term is $pD'$ with possible corrections of the same type $nD'$. In particular neither output contributes a pure $n^2$ correction.
 
At zero each $\sqrt{c_i}\delta_i$ is $\sqrt{-3}$ or $9\sqrt{-3}$ up to sign. Its target to source ratio is $\chi$. Thus the leading map on a $Z_i$ is $p\chi Z_i'$. The scalar translation is $1+\ell n+\ell^2 n^2/2$ to this order. Using (N6) gives
\[
 \mf(0)=
 \begin{pmatrix}
 B_0&0&*\\
 0&p\chi I_2&*\\
 0&0&p^2\diag(1,\chi,\chi,1)
 \end{pmatrix},\qquad
 B_0=\begin{pmatrix}1&\ell&\ell^2/2\\0&p&p\ell\\0&0&p^2\end{pmatrix}.
\]
\subsubsection*{The lower and middle blocks}
By (N12), (N5) and uniqueness, the indicated zero blocks remain zero.
Indeed the prescribed block pattern is closed under multiplication by
the connection on either side. Put $u_j=\sqrt{D_j(x')/D_j(x)}$ with
value 1 at the cusp. The last and middle diagonal blocks are respectively
\[
 p^2\diag(u_1,\chi u_2,\chi u_3,u_4),\qquad p\chi\diag(1,u_2^{-1}).
\]
This follows from $\Theta\log u_j=pL_j(x')-L_j(x)$ and the initial values.

Indeed in the frame of (N5) both connection matrices belong to
the block algebra
$\left(\begin{smallmatrix} *&0&*\\0&*&*\\0&0&*\end{smallmatrix}\right)$.
The coefficient recursion preserves this algebra, since the inverse
of $jI$ minus a nilpotent map is a finite polynomial in that map
over the fraction field. Thus no off-diagonal entry can supply
an additional inhomogeneous term to a diagonal block.

\subsection*{8. The two branches above the CM point}
The square roots just used belong to the completed ring by the formula
\[
 u_j=D_j^{(p-1)/2}\left(D_j(x')/D_j^p\right)^{1/2}
\]
with the last square root 1 modulo $p$. At $x_0$ the four $D_j$ are $1,64/49,32/49,128/49$. Each $u_j(x_0)$ is a sign, fixed by its residue. The last and middle diagonal blocks are therefore $p^2J_p$ and $p\chi I_2$. In particular the four components of (N1) are explicit and use only (N2) and part~3.

\subsubsection*{The elliptic change of variable}
For the top block use the branch at $(x,w)=(0,0)$ of the curve
\[
 X=C_0(w)=\frac{w(1+w)(1-8w)}{(1+8w^2)^2}.
\]
Set
\[
 t_0=\frac{w(1+w)^3}{(1-8w)^3},\quad
 \la=\frac{64t_0}{1+64t_0},\quad t=\frac{\la}{64},\quad
 M=\frac{(x+3)(1-2w)(1+4w)}{3(1+20w-8w^2)}.
\]
Write $\mD=\la(1-\la)\partial_\la$, $c=3\la(1-\la)/16$, $T=\Theta\la/(\la(1-\la))$. Modulo the $Q$ rows the top block of the connection in part~4 is the symmetric square of $\mD^2 y=cy$, multiplied by $M$. The frame for this square is
\[
 \mathbf H=
 \begin{pmatrix}1\\\mD/2\\\mD^2/2-c\end{pmatrix}
 (F/M),\qquad \mD=T^{-1}\Theta .
\]
This change of rows also defines $\mathbf H$ on finite sums, using the product rule and $\nabla$ for row derivatives. It involves only $F,\nabla F,\nabla^2 F$.
 
To check the pullback, put $Y=\la(1-\la)/64$. The product of two elliptic solutions satisfies
\[
 [\theta_Y^3-256Y(\theta_Y+1/4)(\theta_Y+1/2)(\theta_Y+3/4)]v=0,
 \qquad \theta_Y=(1-2\la)^{-1}\mD.
\]
Substitute $F=Mv$ into (N7) using $M/\rho=(1+8w^2)/(1+20w-8w^2)$. The resulting four coefficients are proportional to those of this operator, as checked by \texttt{check\_pullback} and \texttt{pointcheck.py}. Only the nonsingular frame $\mathbf H$ is used at $\la=1/2$.

\subsection*{9. Matching Frobenius at the midpoint}
Let $\widehat B$ be the two-dimensional elliptic matrix in part A of this appendix with target $t'=t(x')$. Use $\Sym^2$ on the entries $(y^2,y\mD y,(\mD y)^2)$. In the $\mathbf H$ frame the upper-left block of $\mf$ is exactly $\Sym^2(\widehat B)$.
 
Indeed both satisfy the same horizontal equation. At zero $M=1$, $T=2$, and the change to $\mathbf H$ is $\diag(1,1/4,1/8)$ since $\Theta T$ and $\Theta M$ vanish. Also $t=x^2/81+O(x^3)$, whence $\log(t^p/t')(0)=2\ell$. Conjugating $B_0$ by this diagonal matrix gives precisely the symmetric square of $\left(\begin{smallmatrix}1&2\ell\\0&p\end{smallmatrix}\right)$. Now use uniqueness in part~6a.

\subsubsection*{Why the formal identity can be specialized}
Use the integral coordinate ring of the displayed curve, localized at denominators that are units at the cusp and the two points
\[
 P_\pm=(9/7,-11/2\pm9\sqrt6/4),
\]
and complete $p$-adically. The reduction of the curve is absolutely irreducible. After dividing the equation by $(1+8w^2)^2$, the quadratic $(1-5C_0)x^2-54C_0x-81C_0=0$ has discriminant $324C_0(1+4C_0)$. Here $1+4C_0=((1-2w)(1+4w)/(1+8w^2))^2$ and $C_0$ has a simple zero at zero. The cleared coefficients have no common nonconstant factor for $p>7$. At the cusp $x$ is a parameter since $C_0'(0)=1$. Thus expansion there is injective modulo $p$ and by successive division also modulo every $p^j$.
 
The lift $w'$ over $x'$ is obtained from $w^p$ by Hensel's lemma.
At $P_\pm$ the value of $x$ is fixed, and the arithmetic Frobenius
conjugate of $w$ solves the same equation and reduces to $w^p$. It is
the unique lift in that residue disk because $C_0'(w)$ is a unit. All necessary denominators are units after cancelling $x^2$ in $t$ and $w$ using the curve. Direct substitution yields
\[
 \la(P_\pm)=1/2,\quad T(P_\pm)=\pm7\sqrt6/8,\quad
 M(P_\pm)=25/21,\quad \Theta\log M(P_\pm)=3/80 .
\]
The checks include $C_0'$ and the change of frame. In the change of lift in part A.2 the final reduction needs only $1-\la'$ invertible, and $t^p/t'$ is 1 modulo $p$ after cancellation. Hence the identity holds in the localized completion. At either point the elliptic matrix is the symmetric-lift midpoint matrix $B_*$ of the elliptic construction below. This step evaluates finite sums and matrix entries only.

In particular the factor $(1-2\la)^{-1}$ in the scalar comparison
is not specialized. The operator comparison is first made over
the function field and the result is written in the $\mathbf H$
frame. Its triangular change from the top three rows has diagonal
$M^{-1},(2MT)^{-1},(2MT^2)^{-1}$. These are units at the cusp
and at both points for $p>7$. This also explains why no division
by $\beta$ is implicit in this specialization.

\subsection*{10. Proof of the weighted theorem}
In the coordinates $(\mathbf H,R_A,R_B,Q_1,\ldots,Q_4)$ the upper-left block at $P$ is $\Sym^2(B_*)$ with the target coordinates formed at the Frobenius conjugate point. The middle entry of this square has multiplier $\kappa p$ by part A.2 below, with zero dependence on the other two entries of the square.
 
As a row identity at $P$, the weight is
\[
 \begin{split}
 39F+140N={}&M(39+140\alpha+140\beta\Theta\log M)\mathbf H_1\\
 &+280\beta MT\mathbf H_2+140(N-\alpha F-\beta\nabla F).
 \end{split}
\]
The first coefficient vanishes, $\beta T=\mp37\sqrt6/70$, and the last row is a rational combination of $R_A,R_B$. Thus the multiplier of the second term in the original coordinates is $\kappa p\leg{6}=p\chi$, since its coefficient changes by $\leg{6}$ on passage to the target. No division by $\beta T$ is needed, including at $p=37$. The last term has that same multiplier by part~8.
 
Consequently the weighted row applied to $\mathcal B(x_0)$, minus $p\chi$ times the original row, is a combination of the four $Q$ rows. Its coefficients are in $p^2\Zp$. Indeed its five entries of degree two in the original coordinates belong to $p^2$ by part~5b. The degree-two parts of the $Q$ rows are independent modulo $p$ because in $\mathcal A$ the four rows $F,\nabla F,R_A,R_B$ have degree at most one, and $\det\mathcal A$ is a unit. Therefore the combination is $p^2 c_p Q$ with $c_p$ integral. This proves both formulas in (N1) from (N11).

For the last inference choose a unit minor of size four in the
degree-two projection of the $Q$ rows. Such a minor exists since
any dependence modulo $p$ would put their combination in the
four-dimensional space spanned by $F,\nabla F,R_A,R_B$, contradicting
invertibility of $\mathcal A$. Restricting to these four columns
and inverting the minor shows that the coefficients belong to
$p^2\Zp$ even if some individual entries vanish. They depend on
$p$ and the fixed value $x_0$ only, so the same $c_p$ can be used
at all heights and for all lengths.
\subsubsection*{Counting the powers}

For a direct check at every starting height $i\ge1$, define
$R_i=(Q_i^{\rm sum}-p^2J_pQ_{i-1}^{\rm sum})/p^{3i}$ and
$e_i=(d_i-p^2c_pQ_{i-1}^{\rm sum})/p^{3i}$. Both are integral by (N1).
Substitution twice and $J_p^2=I$ give the exact identity
\[
 \frac{d_{i+2}-p^4d_i}{p^{3i+4}}
 =p^2 e_{i+2}-e_i+c_pJ_pR_i+p c_pR_{i+1}.
\]
In particular the two terms surviving modulo $p$ may cancel.
This argument alone imposes no periodicity on their residues.
The vector $Q_i^{\rm sum}$ belongs to $p^{2i}\Zp^4$ by (N1), so $d_r\in p^{2r}\Zp$. For $r\ge3$,
\[
 Q_{r-1}^{\rm sum}-p^4Q_{r-3}^{\rm sum}
 \in p^{3r-3}\Zp^4+p^2p^{3r-6}\Zp^4
 \subset p^{3r-4}\Zp^4.
\]
Use the second congruence in (N1) at heights $r$ and $r-2$. The three errors have exponents $3r$, $4+3(r-2)$ and $2+3r-4$. Their minimum is $3r-2$. If $\chi=\eta=1$, then $J_p=I$. Subtract $p^2$ times the second
law of (N1) at height $r-1$ from the same law at height $r$.
Using the first law at height $r-1$ gives
$d_r-p^2d_{r-1}\in p^{3r-1}\Zp$ for $r\ge2$. The two signs are simultaneously positive exactly for $p\equiv1,7\bmod24$. This completes the proof.

\subsection*{A. The elliptic matrix}
The assertions needed in parts 9 and 10 are proved here directly
from the elliptic series. The construction does not use (N1).
In parts A--A.2 only, write $d_n=(4n)!/((2n)!(n!)^2)$ and $t=\la/64$. Set
\[
 f=\sum_{n\ge0}d_nt^n,\qquad
 l=f\log t+\sum_{n\ge0}d_n(4H_{4n}-2H_{2n}-2H_n)t^n.
\]
The coefficient recurrence and its index derivative give $\mD^2y=cy$ and $f\mD l-l\mD f=1$.
Write $Y_f=(f,\mD f)^t$, $Y_l=(l,\mD l)^t$. Start with the symmetric lift
\[
 \la^\diamond=\frac{\la^p}{\la^p+(1-\la)^p},\qquad t^\diamond=\la^\diamond/64,
 \qquad \mD\la^\diamond=p\la^\diamond(1-\la^\diamond).
\]
There is a matrix $B_p$ over the $p$-adic completion of $\Zp[\la]$ such that
\[
 B_p(Y_f^\diamond,Y_l^\diamond)=(Y_f,pY_l),\qquad
 \det B_p=p,\qquad B_p\bmod p=\begin{pmatrix}h_p&0\\\mD h_p&0\end{pmatrix},
 \quad h_p=\sum_{k<p}d_k t^k.\tag{NA1}
\]
Here and below superscripts on a vector mean evaluation, including its already differentiated entries.
\subsubsection*{Construction from factorials}
Set $j_n=d_n(4H_{4n}-2H_{2n}-2H_n)$. There are restricted power series $R_k(z)$ over $\Zp$ with
\[
 d_{pn+k}=R_k(n)d_n,\quad
 p j_{pn+k}=R_k(n) j_n+R_k'(n)d_n,\qquad
 R_k(z)\equiv d_k\bmod p. \tag{NA2}
\]
To see this take $S_m=\sum_{a=1}^{p-1}a^{-m}$, $P_m(z)=\sum_{b=0}^{z-1}b^m$ as a polynomial, and
\[
 L(z)=\sum_{m\ge1}\frac{(-1)^{m-1}p^m S_m}{m}
   \big(P_m(4z)-P_m(2z)-2P_m(z)\big).
\]
Expansion in falling factorials bounds denominators of $P_m$ at $p$ by $p^{\lfloor\log_p(m+1)\rfloor}$. Thus $L$ is restricted, divisible by $p$, and its exponential is restricted. Grouping the factorials into blocks of units gives $\exp L(n)=d_{pn}/d_n$. Moreover $P_m'=mP_{m-1}+\mathrm{constant}$, by taking the finite difference. The constants cancel. Differentiating $L$ therefore gives exactly the omitted-unit harmonic sum $p j_{pn}/d_{pn}-j_n/d_n$ by geometric expansion.
 
Multiply $\exp L(z)$ by
\[
 \frac{\prod_{i=1}^{4k}(4pz+i)}
 {\prod_{i=1}^{2k}(2pz+i)\prod_{i=1}^k(pz+i)^2}.
\]
If $2k\ge p$ the single exceptional denominator $2pz+p$ cancels against $4pz+2p$ with ratio 2. All remaining denominators have unit constant terms and the multiplier is constant modulo $p$. At $z=0$ its value is $d_k$. Its logarithmic derivative gives the remaining harmonic terms. This proves (NA2).

\subsection*{A.1. Removing the second cusp pole}
To finish (NA1), take $\vartheta=t^\diamond\partial_{t^\diamond}$ as an operator in the target argument. The first row before reducing derivatives is
\[
 \sum_{k<p}t^k R_k(\vartheta)
 \exp\big(\log(t^p/t^\diamond)\vartheta\big).
\]
Its action on $f^\diamond,l^\diamond$ gives $f,p l$ by (NA2), including the derivative of the symbol on the logarithm. For the second row insert $(1-\la)(p\vartheta+k)$ in each summand. This implements the Euler derivative also on the log term, since differentiating $p\vartheta+k$ as a symbol gives $p$. The coefficients to the left of target operators are held fixed. First reduce over the completion of $\Zp[\la,(1-\la)^{-1}]$, using $\vartheta=(1-\la^\diamond)^{-1}\mD_{\mathrm{target}}$ and $\mD^2 f=cf$. All reductions preserve integrality.

\subsubsection*{Why the other cusp causes no poles}
We spell out the convergence argument since reflection interchanges the two cusp expansions. With $z=1-\la$ the matrix so far belongs to the completed Laurent polynomial ring in $z$. Its negative coefficients decay at least geometrically in the $p$-adic absolute value. Indeed the estimate for $L$ in part A of this appendix is at least $m-v_p(m)-\lfloor\log_p(m+1)\rfloor$ at degrees up to $m+1$. Thus the coefficients of $R_k$ decay geometrically in degree, using the exponential on a disk of radius slightly larger than 1. In the Gauss norm on $p^{-\epsilon}\le |z|_p\le1$, $\la^p+z^p$ differs from 1 by norm at most $1/p$, and $|1/(1-\la^\diamond)|\le p^{p\epsilon}$. The symbol exponential has the same geometric decay in derivative order, uniformly in this norm. A reduction of $\vartheta^j$ costs at most $p^{p\epsilon j}$, since $\mD$ in the target $z'$ preserves the Laurent norm for $|z'|\le1$ and multiplication by $c$ costs at most 1. Taking $\epsilon>0$ small proves convergence on the stated annulus.

In the coordinate $z$, with the second vector entry negated, the same differential equation holds. Write its local fundamental matrix as $U(z)(I+N\log z)$, where $N_{12}=1$ is the only nonzero entry of $N$. The analytic factor and its inverse converge for $|z|<1$ by the explicit series and constant determinant. More precisely $C_1=U(z)^{-1}J_0 B_p(1-z)J_0 U(z^\diamond)$ with $J_0=\diag(1,-1)$. It satisfies
\[
 z\partial_z C_1=N C_1-C_1 N z\partial_z\log z^\diamond.
\]
Indeed $\mD B_p=A B_p-pB_p A^\diamond$ with $A=\left(\begin{smallmatrix}0&1\\ c&0\end{smallmatrix}\right)$ by (NA1) at zero. This extends as a Laurent identity by injectivity of expansion at $\la=0$ modulo $p$ and successive division by $p$. With $q_0=z^\diamond/z^p$, multiplication on the right by $I+N\log q_0$ gives $C_2$ satisfying $z\partial_z C_2=N C_2-p C_2 N$. On the overlap annulus every nonzero Laurent index has zero coefficient since the right side is a nilpotent operator. Undoing the analytic factors gives no negative Laurent terms. Hence $B_p$ lies in the completed polynomial ring. The Wronskian $f\mD l-l\mD f=1$ gives $\det B_p=p$, and (NA2) gives the reduction in (NA1).

\subsection*{A.2. Reflection and change of lift}
Let $J_0=\diag(1,-1)$. The matrix $J_0 B_p(1-\la)J_0$ satisfies the same horizontal equation as $B_p(\la)$, because $\la^\diamond$ commutes with reflection. The ratio, with the original inverse on the right, is a horizontal endomorphism. It is analytic at zero and belongs to $\Qp\langle\la\rangle$ (restricted power series).
 
Every such endomorphism is scalar. Indeed in the frame $(Y_f,Y_l)$ it is constant and must commute with $N$ to have no logarithm. Its matrix in that frame is $aI+bN$. In the original frame the upper-right entry is $bf^2$. If $b\ne0$, $f^2$ would be restricted with integral coefficients. Its reduction would be a polynomial. But (NA1) yields $f=h_p f^p\bmod p$, and $\deg \bar h_p=\lfloor p/4\rfloor>0$, from the factorials. Thus $h_p^2(f^2)^{p-1}=1\bmod p$, which is impossible for polynomials.
 
The scalar is $\pm1$ by the determinant. Put $m_0=\lfloor p/4\rfloor$. The two hypergeometric parameters $1/4,3/4$ of $f$ reduce in some order to $-m_0,m_0+1$. The terminating binomial identity at 1 gives $\bar h_p(1)=(-1)^{m_0}=\kappa$. Comparing the upper-left entries modulo $p$ at zero fixes the sign. We have proved
\[
 J_0 B_p(1-\la)J_0=\kappa B_p(\la).
\]
In particular at the fixed point $\la=1/2$ the matrix is
\[
 B_*=\begin{cases}
 \diag(a_*,p/a_*),\quad a_*\in\Zp^\times &(\kappa=1),\\
 \begin{pmatrix}0&b_*\\c_*&0\end{pmatrix},\quad
 b_*c_*=-p,\quad b_*\in p\Zp &(\kappa=-1).
 \end{cases} \tag{NA3}
\]
The assertions about divisibility follow from the second column of (NA1).

In checking the middle multiplier one must use the determinant with
its sign. For any matrix with entries $a,b,c,d$ in row order, the
middle symmetric-square row is $(ac,ad+bc,bd)$. Thus it is
$(0,p,0)$ in the diagonal case and $(0,-p,0)$ in the anti-diagonal
case. Neither argument divides by an off-diagonal entry.
\subsubsection*{A general target near the cusp}
For $t'=t(x')$ in part~9, use the same symbols as in part A.1 above, replacing $t^\diamond$ by $t'$ everywhere in the target argument and the translation. The resulting $\widehat B$ has
\[
 \widehat B (Y_f',Y_l')=(Y_f,pY_l).
\]
Differentiating gives horizontality for the pulled-back connections, including the derivative of the lift. The matrix at zero has diagonal $1,p$, upper right $\log(t^p/t')(0)$, and lower left zero, since $R_0'(0)=0$ by cancellation of the linear parts in $L$. At a point where $t'=t^\diamond$ the two matrices agree since the construction uses target values, with the differentiations already performed in the target variable. In particular at the midpoint the middle row of the square has multiplier $\kappa p$.
\endgroup

\end{document}